\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,left=32mm,right=32mm,top=29mm,bottom=29mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfauthor={Guoqing Wang},
 pdftitle={A proof of Olson's conjecture on the Erdos-Ginzburg-Ziv theorem},
 pdfkeywords={zero-sum sequences, ordered product-one subsequences, solvable groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\newtheorem*{mainthm}{Main Theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Eo}{\mathsf E^{\mathrm{ord}}}
\newcommand{\EGZ}{\mathcal E}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\rad}{\operatorname{Rad}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Soc}{Soc}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Fseq}{\mathcal F^{*}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Olson's conjecture on the Erd\H os--Ginzburg--Ziv theorem]{A proof of Olson's conjecture on the Erd\H os--Ginzburg--Ziv theorem}
\author{Guoqing Wang}
\address{GUOQING WANG\newline\hspace*{\parindent}\normalfont School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\date{}
\renewcommand{\keywordsname}{Keywords}
\makeatletter
\def\@setkeywords{{\itshape\keywordsname:}\enspace\@keywords\@addpunct.}
\makeatother
\keywords{Erd\H os--Ginzburg--Ziv theorem, zero-sum sequence, ordered product-one subsequence, solvable group}

\begin{document}
\begin{abstract}
Let \(G\) be a finite group of order \(n\), and let \(a_1,\ldots,a_{2n-1}\)
be elements of \(G\), not necessarily distinct. Then there exist indices
\[
  1\le i_1<\cdots<i_n\le 2n-1
  \quad\text{such that}\quad a_{i_1}\cdots a_{i_n}=1_G.
\]
In 1961, Erd\H os, Ginzburg and Ziv proved this assertion for finite
abelian groups. In 1976, Olson conjectured that it holds for every
finite group. In this paper, we prove this long-standing conjecture.
\end{abstract}
\maketitle

\section{Introduction and notation}\label{sec:intro}

In 1961, Erd\H os, Ginzburg and Ziv \cite{EGZ} proved that every
sequence of \(2n-1\) integers contains \(n\) terms whose sum is divisible
by \(n\). They also proved the corresponding result for all finite
abelian groups. For a finite group \(G\) of order \(n\), Olson
\cite{Olson} showed in 1976 that one can choose \(n\) of any \(2n-1\)
terms and arrange them so that their product is \(1_G\). For bounds
when rearrangement is allowed, see Gao and Li \cite{GL}, Zhao and
Wang \cite{ZW} and Qu \cite{Qu}. Olson also proposed the following
conjecture \cite[Conjecture~2.1]{Thangadurai}.

\begin{conjecture}[Olson 1976]
Let \(G\) be a finite group of order \(n\), and let
\(a_1,\ldots,a_{2n-1}\) be elements of \(G\), not necessarily distinct.
There exist indices
\[
       1\le i_1<\cdots<i_n\le 2n-1
       \quad\text{such that}\quad
       a_{i_1}\cdots a_{i_n}=1_G.
\]
\end{conjecture}

In the following theorem, we prove Olson's conjecture in full.

\begin{mainthm}
Let \(G\) be a finite group of order \(n\). Every sequence of \(2n-1\)
terms over \(G\) contains \(n\) terms whose product, taken in their
original order, is \(1_G\).
\end{mainthm}

Write \(\EGZ(G)\) for this assertion. The main difficulty in passing from a quotient to \(G\) is that disjoint subsequences can interlace. Even if both have product one, their union need not have product one in the given order. For example, the first and third terms of \(x,y,x^{-1},y^{-1}\) cancel, as do the second and fourth, but the whole product is nontrivial whenever \(xy\ne yx\).

\begin{theorem}\label{thm:solvable}
Let \(R\) be a solvable normal subgroup of a finite group \(G\). If \(\EGZ(G/R)\) holds, then \(\EGZ(G)\) holds. In particular, every finite solvable group satisfies Olson's conjecture.
\end{theorem}

The proof reduces to elementary abelian kernels. For a kernel of prime order we keep track of possible products in the gaps between the terms still available. For higher ranks we use interpolation on the maximal intervals of selected positions and separate arguments in small orders. The proof for \(C_3^2\) is computer-assisted and uses a circle of eighteen positions.

\begin{theorem}\label{thm:multiple}
Let \(G\) be a finite group of order \(n\). If \(t\) is a positive multiple of \(\exp(G)\) and \(t\ge 2n-4\), then every sequence of \(t+n-1\) terms over \(G\) has an ordered product-one subsequence of length \(t\).
\end{theorem}

In particular, the bound holds for \(t=kn\) whenever \(k\ge2\). It is best possible uniformly over groups of order \(n\). In a cyclic group with generator \(g\), take \(t-1\) copies of the identity followed by \(n-1\) copies of \(g\).
The proof of Theorem~\ref{thm:multiple} is elementary. It uses a matching of positions to control the sets of products at successive lengths.

\begin{theorem}\label{thm:finite}
There are only finitely many isomorphism classes of finite groups \(X\) with trivial solvable radical for which \(\EGZ(X)\) fails.
\end{theorem}

Let \(\rad(G)\) denote the largest solvable normal subgroup of \(G\).
By Theorem~\ref{thm:solvable}, any counterexample gives one in \(G/\rad(G)\).
Theorem~\ref{thm:smaller} gives \(|G/\rad(G)|<2^{375}\).
A sharper conclusion follows by taking a quotient \(X\) of
least order among the quotients of \(G\) that fail the conjecture.
By Theorem~\ref{thm:last34},
\[
           10080<|X|\le104704524288<2^{37}.
\]
The socle of \(X\) has two or three nonabelian simple factors.
The reduction leaves at most 54 possible socles in each case.
Proposition~\ref{prop:12} eliminates the triples and all but
twelve pairs. Section~\ref{sec:final} treats the 107 extensions
on those pairs.

\begin{theorem}\label{thm:combined32}
Let \(G\) be a finite group. Then \(\EGZ(G)\) holds if
\(G/\rad(G)\) is perfect or almost simple. It also holds if
\(G\) contains a normal subgroup \(S^v\), \(v\ge1\), where
\(S\) is nonabelian simple and every real representation of
\(S\) with nontrivial image has dimension at least ten,
provided \(S\not\simeq\PSL_2(11)\).
\end{theorem}

Here a group is almost simple if it lies between a nonabelian
simple group and its automorphism group. The action on the
factors of \(S^v\) in the theorem need not fix them individually.

The proof uses two ways to control ordered products. A small
set of products at one length forces a common pattern at nearby
lengths. Large sets can be multiplied using bounds for the
dimensions of real representations. In an extension we first
control the cosets in which these products occur. We then vary
the choices within the cosets, preserving both the order and the
number of chosen terms.

The electronic supplement forms part of the proofs in
Sections~\ref{sec:matches}--\ref{sec:final}. It contains
the group-specific arguments, the finite checks and the tables
of groups. A guide lists the files for each section.

We use the notation of zero-sum theory \cite{GG}, keeping track of the order of the terms.
Let \(G\) be a finite group, written multiplicatively with identity \(1_G\), or simply \(1\).
We write \(C_m\) for a cyclic group of order \(m\), \(\ord(g)\) for the order of \(g\in G\), and \(\exp(G)\) for the exponent of \(G\).
For integers \(a\le b\), put \([a,b]=\{a,a+1,\ldots,b\}\) and \([b]=[1,b]\) for \(b\ge1\), with \([0]=\varnothing\).

Let \(\Fseq(G)\) be the free monoid on \(G\). For an ordered sequence
\(S=g_1\cdot\ldots\cdot g_\ell\in\Fseq(G)\), put
\[
  |S|=\ell,\qquad
  \mathsf v_g(S)=|\{i\in[\ell]:g_i=g\}|,\qquad
  \pi(S)=g_1\cdots g_\ell .
\]
We use juxtaposition for concatenation and \(g^{[u]}\) for the sequence of \(u\) copies of \(g\).
For \(I=\{i_1<\cdots<i_j\}\subseteq[\ell]\), let
\(S_I=g_{i_1}\cdot\ldots\cdot g_{i_j}\). We call \(S_I\) a subsequence and keep its positions specified when necessary. An interval of \(S\) is a subsequence on consecutive positions. We use the words term and letter interchangeably.
Write
\[
  \Pi_j(S)=\{\pi(S_I):I\subseteq[\ell],\ |I|=j\},
  \qquad \Pi_0(S)=\{1_G\}.
\]
A subsequence \(T\) is \emph{ordered product-one} if \(\pi(T)=1_G\). In an abelian group written additively we use \(\sigma(T)\) and \(\Sigma_j(S)\) for the corresponding sum and set of sums. A subsequence with sum zero is called a zero-sum subsequence.
For \(t\ge1\) put
\[
  \Eo_t(G)=\min\{\ell:\ 1_G\in\Pi_t(S)\text{ for all }S\in\Fseq(G)
                           \text{ with } |S|\ge\ell\},
\]
where the minimum of the empty set is \(\infty\). Thus \(\EGZ(G)\) means \(\Eo_{|G|}(G)\le 2|G|-1\). A constant sequence shows the necessity of \(\exp(G)\mid t\) for finiteness, and \(t\) equal terms suffice when this divisibility holds.
Cyclically shifting a sequence conjugates its product. Hence the existence of an ordered product-one subsequence of prescribed length is invariant under cyclic shifts.

Two identities allow us to insert or delete terms without changing
the order of the others.
For \(I\subseteq[\ell]\) let \(q_i\) be the product of the terms of \(S_I\) strictly after \(i\), with empty product \(1_G\). For \(J\) disjoint from \(I\), and for \(K\subseteq I\), respectively, we have
\begin{align}
  \pi(S_{I\cup J})&=\pi(S_I)\prod_{i\in J}^{\longrightarrow}q_i^{-1}g_i q_i ,
       \label{eq:insert}\\
  \pi(S_{I\setminus K})&=\pi(S_I)\prod_{i\in K}^{\longrightarrow}q_i^{-1}g_i^{-1} q_i .
       \label{eq:delete}
\end{align}
The arrows indicate increasing indices. Move the inserted terms across the suffixes of the original selection. For deletion insert \(g_i^{-1}\) immediately after \(g_i\) and use the same calculation.

For \(d\mid t\), repeated insertion of \(d\)-term ordered product-one subsequences gives
\begin{equation}\label{eq:extension}
        \Eo_t(G)\le t-d+\Eo_d(G).
\end{equation}
Indeed, before the last insertion there are still at least \(\Eo_d(G)\) unused positions, to which we apply the definition after conjugation as in \eqref{eq:insert}. Consequently, if \(|K|=m\) and \(\EGZ(K)\) holds, then
\begin{equation}\label{eq:extend}
          \Eo_{rm}(K)\le (r+1)m-1 \qquad(r\ge1).
\end{equation}
We also have, for a normal subgroup \(N\) of \(G\) and positive integers \(a,b\),
\begin{equation}\label{eq:block}
        \Eo_{ab}(G)\le \Eo_a(G/N)\,\Eo_b(N).
\end{equation}
In each of \(\Eo_b(N)\) successive intervals of length \(\Eo_a(G/N)\), select \(a\) terms with product in \(N\). Choose an ordered product-one subsequence of length \(b\) from the resulting sequence over \(N\) and expand the selected products. The intervals are disjoint, so the expanded product retains its order.

\section{Lifting through solvable normal subgroups}\label{sec:solvable}

We first prove the lifting assertion for a kernel of prime order.
We then treat elementary abelian kernels of higher rank by
interpolation, with separate arguments for orders four, eight
and nine.

\begin{theorem}\label{thm:prime}
Let \(P\) be a normal subgroup of prime order \(p\) in a finite group \(G\).
Then
\[
    \Eo_{|G|}(G)+1\le p\bigl(\Eo_{|G/P|}(G/P)+1\bigr).
\]
\end{theorem}

The action of \(G\) on \(P\) by conjugation is unrestricted.
We record possible products of short selections in the gaps between
the letters still available. Keeping each such set in its original
position lets us account for conjugation when we expand a selection
in the quotient.

Identify \(P\) with the additive group of \(\Fp\).
For a nonempty \(X\subseteq\Fp\) put \(w(X)=|X|-1\), and for
\(X\ne\Fp\) put \(\mu(X)=|X|^{-1}\sum_{x\in X}x\).
The empty sum of sets is \(\{0\}\).
By Cauchy--Davenport \cite{Davenport},
\[
  w(X+Y)\ge\min\{p-1,w(X)+w(Y)\}.
\]
Call a sum of nonempty sets minimal if it is proper and its weight
is the sum of their weights. Every partial sum of a minimal sum is
minimal. Also, if \(X+Y=X+Z\) and both sums are minimal, then
\(Y=Z\), by applying the inequality to \(X+(Y\cup Z)\).

We will use the identity
\begin{equation}\label{prime:means}
   \mu(X+Y)=\mu(X)+\mu(Y)
\end{equation}
for minimal sums, and hence by iteration for any number of summands.
It is immediate for a singleton summand. Otherwise \(p\) is odd.
If \(|X+Y|\le p-2\), Vosper's theorem \cite{Vosper} gives arithmetic
progressions \(X,Y\) with a common nonzero difference. Their means
are their midpoints, which add under taking the sum.
If \(X+Y=\Fp\setminus\{z\}\), then \(|X|+|Y|=p\), so
\(Y=\Fp\setminus(z-X)\). Summing the elements gives
\[
   \mu(X+Y)=z,\qquad |Y|\mu(Y)=|X|(\mu(X)-z),
\]
which again proves \eqref{prime:means}.

A progression of size \(k\) with \(2\le k\le p-2\) determines its
difference up to sign. Indeed, for difference \(\delta\), its overlap
with its translate by \(j\delta\), \(1\le j<p\), has size
\[
 \max\{0,k-j\}+\max\{0,k-p+j\}.
\]
This is \(k-1\) only for \(j=1,p-1\).

Write \(K=G/P\), \(m=|K|\), \(s=\Eo_m(K)\) and \(d=s+1\).
For \(1\le q\le p\) let \(W\) consist of \(N_q=qd-1\) ordinary
letters of \(G\) arranged on an oriented circle. Each gap between
successive letters carries a possibly empty list of nonempty subsets
of \(P\). Each set in a list contributes one mandatory factor chosen
independently from that set, in the indicated position. These factors
do not count toward the number of ordinary letters selected.

Call a selection of ordinary letters a return if its product projects
to \(1_K\). Let \(T(W)\subseteq P\) consist of the products obtained
from a return of \(qm\) ordinary letters and all mandatory factors,
allowing any cut between factors at which to begin reading.
Changing the cut conjugates the product and preserves its being
the identity. Such a return exists since \(N_q\ge qs\), so we can
take one return of \(m\) letters in each of \(q\) disjoint intervals
of \(s\) letters.

For a fixed return and cut, varying the mandatory factors gives a
translate of
\[
              \sum_A \alpha_A A,\qquad \alpha_A\in\Fp^\times ,
\]
where \(A\) ranges over all occurrences of sets in the lists.
Indeed, moving a factor to the left conjugates it by the preceding
ordinary product, and the factors in \(P\) commute. The same formula
holds on a linear interval with its internal gaps.

Put \(w(W)=\sum_A w(A)\). Call \(W\) admissible if \(0\notin T(W)\)
and \(w(W)\ge p-q\). The preceding translate and Cauchy--Davenport
give
\begin{equation}\label{prime:weight}
                p-q\le w(W)\le p-2.
\end{equation}
In particular \(q\ge2\) and all mandatory sets are proper.
From now on we work with admissible circles.

For an interval \(I\) of \(s\) or \(d\) consecutive ordinary letters,
include only the gaps strictly between its first and last letters.
Say that \(I\) crosses these gaps. Let \(B(I)\) be the set of
products of returns of \(m\) ordinary letters in \(I\), including
all these internal lists and reading from the beginning of \(I\).
Put
\[
 a(I)=\sum_{A\text{ internal to }I}w(A),\qquad
 D(I)=\sum_{A\text{ internal to }I} A .
\]
The translate formula and \eqref{prime:weight} give
\(w(B(I))\ge a(I)\).

Call a \(d\)-letter interval \(U\) rigid if \(w(B(U))=a(U)\)
and flexible otherwise. To remove a flexible \(U\), replace all its
letters and internal lists by a single mandatory set \(B(U)\).
The two boundary lists remain before and after this set in the
new gap. The resulting circle \(W'\) has \(N_{q-1}\) letters and
\[
   T(W')\subseteq T(W),\qquad
   w(W')=w(W)-a(U)+w(B(U))\ge p-(q-1).
\]
For the inclusion, expand the chosen member of \(B(U)\) into its
realization in \(U\). This restores \(m\) ordinary letters. A cut
beside that member can be placed at the corresponding end of the
expanded interval. Thus \(W'\) is admissible. In particular no
removal is possible at \(q=2\). Removals of disjoint flexible
intervals commute, since neither changes the other's internal lists.

For a rigid \(U\) define
\[
  c(U)=\mu(B(U))-\sum_{A\text{ internal to }U}\mu(A).
\]
Let \(I,J\) be its first and last \(s\) letters. Let \(L,R\) be
the sums of the sets in the first and last internal gaps of \(U\),
respectively. These gaps coincide if \(d=2\). We have
\begin{equation}\label{prime:slide}
             B(I)+R=B(U)=L+B(J).
\end{equation}
Indeed, omitting one endpoint gives each outer set as a subset of
\(B(U)\), since the additional factors are at an end of a product
in \(P\). Each outer set has at least \(1+a(U)=|B(U)|\) elements
by Cauchy--Davenport. Hence equality holds, with
\(w(B(I))=a(I)\), \(w(B(J))=a(J)\), and all the displayed sums,
including those defining \(L,R\), minimal. By \eqref{prime:means},
\begin{equation}\label{prime:value}
 c(U)=\mu(B(I))-\sum_{A\text{ internal to }I}\mu(A)
     =\mu(B(J))-\sum_{A\text{ internal to }J}\mu(A).
\end{equation}
Neighboring rigid intervals therefore have the same value via their
common \(s\) letters. Call an arc of at least \(d\) letters rigid if
every \(d\)-letter interval in it is rigid. It has a common value.

\begin{lemma}\label{prime:independence}
Remove flexible intervals until none remain. The common value on
the terminal circle is independent of the choices of removals.
\end{lemma}

\begin{proof}
The process terminates since \(q\) decreases and stays at least two.
First suppose there is a rigid arc of length at least \((q-1)d\)
and value \(c\). Every terminal circle then has value \(c\).
To see this, take a subarc of exactly \((q-1)d\) letters.
Any flexible interval contains a letter outside this subarc.
Cut at such a letter inside the interval being removed.
The subarc and the remaining letters are intervals in this linear
reading, so their intersection leaves a rigid arc of at least
\((q-2)d\) letters with unchanged internal gaps. Since a removal
requires \(q\ge3\), induction on \(q\) proves the assertion.

Now induct on \(q\) for the full statement. Two possible first
removals of disjoint intervals give the same terminal value by
commutation and induction. The same follows for any two first
removals if a third flexible interval is disjoint from both.
Otherwise, for two overlapping flexible intervals, their union
has at most \(2d-1\) letters. Its complementary arc has at least
\((q-2)d\) letters and is rigid. It persists after either removal.
The first assertion applied at parameter \(q-1\) proves agreement.
\end{proof}

Denote the value in Lemma~\ref{prime:independence} by \(c(W)\),
and write \(c=c(W)\). Call an \(s\)-letter interval \(I\) good if
\begin{equation}\label{prime:good}
                     c+D(I)\subseteq B(I).
\end{equation}
The sets in \(D(I)\) enter this formula in their original coordinates.

Goodness passes between neighboring \(s\)-letter intervals \(I,J\)
with rigid union \(U\). Indeed, if \(I\) is good, then
\(c+D(U)\subseteq B(I)+R=B(U)\) by \eqref{prime:slide}.
The left side has at least \(1+a(U)\) elements, so equality holds.
Thus \(L+(c+D(J))=L+B(J)\) with both sums minimal. Cancellation
gives \(c+D(J)=B(J)\). The converse follows by exchanging the ends.

\begin{lemma}\label{prime:rigid}
If there is no flexible interval, every \(s\)-letter interval is good.
\end{lemma}

\begin{proof}
If \(a(I)=0\) for some \(I\), then its mandatory sets and \(B(I)\)
are singletons. Equation~\eqref{prime:value} gives \(B(I)=c+D(I)\),
and goodness passes around the circle.

Otherwise every \(s\)-letter interval has positive internal weight.
Every \(d\)-letter interval \(U\) has a disjoint \(s\)-letter interval
since \(N_q\ge 2d-1\). Hence \(a(U)\le p-3\) and
\(|B(U)|\le p-2\). In \eqref{prime:slide} each of \(B(I),B(J)\)
has size at least two. If \(R\) is nonsingleton, Vosper's theorem
gives progressions \(B(I),R,B(U)\) of a common difference.
If \(R\) is a singleton, \(B(I)\) is a translate of \(B(U)\).
The same alternatives apply to \(L,B(J),B(U)\).

At least one gap has a nonsingleton sum. Use it first as \(R\)
and pass around the circle by \eqref{prime:slide}. Uniqueness up
to sign of the difference at each step shows that all \(B(I)\)
and all nonsingleton gap sums are progressions with one common
difference, reversing their directions when needed. Each gap sum
is minimal by using that gap as the last internal gap in
\eqref{prime:slide}. Adding these progressions gives \(D(I)\)
of size \(1+a(I)=|B(I)|\) with the same difference, since
\(1+a(I)<p\). By \eqref{prime:means} and \eqref{prime:value},
\(\mu(B(I))=c+\mu(D(I))\). Progressions of the same size and
difference are translates, and their means determine the
translation. Thus \(B(I)=c+D(I)\).
\end{proof}

\begin{lemma}\label{prime:realization}
For each specified gap of \(W\) there is a good \(s\)-letter interval
that does not cross it. Moreover, writing \(D(W)\) for the sum of all
mandatory sets, we have
\[
                  q\,c(W)+D(W)\subseteq T(W).
\]
\end{lemma}

\begin{proof}
Induct on \(q\). If no flexible interval exists, the first assertion
follows from Lemma~\ref{prime:rigid}. Take \(q\) disjoint \(s\)-letter
intervals and cut before the first. Each supplies \(c+D(I)\).
All remaining mandatory factors occur between these returns or at
the ends. Since the return products lie in \(P\), adding proves the
inclusion.

Now suppose there is a flexible interval. Remove one crossing the
specified gap if possible, and any other flexible interval otherwise.
The smaller circle has the
same value \(c\) by Lemma~\ref{prime:independence}. Apply the first
inductive assertion to the new gap. The good interval thus obtained
persists unchanged in \(W\). If it crosses the originally specified
gap, no flexible interval crossed that gap. Slide the good interval
backward one letter at a time until its last letter immediately
precedes the gap. At each step the union of the neighboring intervals
crosses the gap and is rigid, so goodness persists.

Starting with a good interval, slide forward until the first flexible
union \(U\) of two neighboring intervals. Such a union exists, and
its first \(s\) letters are good by propagation. Adding the last
internal gap at the end gives \(c+D(U)\subseteq B(U)\).
Now remove this particular \(U\) from \(W\). For the resulting circle
\(W'\) we have \(D(W')=D_{\rm out}+B(U)\), where \(D_{\rm out}\)
sums the original sets outside the internal gaps of \(U\).
By independence and induction,
\[
 q c+D(W)\subseteq(q-1)c+D_{\rm out}+B(U)
             \subseteq T(W')\subseteq T(W).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
Suppose a sequence \(S\) of length \(p(s+1)-1\) over \(G\) has
no selection of \(pm\) letters with product \(1_G\). Arrange \(S\) on a circle
with \(q=p\) and empty gap lists. Any identity product could be
rotated back to the original order, so this circle is admissible.
Lemma~\ref{prime:realization} gives \(0=p\,c(W)\in T(W)\),
a contradiction.
\end{proof}

\begin{corollary}\label{prime:supersolvable}
Every finite supersolvable group \(G\) satisfies
\(\Eo_{|G|}(G)\le 2|G|-1\).
\end{corollary}

\begin{proof}
Refine a normal series with cyclic factors to one with prime-order
factors, using characteristic subgroups of the cyclic factors.
Apply Theorem~\ref{thm:prime} successively to the quotients along
this series, starting with \(\Eo_1(1)=1\).
\end{proof}

For elementary abelian kernels of higher rank we work with
consecutive runs of selected positions.

A selection of consecutive blocks can be lifted from a quotient by treating
each maximal string of selected blocks as a single interval. This allows
the intervals to share a supply of extra positions. We first state the
lifting theorem and then establish the interpolation result it needs.

\begin{theorem}\label{thm:runs}
Let \(P\) be a nontrivial normal \(p\)-subgroup of a finite group \(G\),
where \(p\) is prime. Write \(h=|P|\), and let \(J\) be the augmentation
ideal of \(\Fp[P]\). If \(J^{D+1}=0\) for an integer \(D\ge0\) with
\(3D+1\le h\), then \(\EGZ(G/P)\) implies \(\EGZ(G)\).
\end{theorem}

A \emph{run} of a selection
\(S\subseteq[N]\) is a maximal nonempty interval contained in \(S\).
For each nonempty interval \(I\subseteq[N]\), let \(R_I(S)\) indicate
that \(I\) is a run of \(S\).

\begin{lemma}\label{runs:interpolation}
Suppose \(h\) is a power of \(p\), \(0\le D<h\) and \(N\ge h+3D\).
If a polynomial over \(\Fp\) of total degree at most \(D\) in the
indicators \(R_I\) vanishes on all selections of size \(h\), then it
vanishes on the empty selection.
\end{lemma}

Call the unselected positions \emph{cuts}. A path lists the cuts in
increasing order between two permanent endpoints \(0,N+1\). Its edges
join consecutive vertices of this list. For \(j\ge i+2\), the edge
\((i,j)\) occurs precisely when \([i+1,j-1]\) is a run. We allow
polynomials in all edge indicators, including those of unit edges.

Prescribing some interior vertices to be present and some to be absent
does not increase degree in the edge indicators. Indeed, keep the
remaining positions in their original order, with the two permanent
endpoints. Subdivide each potential edge on this shorter line at all
prescribed present vertices in its interior. An original edge indicator
restricts to the sum of the indicators of the shorter-line edges whose
subdivision contains that edge. Each realized edge belongs to exactly
one subdivision.

The interpolation argument uses binomial coefficients with
arbitrary integer upper arguments.

For \(t\in\mathbb Z\) and \(j\ge0\) use the integer coefficient
\(\binom tj=[z^j](1+z)^t\) before reduction modulo \(p\), taking a
formal power series when \(t<0\). For \(M,d\ge0\) with \(M\ge2d-1\),
let \(W_{M,d}(t)\) consist of arrays
\((c_I)_{I\subseteq[M],\,|I|\le d}\) over \(\Fp\) satisfying
\begin{equation}\label{runs:array}
 \sum_{\substack{J\supseteq I\\ |J|=j}}c_J
   =\binom{t-|I|}{j-|I|}c_I
     \qquad (|I|\le j\le d).
\end{equation}
Such an array defines a linear functional on multilinear polynomials
of degree at most \(d\) by \(\Lambda_c(\prod_{i\in I}X_i)=c_I\).
We call it normalized if \(c_\varnothing=1\). For \(0\le t\le M\),
evaluation at any binary vector of weight \(t\) gives a normalized
array. The reason for using arrays is that we will also need values
of \(t\) outside this range.

\begin{lemma}\label{runs:markers}
For every integer \(t\) there is a normalized array in \(W_{M,d}(t)\).
When \(M=2d\) and \(d\ge1\), the subspace with
\(c_\varnothing=0\) is spanned by the following arrays.
Take adjacent indices \(a,b\) and an array
\(u\in W_{M-2,d-1}(t-1)\) on the other indices. Put
\[
 c_{I\cup\{a\}}=u_I,\qquad c_{I\cup\{b\}}=-u_I
 \qquad (I\subseteq[M]\setminus\{a,b\},\ |I|\le d-1),
\]
with all other entries zero. The resulting functional sends \(F\) to
\[
 \Lambda_u\bigl(F|_{X_a=1,X_b=0}-F|_{X_a=0,X_b=1}\bigr).
\]
\end{lemma}

\begin{proof}
Call \(A=\{a_1<\cdots<a_s\}\subseteq[M]\) a ballot set if
\(a_i\ge2i\) for each \(i\), and include the empty set.
In the free abelian group with basis \(e_J\) indexed by the
\(j\)-subsets of \([M]\), an integral basis is given by
\begin{equation}\label{runs:ballot}
 b_{A,j}=\sum_{\substack{J\supseteq A\\|J|=j}}e_J,
 \qquad A\text{ ballot},\quad |A|\le\min(j,M-j).
\end{equation}
To prove this, induct on \(M\), with level zero immediate. For
\(1\le j\le M/2\), split the coordinates according to whether \(J\)
omits or contains \(M\). The vectors with \(M\notin A\) project onto
the basis for level \(j\) on \([M-1]\) in the first part. At \(M=2j\)
this uses the fact that a ballot set of size \(j\) must contain \(M\).
The vectors with \(M\in A\) vanish in the first part and give the
basis for level \(j-1\) in the second part after deleting \(M\).
This proves the claim by block triangularity. For \(j>M/2\),
complementation of the coordinate sets sends \(b_{A,j}\) to
\(\sum_{S\subseteq A}(-1)^{|S|}b_{S,M-j}\) by inclusion-exclusion.
Every subset of a ballot set is ballot, so this change of basis is
triangular with diagonal entries \(\pm1\). Thus \eqref{runs:ballot}
also gives a basis over \(\Fp\).

Prescribe \(c_A\) freely for all ballot sets of size at most \(d\).
Define the level-\(j\) array by prescribing its pairing with each
\(b_{A,j}\) in \eqref{runs:ballot} to be
\(\binom{t-|A|}{j-|A|}c_A\). These prescriptions agree at level
\(|A|\) since \(b_{A,|A|}=e_A\). To check \eqref{runs:array}
for \(|I|=i<j\), sum both sides over \(I\) containing a fixed
ballot set \(A\) from the level-\(i\) basis. This \(A\) also occurs
at level \(j\), since \(i\le d-1\le M-j\). The two sums agree by
\[
 \binom{j-|A|}{i-|A|}\binom{t-|A|}{j-|A|}
  =\binom{t-i}{j-i}\binom{t-|A|}{i-|A|}.
\]
The identity holds for all integer \(t\) by polynomial identity over
the rationals. The basis property proves the equations, and conversely
the equations force all the prescribed pairings. In particular,
the ballot entries are free coordinates and we may set
\(c_\varnothing=1\).

The difference construction in the statement satisfies
\eqref{runs:array} for any distinct \(a,b\). If \(I\) contains
neither, the terms cancel in pairs. If it contains both, all terms
vanish. If it contains one, the equation reduces to that for \(u\)
with the corresponding sign. The formula for the functional follows
on monomials, and the difference inside \(\Lambda_u\) has degree
at most \(d-1\).

Now let \(M=2d\). For a nonempty ballot set
\(A=\{a_1<\cdots<a_s\}\), match each \(a_i\) to a distinct
\(b_i<a_i\) outside \(A\), choosing \(b_1=a_1-1\).
This is possible successively since \(a_i-i\ge i\) positions
below \(a_i\) lie outside \(A\). Start with a normalized array in
\(W_{2d-2s,d-s}(t-s)\) on the unmatched positions. Apply the
difference construction to adjoin the pairs one by one, adding
\((a_1,b_1)\) last. The final pair is adjacent. The resulting
array vanishes below level \(s\), has entry one at \(A\), and
at level \(s\) all its other nonzero entries are lexicographically
earlier than \(A\). Indeed they replace some \(a_i\)'s by their
smaller partners. Ordered by size and then lexicographically,
the nonempty ballot coordinates thus give a triangular matrix
with diagonal entries one. This proves spanning.
\end{proof}

We will use two extensions of an array to a new variable.
Prescribing the variable to be zero gives the same parameter \(t\)
by setting all entries involving it to zero. Prescribing it to be
one raises the parameter to \(t+1\) by setting
\(c_{I\cup\{\mathrm{new}\}}=c_I\). Both rules preserve normalization.
They follow from \eqref{runs:array}, using Pascal's identity in
the second case when \(I\) omits the new variable.

We now apply this interpolation to the cut positions of a path.

\begin{lemma}\label{runs:path}
Let \(f\) be a polynomial over \(\Fp\) of degree at most \(d\) in
the edge indicators of a path. Suppose \(f\) vanishes on all paths
with exactly \(3d\) interior cuts. Fix a set \(B\) of at least
\(2d\) interior cuts and \(2d\) further positions called markers,
with a member of \(B\) between consecutive markers. Form paths
whose interior cuts consist of \(B\) and any subset of the markers.
Let \(F\) be the resulting function of the binary variables indicating
which markers are present, in their order on the line.
Its multilinear representative has degree at most \(d\), and for
\(t=3d-|B|\) we have
\[
               \Lambda_c(F)=0
     \qquad\text{for every normalized }c\in W_{2d,d}(t).
\]
\end{lemma}

\begin{proof}
Each gap between successive fixed cuts, including the exterior gaps,
contains at most one marker. Every edge indicator is therefore
constant, a marker variable or its complement. Reducing positive
powers of a variable to the first power gives the degree bound.
The multilinear representative is unique, as is seen by successively
setting variables to zero and one.

Induct on \(d\). At \(d=0\) the constant polynomial vanishes on the
path with no interior cuts. For \(d\ge1\) we first prove that
\(\Lambda_c(F)\) is independent of the normalized array. By
Lemma~\ref{runs:markers} it suffices to compare the settings
\((1,0)\) and \((0,1)\) at successive markers \(x<y\) under a
functional \(\Lambda_u\) on the other markers, with
\(u\in W_{2d-2,d-1}(t-1)\). We may take \(u\) normalized since
normalized arrays exist and span this space by subtraction.

List the fixed cuts between the two markers as
\[
              x=w_0<w_1<\cdots<w_l<w_{l+1}=y,
              \qquad l\ge1 .
\]
The two settings use the entire list except for \(y\) and \(x\),
respectively. Move the omission from \(y\) to \(x\) one step at a
time. In each exchange the paths have \(|B|\) common interior cuts
apart from the remaining markers. The immediate common neighbors
to the left and right of the exchanged pair are independent of the
remaining markers. Indeed all other positions in the list are
present, and beyond the list a fixed cut or permanent endpoint
precedes any further marker in that direction. At most one of the
two neighbors lies outside the list, since \(l\ge1\).

Freeze the two neighbors. If one is a permanent endpoint, freeze
one additional common interior cut so that exactly two interior
cuts are frozen. We can do this while retaining an unfrozen
separator between successive remaining markers. Separators on
the same side of the list are unaffected by freezing the neighbors.
If markers remain on both sides, there was a separator on each
side of the list and at most one of these was frozen. In the
endpoint case we may first protect one separator in each of the
at most \(\max(0,2d-3)\) required gaps. Among the \(|B|\ge2d\)
common interior cuts there is still a second cut to freeze.

Use just the \(|B|-2\) unfrozen common cuts and the \(2d-2\)
remaining markers as the available interior positions of a smaller
path. For any path on these positions, insert the two frozen cuts
and one or the other member of the exchanged pair. The difference
of the resulting evaluations of \(f\) has degree at most \(d-1\)
in the smaller path's edge indicators. Indeed, the two expansions
differ only between the frozen neighbors, where the edges are
constant in each expansion. Every surviving monomial in the
difference uses at least one such factor. The other edge indicators
restrict to linear combinations of edge indicators as above.

This difference vanishes on every smaller path with \(3(d-1)\)
interior cuts, since each expansion adds three. The unfrozen
common cuts and remaining markers meet the induction hypotheses,
and the new parameter is \(3(d-1)-(|B|-2)=t-1\).
Thus \(\Lambda_u\) gives zero on each exchange. Summing proves
independence of \(c\).

We now prove that the common value is zero by induction on
\(|B|\). At \(|B|=2d\) we have \(t=d\), so we can evaluate at
an actual choice of \(d\) markers. Suppose \(|B|>2d\). Some
\(z\in B\) has at most one marker in the two gaps immediately
adjacent to it, since otherwise all \(|B|+1\) gaps would contain
markers. Remove \(z\) from \(B\) and replace a marker \(x\) by
\(z\), taking \(x\) from the merging gaps if possible and any
marker otherwise. The new markers remain separated.

On the \(2d-1\) common markers take a normalized array of degree
\(d\) and parameter \(t\) by Lemma~\ref{runs:markers}. Extend it
by prescribing \(x=0\) in the old problem and \(z=1\) in the
new one. These extensions have the required parameters \(t\)
and \(t+1\) respectively. The two evaluations agree since the
paths coincide for every assignment on the common markers.
The new evaluation is zero by induction on \(|B|\), which
completes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{runs:interpolation}]
We may take \(N=h+3D\) by leaving all later positions unselected.
Every run indicator then restricts to zero or to the corresponding
indicator on the shorter line. The case \(D=0\) is immediate.
For \(D>0\) the edge polynomial vanishes on all paths with \(3D\)
interior cuts. Take the markers \(1,3,\ldots,4D-1\) and put all
other positions in \(B\). These positions fit since \(h>D\), and
\(|B|=h+D\ge2D\).

Here \(t=2D-h\). The array with every entry one belongs to
\(W_{2D,D}(t)\), since for \(0\le i\le j\le D\)
\[
       \binom{2D-i}{j-i}=\binom{2D-h-i}{j-i}
                  \quad\text{in }\Fp .
\]
Indeed \((1+z)^h=1+z^h\) in this characteristic and \(j-i<h\).
This array evaluates at all markers present. Lemma~\ref{runs:path}
therefore gives zero on the path with all interior cuts, which
corresponds to the empty selection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:runs}]
Put \(m=|G/P|\) and assume \(\EGZ(G/P)\). By \eqref{eq:extend},
for each \(r\ge1\) any \((r+1)m-1\) consecutive terms contain
\(rm\) terms with product in \(P\).

Let \(N=h+3D\). In the given sequence of \(2hm-1\) letters
take \(N\) consecutive cells of \(m\) letters each, followed by
\(m-1\) more letters. This fits since \(N+1\le2h\). For every
interval \(I\) of \(r\) cells, use its letters and the first
\(m-1\) letters following it. In this extended interval fix a
selection of \(rm\) letters whose product \(a_I\) belongs to
\(P\). Distinct runs of any cell selection have at least one
intervening cell. Their extended intervals are therefore disjoint
and occur in the required order. In particular, choosing \(h\)
cells gives a selection of \(hm\) letters.

In the group algebra \(\Fp[P]\) form
\[
            \prod_I\bigl(1_G+R_I(a_I-1_G)\bigr)
\]
over all nonempty cell intervals in increasing order of their left
endpoints, breaking ties arbitrarily. On any cell selection this
evaluates to the group element given by the chosen letters in
their original order, since precisely the runs contribute.
The augmentation ideal consists of elements whose coefficients
sum to zero, so \(a_I-1_G\in J\). As \(J^{D+1}=0\), the
coefficient of \(1_G\) in the displayed product is a scalar
polynomial of degree at most \(D\) in the run indicators.
Its value at the empty selection is one. By
Lemma~\ref{runs:interpolation} it is nonzero at some selection
of \(h\) cells. The corresponding \(hm=|G|\) letters have
product \(1_G\), as required.
\end{proof}

\begin{remark}\label{runs:elementary}
For \(P=C_p^a\), sending \(X_i\) to the \(i\)th basis generator
minus \(1_G\) gives an isomorphism
\[
       \Fp[X_1,\ldots,X_a]/(X_1^p,\ldots,X_a^p)
                   \ \cong\ \Fp[P].
\]
The images generate, their \(p\)th powers vanish, and both sides
have dimension \(p^a\). Thus \(J\) corresponds to the ideal of
positive-degree terms and we may take \(D=a(p-1)\).
The condition \(p^a\ge3a(p-1)+1\) holds for \(p=2\) and
\(a\ge4\), for \(p=3\) and \(a\ge3\), and for \(p\ge5\)
and \(a\ge2\), with equality at \(P=C_5^2\).
\end{remark}

For the next two propositions, let \(P\) be a normal elementary abelian \(2\)-subgroup of \(G\), written additively, and put \(m=|G/P|\). Call a subsequence whose product belongs to \(P\) a \emph{return}, and call its product in \(G\) its \emph{value}. On a circle, the value of a return in a specified interval is taken from the beginning of that interval.

\begin{proposition}\label{thm:four}
If \(P\cong C_2^2\), then
\[
             \Eo_{|G|}(G)+1\le4\bigl(\Eo_m(G/P)+1\bigr).
\]
\end{proposition}

\begin{proof}
Let \(s=\Eo_m(G/P)\), \(d=s+1\) and \(N=4s+3\). Suppose there is a sequence of length \(N\) with no ordered product-one subsequence of length \(4m\). Read the sequence on a circle.

\smallskip
\noindent\emph{Disjoint intervals.}
Let \(U,V\) be disjoint intervals of length \(d\). Suppose that there are two \(m\)-term returns of distinct values \(u_0,u_1\) in \(U\) and two of distinct values \(v_0,v_1\) in \(V\). Put \(h=u_0+u_1\) and \(k=v_0+v_1\). We claim that \(h=k\). Interchange \(U,V\) if necessary, and cut the circle to obtain \(U I V J\), where \(l=|I|\le |J|\). Thus \(|I|+|J|=2s+1\), \(l\le s\) and \(|J|\ge s+1\).

For an arbitrary \(2m\)-term return in \(I J\), let \(x,y\in G\) be its partial products on \(I,J\). Inserting the returns from \(U,V\) gives four values
\[
            u_a x v_b y=u_a + x\cdot v_b + (xy)
                 \qquad (a,b\in\{0,1\}),
\]
where \(x\cdot v=xvx^{-1}\) and \(xy\) on the right is one vector in \(P\).
If \(h\) and \(x\cdot k\) were different, they would be a basis of \(P\), and one of the four values would be zero. Consequently every such return satisfies
\begin{equation}\label{eq:direction}
                      x\cdot k=h .
\end{equation}

For \(0\le r\le l\), let \(X_r\) consist of the last \(r\) terms of \(I\) and the first \(s-r\) terms of \(J\). Fix an \(m\)-term return in \(X_r\) and let \(p_r\) be its partial product on \(I\). For \(r<l\), the complement of \(X_r\cup X_{r+1}\) on the circle \(I J\) is an interval of length \(s\) read from the end portion of \(J\) into the beginning of \(I\). Choose an \(m\)-term return there with partial product \(b\) on \(I\). It combines with either of the two fixed returns to give a \(2m\)-term return in \(I J\), by cyclic invariance in the quotient. By \eqref{eq:direction},
\[
                    (b p_r)\cdot k=h=(b p_{r+1})\cdot k .
\]
Cancel the action of \(b\). Since \(p_0=1\), we obtain \(p_l\cdot k=k\).
The complement of \(X_l\) lies in \(J\) and has length \(s+1\), so a further application of \eqref{eq:direction} gives \(p_l\cdot k=h\). This proves the claim.

\smallskip
\noindent\emph{Changes of value.}
Index the starts modulo \(N\). For each \(i\) choose an \(m\)-term return of value \(a_i\) in the interval of length \(s\) starting at \(i\). No four starts with successive cyclic gaps at least \(s\) can have values summing to zero, since their intervals are disjoint.
Call \(i\) a change if \(a_i\ne a_{i+1}\), and call \(a_i+a_{i+1}\) its direction. By the claim, two changes at circular distance at least \(s+1\) have the same direction.

There is a change, since four equal values sum to zero. If all changes have one direction \(h\), all values lie in a pair \(\{a,a+h\}\). At a change \(i\), choose three disjoint intervals of length \(s\) outside the \(d\)-term interval starting at \(i\), possible since \(N-d=3s+2\). Completing these three with either start \(i\) or \(i+1\) gives two sums in \(\{0,h\}\) differing by \(h\), a contradiction.

If the changes are pairwise at distance at most \(s\), represent them in \([-s,s]\) about one change. The extreme representatives differ by at most \(2s<N/2\), hence by at most \(s\). Outside this arc there are at least \(N-s\) consecutive starts of constant value, which allow four starts spaced \(s\) apart. We may therefore fix two changes at distance at least \(s+1\) with common direction \(h\).

Take a change of another direction as origin. All changes of direction \(h\) have representatives in \([-s,s]\). The extreme ones differ by \(L\) with \(s+1\le L\le 2s\). After translation let these extremes be \(0,L\). Every change of a different direction lies in \([L-s,s]\), since it is within distance \(s\) of both extremes and \(N-L>2s\). Thus \(a_{L+1},\ldots,a_N\) are equal to some \(a\), with \(a_N=a_0\), and
\[
       a_1=a_L=a+h,\qquad
       a_i\in\{a,a+h\}\quad (i\in[1,L-s]\cup[s+1,L]).
\]
For \(1\le i\le L-s\), take \(j=i+s\), or \(j=i+s+1\) if the latter is at most \(L\). The starts \(i,j,j+s,j+2s\) have successive cyclic gaps at least \(s\). The last two values are both \(a\), so \(a_i\ne a_j\).
It follows that \(a_{i+s}=a_{i+s+1}\) for \(1\le i<L-s\). Hence \(a_{s+1}=\cdots=a_L\), whereas the comparison at \(i=1\) gives \(a_1\ne a_{s+1}\). This contradicts \(a_1=a_L\).
\end{proof}

\begin{proposition}\label{thm:eight}
If \(P\cong C_2^3\), then \(\EGZ(G/P)\) implies \(\EGZ(G)\).
\end{proposition}

\begin{proof}
Assume \(\EGZ(G/P)\), and suppose that a sequence on a circle of length \(N=16m-1\) has no ordered product-one subsequence of length \(8m\).
Put \(d=2m\). In the interval of length \(d-1\) starting at \(i\), fix an \(m\)-term return of value \(a_i\). Set \(b_j=a_{jd}\) with indices modulo \(N\). Since \(8d\equiv1\pmod N\), if \(b_j=x\ne y=b_{j+8}\), the two returns lie in a common interval \(U\) of length \(d\) starting at \(jd\).

We prove that no three entries at distinct positions among
\begin{equation}\label{eq:seven}
                 b_{j+1},\ldots,b_{j+7}
\end{equation}
sum to \(x\) or \(y\). Let \(V\) be the complementary interval of length \(14m-1\). On \(P=\mathbb F_2^3\) the point indicator of \(z\) is
\[
               \delta_z(u)=\prod_{\nu=1}^{3}(1+u_\nu+z_\nu).
\]
The cubic terms cancel in \(f=\delta_x+\delta_y\), which vanishes on all values of \(7m\)-term returns in \(V\). Otherwise the corresponding return in \(U\) completes the required selection.

Partition \(V\) into thirteen cells of length \(m\) followed by \(m-1\) further terms. For each interval \(I\) of \(r\) cells fix an \(rm\)-term return of value \(v_I\) in its cells and the next \(m-1\) terms, using \eqref{eq:extend}. For the singletons at the seven odd cells use the returns in \eqref{eq:seven}, whose starts are \(d\) positions apart. The polynomial
\[
                          f\left(\sum_I R_I v_I\right)
\]
has degree at most two in the run indicators. Distinct runs give disjoint extended intervals. Hence the polynomial vanishes on every selection of seven cells, that is, on every path with six interior cuts.

Fix three odd cells and use these and a fourth odd cell as markers in Lemma~\ref{runs:path}, making the other nine cells fixed cuts. The parameter of \(W_{4,2}\) is \(6-9=-3\). Evaluation at a single marker present is a normalized array for this parameter, since
\[
             \binom{1-i}{k-i}\equiv\binom{-3-i}{k-i}\pmod2
                         \qquad(0\le i\le k\le2)
\]
by \((1+z)^4=1+z^4\) in characteristic two. Make just the fourth marker a cut. The three specified cells are now separate singleton runs. The lemma gives zero on this selection, proving the claim.

Project onto \(P/\langle x+y\rangle\), of order four. No entry in \eqref{eq:seven} can have the common image of \(x,y\). Indeed, two among the other six entries would have equal images, giving a forbidden triple. Thus whenever \(b_j\ne b_{j+8}\), neither endpoint occurs in the interior of this nine-term sequence.

If such unequal endpoints exist, the seven interior entries use at most six values. Choose \(b_l=b_{l+k}\) with \(1\le k<8\). The rule gives \(b_l=b_{l+8}\), then \(b_{l+k}=b_{l+k+8}\), since in each case the left endpoint is repeated in the interior. Iteration gives \(b_{l+8t}=b_l\) for every \(t\ge0\). As \(\gcd(8,N)=1\), this forces constancy, a contradiction. If there are no unequal endpoints, the same coprimality gives constancy directly. The eight equal values \(b_0,\ldots,b_7\) come from disjoint intervals and sum to zero. This proves the proposition.
\end{proof}

It remains to treat an elementary abelian kernel of order nine.

\begin{proposition}\label{thm:nine}
Let \(P\) be a normal subgroup of a finite group \(G\), with
\(P\cong\mathbb F_3^2\). Then \(\EGZ(G/P)\) implies \(\EGZ(G)\).
\end{proposition}

Here the action of \(G\) on \(P\) can be arbitrary. We obtain products
in \(P\) on disjoint intervals and combine them using the following
finite lemma. We give a computer-assisted proof of the lemma below.

\begin{lemma}\label{nine:circle}
Number the cells of a circle \(0,\ldots,17\) in cyclic order.
Give each interval \(I\) of one through five cells an arbitrary
label \(\lambda(I)\in V=\mathbb F_3^2\). One can select nine cells
so that every maximal run of selected cells has length at most five
and the sum of the labels of the maximal runs is zero.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{thm:nine} assuming
Lemma~\ref{nine:circle}]
Put \(m=|G/P|\). The hypothesis and \eqref{eq:extend} give
\[
              \Eo_{rm}(G/P)\le (r+1)m-1\qquad(r\ge1).
\]
Arrange the \(18m-1\) letters of a sequence over \(G\) on a circle in
their given order. Divide the circle into eighteen consecutive cells,
one with \(m-1\) letters and the others with \(m\) each.

For an interval \(I\) of \(r\) cells, \(1\le r\le5\), extend it
into the following cell to obtain exactly \((r+1)m-1\) letters.
If \(I\) contains the short cell, use the whole next cell. Otherwise
use the first \(m-1\) letters of that cell. This also works when
\(m=1\) and the short cell is empty. Fix a choice of \(rm\) letters
in the extended interval with product in \(P\), reading in circular
order from the beginning of \(I\). Use that product as \(\lambda(I)\)
under an identification \(P\cong V\).

Apply Lemma~\ref{nine:circle}. The extended intervals for the maximal
runs are disjoint, since each uses at most the one unselected cell
immediately following it in addition to its own cells. Cutting before
one of the runs, we obtain \(9m\) letters whose product is the
product of the run labels in \(P\), hence \(1_G\). Returning the cut
to the original starting point cyclically permutes the selected
factors, preserving the identity.
\end{proof}

We prove Lemma~\ref{nine:circle} by excluding every labeling that
avoids the conclusion. For a proposed run \(I\) of length \(k\)
call \(I\) together with its following cell a \emph{block}.
It occupies \(k+1\) cells, contributes \(k\) selected cells and
has label \(\lambda(I)\). Proposed runs occur as precisely the
maximal runs of a selection if and only if their blocks are disjoint.
Indeed, choosing just the proposed runs leaves the last cell of each
block unselected, separating successive runs. We therefore seek
disjoint blocks contributing nine selected cells and label sum zero.

Group the cells into pairs
\(B_i=(2i,2i+1)\) with \(i\) modulo nine. First assign the eighteen
labels
\[
         u_i=\lambda([2i,2i]),\qquad
         x_i=\lambda([2i,2i+2]),
\]
where the intervals are inclusive and cell indices are modulo
eighteen. Their blocks occupy \(B_i\) and \(B_i\cup B_{i+1}\),
respectively. Encode \((a,b)\in V\) by \(a+3b\), using
\(a,b\in\{0,1,2\}\). A set of vectors is stored as a nine-bit
mask with a bit at each member's index. Similar masks record subsets
of pairs or cells. Addition is coordinatewise modulo three, and
the computation uses tables of translations and negations of sets.

Even rotations and the reflection \(j\mapsto-j\) preserve avoidance
by transporting the labels of the intervals. On \(u\) these give all
cyclic shifts in both orientations. For any invertible linear map
\(A\) on \(V\) and \(c\in V\), the change
\[
               \lambda(I)\longmapsto A\lambda(I)+|I|c
\]
also preserves avoidance, since nine selected cells contribute
\(9c=0\). On \(u\) this allows every common affine transformation.

Take \(u\) lexicographically least under these symmetries. It starts
with zero. Its first nonzero label, if any, is 1, and its first label
outside the span of 1, if any, is 3. Indeed the two new independent
vectors can be sent to the first and second coordinate vectors,
respectively. The routine \texttt{Gen} enumerates these possibilities
by allowing the labels \(0,1\) while the prefix has span zero,
\(0,1,2,3\) while the span has dimension one, and all nine thereafter.
The routine \texttt{Canon} compares each tuple with every shift in
either orientation, subtracting the new initial vector and applying
each of the \(8\cdot6=48\) linear maps given by ordered bases.
No restriction on \(x\) is imposed by this normalization.

Using all nine singleton blocks shows that \(\sum_i u_i\ne0\)
is necessary. More generally, choose a matching \(M\) on the cycle
of nine pairs, indexing each edge by its starting vertex \(i\).
Replace the singleton blocks at \(i,i+1\) by the block for \(x_i\)
on each such edge. This adds one selected cell per edge. Omit a
set \(Z\) of \(|M|\) singleton blocks outside the endpoints of \(M\).
These are all ways to select nine cells with the assigned blocks.
They require \(3|M|\le9\), and their sums are
\[
       \sum_{i\notin Z}u_i+\sum_{i\in M}\Delta_i,\qquad
       \Delta_i=x_i-u_i-u_{i+1}.
\]
For each nonempty matching, precompute the forbidden sums of its
differences by negating the first sum over all permitted \(Z\).
The routine \texttt{GenX} tries all nine values of each \(\Delta_i\)
in increasing order of \(i\), testing a matching as soon as its last
difference is assigned. A forbidden sum excludes that branch.

For a surviving \(u,x\) and a set \(S\) of available pair indices
let \(P(S,t)\) be the set of sums using only the assigned blocks
inside those pairs and selecting exactly \(t\) cells. We have
\(P(S,0)=\{0\}\) and \(P(S,t)=\varnothing\) if \(t<0\) or
\(2t>3|S|\), since each assigned block selects either one cell
in a pair or three cells in two pairs. For \(j\in S\) put
\(S'=S\setminus\{j\}\).
The routine \texttt{P} takes the union of
\[
\begin{aligned}
 &P(S',t),\qquad u_j+P(S',t-1),\\
 &x_j+P(S'\setminus\{j+1\},t-3) &&\text{if }j+1\in S,\\
 &x_{j-1}+P(S'\setminus\{j-1\},t-3) &&\text{if }j-1\in S.
\end{aligned}
\]
These alternatives leave \(B_j\) unused or specify the unique
block meeting it. The results are cached separately for each \(u,x\).

For each \(j\) consider the five-cell run starting at \(2j\).
Its block occupies \(B_j,B_{j+1},B_{j+2}\). On the six remaining
pairs \(S\), if \(P(S,4)=V\), every label for this run can be
canceled. In that case discard \(u,x\).

There remain thirty-six unassigned runs of length at most three.
For such a run \(I\) let \(S_I\) consist of the pairs disjoint from
its block. Its label must belong to the domain
\[
               D_I=V\setminus\bigl(-P(S_I,9-|I|)\bigr).
\]
For two of these runs \(I,J\) with disjoint blocks, the sum of
their labels must belong to
\[
         A_{IJ}=V\setminus\bigl(-P(S_I\cap S_J,9-|I|-|J|)\bigr).
\]
In both formulas the excluded vectors would complete a selection
of nine cells with sum zero. Consequently we may replace \(D_I\)
by
\[
          D_I\cap\bigcup_{b\in D_J}(A_{IJ}-b).
\]
This retains every value used by an avoiding labeling, since the
value at \(J\) in that labeling is a witness. Order the runs by
length and then by starting cell. For each run in order the program
tests its disjoint partners earlier in the list, updating first the
current domain and then the partner's. It then repeats the restrictions
over all ordered pairs until the domains stabilize. An empty domain
at any stage rules out \(u,x\).

The final search takes the thirty-six surviving
domains and adds all thirty-six runs of lengths four and five with
initial domain \(V\). At each node choose an unassigned run \(I\)
with a singleton domain if possible. Otherwise minimize the sum of
domain size and run length. Break ties by length and then by starting
cell.

Removing the block of \(I\) leaves a line of \(l=17-|I|\) cells,
beginning just after this block. Let \(F(s,t)\) be the set of sums
from disjoint already assigned blocks in the first \(s\) cells of
the line, selecting exactly \(t\) cells. Define \(H(s,t)\) on the
last \(s\) cells in the same way. For \(s=0\) the only sum is zero
at \(t=0\). Negative counts give empty sets. The routine
\texttt{Line} computes the prefix table by
\[
 F(s,t)=F(s-1,t)\ \cup\
    \bigcup_J\bigl(\lambda(J)+F(s-|J|-1,t-|J|)\bigr),
\]
where \(J\) ranges over assigned runs whose blocks lie in that prefix
and end at its last cell. This cell is either unused or ends exactly
one such block. The suffix recurrence uses blocks beginning at the
first cell of the suffix. Only counts \(0\le t\le9\) are needed.

Exclude from \(D_I\) the set \(-F(l,9-|I|)\). For every other
unassigned run \(J\) whose block lies in the line, let \(a,b\) be
the lengths of the prefix and suffix left by removing that block.
With \(r=9-|I|-|J|\), the forbidden sums for this pair of labels
form the set
\[
        Q_{IJ}=-\bigcup_{h=0}^{r}\bigl(F(a,h)+H(b,r-h)\bigr).
\]
For \(r<0\) the union is empty. The two portions of the line are
separated by the block of \(J\), so every excluded sum has a
completion by disjoint assigned blocks. If \(Q_{IJ}=V\), abandon
the node. For each remaining candidate \(y\) at \(I\), delete
\(Q_{IJ}-y\) from the domain at every such \(J\). Recurse with
\(\lambda(I)=y\) on every choice leaving all domains nonempty,
restoring the prior assignment and domains between choices.

Every test thus preserves any avoiding labeling consistent with
the assignments so far. A complete assignment reaching the end
of the search would raise an exception. There is no branch limit.
The first count is taken immediately after normalization of \(u\), before testing \(\sum_i u_i\ne0\). The next four counts record the pairs surviving each stage. The node count includes all the calls to the recursive
extension routine over all stabilized tuples.
\[
\begin{array}{lr}
 \text{Representatives of }u & 50{,}962\\
 \text{Pairs }u,x\text{ after matching tests} & 1{,}992{,}784\\
 \text{After five-cell and individual domain tests} & 712{,}944\\
 \text{After the first pass over disjoint pairs} & 262{,}698\\
 \text{After stabilization} & 243{,}100\\
 \text{Extension nodes visited} & 84{,}668{,}511\\
 \text{Complete extensions surviving} & 0
\end{array}
\]
The absence of a surviving extension proves Lemma~\ref{nine:circle}
and hence Proposition~\ref{thm:nine}. The ancillary files
\texttt{Run18.cs} and \texttt{Run18Extension.cs} implement the
search. The script \texttt{verify-circle.ps1} checks all seven
counts. \qed

The preceding results cover all elementary abelian kernels.

\begin{proof}[Proof of Theorem~\ref{thm:solvable}]
Induct on \(|R|\), the case \(R=1\) being immediate. Choose a minimal nontrivial normal subgroup \(P\) of \(G\) contained in \(R\).
Since \(P\) is solvable, its commutator subgroup is proper and characteristic, hence trivial. For a prime \(p\) dividing \(|P|\), the elements annihilated by \(p\) form a nontrivial characteristic subgroup. Thus \(P\cong C_p^a\) for some \(a\ge1\).
Apply induction to \(R/P\) in \(G/P\) to obtain \(\EGZ(G/P)\).

If \(a=1\), apply Theorem~\ref{thm:prime}. For \(a\ge2\) and \(p^a\ge3a(p-1)+1\), Theorem~\ref{thm:runs} and Remark~\ref{runs:elementary} apply. The remaining groups are \(C_2^2,C_2^3,C_3^2\), covered by Propositions~\ref{thm:four}, \ref{thm:eight} and \ref{thm:nine}, respectively. This gives \(\EGZ(G)\). Taking \(R=G\) proves the assertion for solvable groups.
\end{proof}

\section{Ordered products of prescribed length}\label{sec:lengths}

We turn to arbitrary finite groups. The principal observation is that a small product set at a single length forces a sequence of translates at consecutive lengths in a suitable interval. We shall use the same observation twice, first to prove Theorem~\ref{thm:multiple} and then to bound the orders of the possible simple factors in Theorem~\ref{thm:finite}.

For nonempty finite subsets \(B,C\) of a group, we use the Scherk--Kemperman inequality \cite{Kemperman} in the following form. If an element of \(BC\) has a unique representation as \(bc\), with \(b\in B\) and \(c\in C\), then
\begin{equation}\label{eq:sk}
                         |BC|\ge |B|+|C|-1 .
\end{equation}

\begin{lemma}\label{lem:local}
Suppose that a sequence \(S\) has an interval \(I\) with
\(h=|\Pi_s(I)|\le\min(s,|I|-s)\) for some \(s\).
Among such pairs \(I,s\), maximize \(d=|I|-2h+1\), and subject to this minimize \(h\).
Write \(a,z\) for the first and last terms of \(I\). There is a set \(D\subseteq G\) of size \(h\) with \(1_G\in D\), \(aD=Dz\), and
\begin{align}
       \Pi_j(I)&\subseteq Dz^j &&(0\le j\le |I|),\label{eq:localall}\\
       \Pi_j(I)&=Dz^j &&(h-1\le j\le h+d).\label{eq:localmid}
\end{align}
\end{lemma}

\begin{proof}
For \(1\le y<h\), every interval \(T\) of length \(2y+d-1\) satisfies
\begin{equation}\label{eq:shorter}
           |\Pi_j(T)|\ge y+1\qquad (y\le j\le y+d-1).
\end{equation}
Otherwise the excess \(|T|-2|\Pi_j(T)|+1\) would exceed \(d\) or attain \(d\) at a smaller cardinality. If \(h=1\), comparing any two adjacent terms with the same \(s-1\) other positions shows that \(I\) is constant. Take \(D=\{1_G\}\).

Let \(h\ge2\) and \(B=\Pi_s(I)\). After we omit both endpoints, the set \(E\) of products of \(s-1\) terms has size at least \(h\) by \eqref{eq:shorter}. Both \(aE\) and \(Ez\) are contained in \(B\), whence \(aE=Ez=B\) and \(aB=Bz\). Put \(D=Bz^{-s}=a^{-s}B\). Then \(aD=Dz\).
In the same way, omit the first two terms of \(I\) and prepend either of them to a subsequence of length \(s-1\) of what remains. The two resulting product sets equal \(B\). Thus \(uD=Dz\) for each of the first two terms \(u\), and symmetrically \(Dv=aD\) for each of the last two terms \(v\). In particular, prepending such a \(u\) or appending such a \(v\) preserves, in both directions, the condition that a product of \(j\) terms belongs to \(Dz^j=a^jD\).

Remove the first two and the last two terms of \(I\), leaving a sequence \(J\) of length \(2h+d-5\). Padding at the ends to length \(s\) shows that
\[
                      \Pi_j(J)\subseteq a^jD
                   \qquad (\max(0,s-4)\le j\le s).
\]
An unavailable length gives the empty set. Suppose the inclusion fails at a lower length. Take the largest such \(p\) and let \(Q\) be a subsequence of \(J\) of length \(p\) with \(\pi(Q)\notin a^pD\), choosing its increasing list of positions lexicographically last. Put \(L=s-p\ge5\). Thus
\begin{equation}\label{eq:violation}
 \pi(Q)\notin a^pD,\qquad
          \Pi_{p+j}(J)\subseteq a^{p+j}D\quad(1\le j\le L).
\end{equation}
There are \(N=|J|-p\ge2h+d-s\ge h+1\) unused positions.

\smallskip
\noindent\emph{Matching positions.}
Scan \(J\) from left to right. Match each unused position, whenever possible, to the most recent selected position still unmatched. The resulting pairs are nested or disjoint. No unmatched position is inside a pair. In each pair we can replace the selected left endpoint by the right endpoint. Any nonempty collection of these replacements gives a lexicographically later selection, whose product therefore belongs to \(a^pD\).

Consider a consecutive piece made up entirely of complete pairs. Choosing one endpoint from each of its \(v\) pairs gives at least \(v+1\) distinct products. Indeed, the original product is obtained in just one way, as is seen by completing the choice outside the piece as in \(Q\). We argue by induction from the empty piece. Enclosing a piece with product set \(F\) in a pair \(x,y\) gives the set \(xF\cup Fy\). The original product lies in the first translate and is absent from the second, so the size increases by at least one. For a concatenation of two pieces use \eqref{eq:sk} at the original product. These operations give all the matchings in question.

In addition to the endpoint choices, designate up to \(L\) unmatched unused positions and independently include or omit each. Keep unmatched selected positions fixed. After any complete piece or unmatched position, record the prefix products normalized by multiplying on the left by \(a^{-j}\), where \(j\) counts the additional terms used in that prefix. The original prefix product has a unique realization. Indeed, appending the unchanged selected suffix would otherwise give \(\pi(Q)\) as a normalized product of a different choice, contrary to \eqref{eq:violation} or lexicographic maximality.

Thus a complete piece increases the cardinality by at least its number of pairs, by \eqref{eq:sk}. An optional term \(u\) replaces the current set \(F\) by \(F\cup a^{-1}Fu\), adding at least one element since the original prefix product is missing from the second translate. Fixed terms preserve cardinality. If \(M\) pairs were matched, the final set has size at least \(1+M+\min(N-M,L)\). It is contained in \(a^pD\cup\{\pi(Q)\}\). Hence
\[
                 M+\min(N-M,L)\le h .
\]
As \(N\ge h+1\), there are more than \(L\) unmatched unused positions.

\smallskip
\noindent\emph{Splitting at the fourth unmatched unused position.}
Write \(J=U T\), ending \(U\) at that position. No pair crosses the cut, and all selected positions in \(U\) are matched. If there are \(i\) of them, then \(|U|=2i+4\).
Allow the switches in \(U\) and all four optional terms there. The set \(C\) of normalized prefix products has size at least \(i+5\). With \(f\) the original selected product in \(T\), we have
\(Cf\subseteq a^pD\cup\{\pi(Q)\}\).
Thus \(y=h-i-4\ge0\) and \(|T|=2y+d-1\).

Put \(j=p-i\). If \(y\ge1\), set \(b=L-4\). Then
\[
                    y\le j+b=s-i-4\le y+d-1,
\]
so \(|\Pi_{j+b}(T)|\ge y+1\) by \eqref{eq:shorter}. If \(y=0\), put \(b=1\). There is at least one unused position in \(T\), since \(U\) uses \(i+4=h\) unused positions and \(N\ge h+1\). Again \(|\Pi_{j+b}(T)|\ge y+1\).

Define \(C'=\{f\}\cup\Pi_{j+b}(T)z^{-b}\). A changed suffix and the original prefix give a product in \(a^pD\) after normalization. Thus \(f\) is absent from the second set and \(|C'|\ge y+2\). More generally,
\[
                 CC'\subseteq a^pD\cup\{\pi(Q)\},
\]
and \(\pi(Q)\) has a unique representation. Indeed if the prefix adds \(u\) terms and the suffix adds \(v\in\{0,b\}\) with \(u+v>0\), then \(u+v\le L\) and the normalized product lies in
\(a^{-u}a^{p+u+v}Dz^{-v}=a^pD\).
With no added terms, a nontrivial switch gives the same membership by maximality of \(Q\). Applying \eqref{eq:sk} gives
\[
       h+1\ge |CC'|\ge(i+5)+(y+2)-1=h+2 ,
\]
a contradiction.

We have proved the inclusion at all lengths up to \(s\) in \(J\), in particular \(1_G\in D\). If it failed at any length, take a shortest violating subsequence. Read it backwards, starting at \(1_G\) and updating \(w\mapsto u w z^{-1}\) at a term \(u\). The states before the last step lie in \(D\) and are distinct, since a repetition permits deletion. The length is at most \(h\le s\), impossible.
Restoring the four end terms proves \eqref{eq:localall}. For equality, \eqref{eq:shorter} on the first \(|I|-2\) positions gives at least \(h\) products for lengths \(h-1,\ldots,h+d-2\). Appending one or both remaining terms supplies the two final lengths in \eqref{eq:localmid}.
\end{proof}

The next lemma transfers product sets from an interval to a fixed length in the entire sequence. The outside subsequences in its conclusion may have arbitrarily large total length.

\begin{lemma}\label{lem:transfer}
Let \(S=L I R\), \(0\le u\le k\), and \(C\subseteq G\) be nonempty. Suppose \(xC=Cy\) and
\[
              Cy^{j-u}\subseteq\Pi_j(I)\quad(u\le j\le k).
\]
If \(|\Pi_k(S)|<|C|+k-u\), then for every subsequence \(U\) of \(L\) and \(V\) of \(R\),
\[
          \pi(U)x^{-|U|}C y^{k-u-|V|}\pi(V)\subseteq\Pi_k(S).
\]
\end{lemma}

\begin{proof}
Write \(A=\Pi_k(S)\). Suppose the conclusion fails and minimize the sum \(s+t=|U|+|V|\) among violations. Since \(x^iC=Cy^i\) for all integers \(i\), we must have \(s+t\ge k-u+1\).
Let \(U_i\) be the suffix of \(U\) of length \(i\) and \(V_j\) the prefix of \(V\) of length \(j\). Put
\[
          c_i=\pi(U_i)x^{-i},\qquad d_j=y^{k-u-j}\pi(V_j),
          \qquad e=|c_s C d_t\setminus A| .
\]
Every set \(c_iCd_j\) except the last lies in \(A\), and \(e\ge1\).

The sets \(c_iC\) update by \(F\mapsto gFy^{-1}\) as \(U\) is read backwards. For each \(i\ge1\) at least \(e\) elements of \(c_iC\) are absent from all earlier sets. In fact, trace the \(e\) elements outside \(A\) back to this step by undoing multiplication by \(d_t\) and the subsequent bijections. If any preimage occurred earlier we could skip the intervening terms of \(U\), contradicting minimality. Likewise the sets \(Cd_j\) update by \(F\mapsto x^{-1}Fg\) when reading \(V\) forwards, so the same assertion holds on this side. In particular the \(d_j\) are distinct.

Put \(B=\bigcup_{i=0}^s c_i C\) and \(F=\{d_0,\ldots,d_t\}\). We have \(|BF|\le |A|+e\). Each element of \(BF\setminus A\) has a unique representation in \(BF\), since the second factor must be \(d_t\). If \(s\ge1\), then \eqref{eq:sk} gives
\[
         |A|+e\ge |B|+|F|-1
                      \ge |C|+e+s-1+t .
\]
If \(s=0\), the growth of the sets \(Cd_j\) gives directly
\(|A|+e\ge |C|+e+t-1\). Both cases contradict \(|A|<|C|+k-u\).
\end{proof}

\begin{proposition}\label{prop:rankbound}
Let \(t\) be a positive multiple of \(\exp(G)\), let \(|S|=t+b\) with \(b\ge0\), and suppose \(1_G\notin\Pi_t(S)\). Then
\[
                 |\Pi_t(S)|\ge\min\{b+1,\lfloor t/2\rfloor+2\}.
\]
\end{proposition}

\begin{proof}
Set \(k=|\Pi_t(S)|\). Assume \(k\le b\) and \(t\ge2k-2\). Choose any \(t+k\) positions of \(S\) and denote the resulting sequence by \(U=u_1\cdot\ldots\cdot u_{t+k}\).
Using the suffix products \(q_i=u_{i+1}\cdots u_{t+k}\), form \(V\) with terms \(q_i^{-1}u_i^{-1}q_i\) in this order. By \eqref{eq:delete},
\[
            \Pi_k(V)=\pi(U)^{-1}\Pi_t(U),
            \qquad \pi(V)=\pi(U)^{-1}\notin\Pi_k(V).
\]
Thus \(|\Pi_k(V)|\le k\). If \(k=1\), \(V\) is constant and \(\pi(V)\) equals its common term since \(\exp(G)\mid t\), a contradiction.

For \(k\ge2\), we have \(t\ge k\), so \(V\) itself at length \(k\) is eligible for Lemma~\ref{lem:local}. Write \(V=L I R\) for its extremal interval and use the notation of that lemma. Then
\[
           d\ge t-k+1\ge k-1,\qquad
           2h+d-1\le t+k,\qquad h\le k\le h+d .
\]
Apply Lemma~\ref{lem:transfer} to \(V\) with \(u=h-1\), \(C=Dz^u\), \(x=a\), \(y=z\). Its size condition is \(|\Pi_k(V)|<k+1\). Taking \(L,R\) in full yields
\[
  \pi(L)a^{-|L|}D z^{k-|R|}\pi(R)
       =\pi(L)D z^{|I|-t}\pi(R)\subseteq\Pi_k(V).
\]
Since \(z^t=1_G\), \eqref{eq:localall} puts \(\pi(V)\) in this set, the required contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiple}]
Take \(b=n-1\). If the identity were missing, Proposition~\ref{prop:rankbound} would give at least \(n\) distinct products, an impossibility.
\end{proof}

At the original length \(t=n\), this gives a necessary condition for a counterexample. For \(n\ge4\) it must have at least \(\lfloor n/2\rfloor+2\) distinct products of its \(n\)-term subsequences.

We next use representation theory to combine large sets of
ordered products.

For a nontrivial finite group \(G\) of order \(n\), let \(r(G)\) be the least dimension of a real representation with nontrivial image. Put
\[
    P(G)=\max_{x,y\in G}\lcm(\ord(x),\ord(y)).
\]
The next estimate is useful when \(r(G)\) is large and \(P(G)\) is small compared with \(n\).

\begin{theorem}\label{thm:degree}
Let \(k\ge3\) be an integer and put
\[
    a=\left\lfloor\frac{n}{1+r(G)^{1-2/k}}\right\rfloor,
           \qquad B=k(2a+P(G)).
\]
For every multiple \(t\) of \(\exp(G)\) with \(t\ge B\), one has \(\Eo_t(G)\le t+B\).
\end{theorem}

\begin{proof}
Write \(r=r(G)\) and \(P=P(G)\).
First, for any subsets \(F_1,\ldots,F_k\) of \(G\) of size at least \(a+1\),
\begin{equation}\label{eq:mix}
                         F_1\cdots F_k=G.
\end{equation}
We include the matrix argument, following the method of Gowers \cite{Gowers}.
Write \(\beta_i=|F_i|/n\). The matrix \(T_i=(1_{F_i}(x^{-1}y))_{x,y\in G}\) acts by \(n\beta_i\) on the constants. On their orthogonal complement its norm is at most \(n\sqrt{\beta_i(1-\beta_i)/r}\).
Indeed, after subtracting the constant matrix with entries \(\beta_i\), the squared Hilbert--Schmidt norm is \(n^2\beta_i(1-\beta_i)\). Every positive singular value has multiplicity at least \(r\), since its singular space is invariant under left translation and orthogonal to the constants.

If \(g\) is missed by \(F_1\cdots F_k\), the indicator row of \(F_1\) times \(T_2\cdots T_{k-1}\) times the indicator column of \(gF_k^{-1}\) is zero.
The constant contribution is \(n^{k-1}\prod_i\beta_i\). By Cauchy--Schwarz the remaining contribution is at most
\[
           n^{k-1}r^{-(k-2)/2}\prod_i\sqrt{\beta_i(1-\beta_i)}
\]
in absolute value. Thus \(r^{k-2}\le\prod_i(1-\beta_i)/\beta_i\), contrary to the choice of \(a\). This proves \eqref{eq:mix}.

Let \(S\in\Fseq(G)\) have length \(t+B\). Consider all intervals \(U\) such that
\begin{equation}\label{eq:large}
   |U|\ge 2a+2,\qquad |\Pi_j(U)|\ge a+1
                \quad(a+1\le j\le |U|-a-1).
\end{equation}
If there are \(k\) disjoint such intervals, choose a length in the indicated range on each, and a number of terms outside them, with total \(t\). This is possible because the sums of the integer intervals of permissible lengths fill \([k(a+1),|S|-k(a+1)]\). Fix the chosen outside positions. Their products between successive intervals are fixed multipliers and can be absorbed into the neighboring sets without changing their sizes. By \eqref{eq:mix} every element of \(G\) occurs.

Otherwise, mark the right endpoint of an interval satisfying \eqref{eq:large} that ends earliest, and discard all such intervals containing this position. Repeat until none remain. At each stage the remaining intervals lie strictly to the right of the mark. Thus we use at most \(k-1\) marks. The unmarked positions form at most \(k\) intervals, called gaps.

In each gap of length \(l\ge2a+2\), some \(j\in[a+1,l-a-1]\) has at most \(a\) products. Apply Lemma~\ref{lem:local} within the gap. It gives \(d\ge l-2a+1\), \(h\le a\) and a term \(z\) such that every multiple of \(\ord(z)\) in
\begin{equation}\label{eq:offers}
        [h-1,h+d], \qquad h-1\le a-1,\quad h+d\ge l-2a+2 ,
\end{equation}
is the length of an ordered product-one subsequence, allowing the empty one.

Since \(|S|\ge2B\) and fewer than \(k\) terms were marked, a longest gap has length at least \(4a+2P\). Let \(x\) denote the order of its term \(z\). Retain all multiples of \(x\) in \eqref{eq:offers} for this gap. The width of that interval is at least \(2P\). The difference between the largest and smallest retained multiples is therefore at least every multiple of \(x\) up to \(P\).

For each other gap with \eqref{eq:offers}, retain only the multiples of \(\lcm(x,\ord(z))\) in the indicated interval. This step size is at most \(P\). If no such multiple is present, retain just zero. Do the same for gaps of length less than \(2a+2\). In every gap the smallest retained length is at most \(2a+P-1\) and the largest at least \(l-(2a+P-1)\). Indeed, inward rounding in \eqref{eq:offers} loses at most \(P-1\) at either end. If there is no multiple, \(d+1<P\) and \(l\le d+2a-1\). For a short gap use \(P\ge2\).

Starting with the longest gap, add the sets of retained lengths one at a time. Successive translates overlap, by the span of the first progression and divisibility of every step by \(x\). Thus all multiples of \(x\) from the sum of the minima to the sum of the maxima occur. The former sum is at most \(B\) and the latter at least
\[
                |S|-(k-1)-k(2a+P-1)=t+1 .
\]
Since \(x\mid t\) and \(t\ge B\), we can concatenate subsequences in their original order to obtain the desired product.
\end{proof}

We now use the interval method at the original length \(n\). There are two refinements. In a sufficiently long interval we can use positions on both sides of the interval found by Lemma~\ref{lem:local}. Also, the divisibility conditions for several intervals can be handled by a single zero-sum argument.

\begin{theorem}\label{thm:thirty}
Let \(G\ne1\) be a finite group. If \(r(G)\ge30\), then \(\EGZ(G)\) holds.
\end{theorem}

\begin{lemma}\label{lem:outside}
Let \(U=LIR\) have length \(l\). Suppose that \(I\) has the
properties of Lemma~\ref{lem:local}, with notation \(h,d,D,a,z\).
In particular, \(|I|=2h+d-1\), \(1\in D\), \(|D|=h\), \(aD=Dz\)
and
\[
              \Pi_j(I)=Dz^j\qquad(h-1\le j\le h+d).
\]
Let \(A\ge h\) and \(s\) be integers such that
\[
          d\ge A-h,\qquad A\le s\le l-A,\qquad |\Pi_s(U)|\le A .
\]
Write \(t\) for the least nonnegative residue of \(s\) modulo
\(\ord(z)\). Then
\[
  1\in\Pi_n(U)\qquad
  \text{if }\ h-1\le n\le l-A+1-t\ \text{ and }\ \ord(z)\mid n .
\]
In particular the upper endpoint is at least \(l-A+2-\ord(z)\).
\end{lemma}

\begin{proof}
Put \(F=\Pi_s(U)\), \(r=|L|+|R|\) and \(m=A-h+1\).
For subsequences of \(L,R\) of lengths \(i,j\) and products \(X,Y\),
respectively, we first show that
\begin{equation}\label{eq:outsideall}
                   X a^{-i}D z^{s-j}Y\subseteq F .
\end{equation}
Indeed \(a^{-i}D z^{s-j}=Dz^{s-i-j}\), so the inclusion holds if
\[
     b=\max\{0,s-h-d\}\le i+j\le c=\min\{r,s-h+1\}.
\]
Unless \(b=0\) and \(c=r\), we have \(c-b\ge m\), since each of
\(s-h+1\), \(r-s+h+d=l-s-h+1\) and \(d+1\) is at least \(m\).

We use the following consequence of the proof of
Lemma~\ref{lem:transfer}. Let \(xB=By\), \(|B|=h\), and
\(|F'|\le A\). Given two sequences, let \(P,Q\) denote products
of subsequences of respective lengths \(u,v\). If
\begin{equation}\label{eq:outsidechange}
                  P x^{-u} B y^{-v} Q\subseteq F'
                            \qquad (u+v\le m),
\end{equation}
then the inclusion holds for all pairs of subsequences. Indeed,
in that proof take \(k=m\), lower length zero, \(C=By^{-m}\)
and target set \(F'\). The hypothesis on the central interval is
used only to establish the initial inclusions \eqref{eq:outsidechange}.
The same shortest violation argument applies since
\(|F'|\le A<h+m\).

Fix an initial pair of outside subsequences with lengths \(i_0,j_0\)
and products \(X_0,Y_0\). Specify positions to be changed, either
all insertions or all deletions, and put \(\epsilon=1\) or \(-1\),
respectively. Replace each specified term \(g\) on the left by
\(q^{-1}g^\epsilon q\), where \(q\) is the product of the initially
selected terms strictly after it in \(L\). On the right use
\(p g^\epsilon p^{-1}\), where \(p\) is the product of the initially
selected terms strictly before it in \(R\). For any \(u,v\) changes
with transformed products \(P,Q\) in increasing order, the new
products are \(X_0P,QY_0\). This follows from \eqref{eq:insert} and
\eqref{eq:delete} on the left and their prefix versions on the
right, moving each changed term across its selected prefix.
Thus the new set on the left of \eqref{eq:outsideall} equals
\begin{equation}\label{eq:outsideupdate}
       X_0 P x^{-u} B y^{-v} Q Y_0,\qquad
       B=Dz^{s-i_0-j_0},\quad x=a^\epsilon,\quad y=z^\epsilon .
\end{equation}
Here \(xB=By\).

If \(i+j>c\), start with any \(b\) of the desired outside positions
and specify the rest for insertion. If \(i+j<b\), enlarge the
desired pair to \(c\) outside positions and specify the extra ones
for deletion. In either case, any \(m\) or fewer changes keep the
total length in \([b,c]\). Hence \eqref{eq:outsidechange} holds
with \(F'=X_0^{-1}F Y_0^{-1}\), and transfer gives
\eqref{eq:outsideall} for the desired pair.

If \(r<t\), then \(l-A+1-t\le h+d\) and the conclusion follows
from the products of \(I\) alone. Otherwise write
\(L=L_0L'\), \(R=R'R_0\) with \(|L_0|+|R_0|=t\).
For any subsequences of \(L',R'\) of lengths \(i,j\) and products
\(X,Y\), include all terms of \(L_0,R_0\) in \eqref{eq:outsideall}.
Since \(z^{s-t}=1\), this gives
\begin{equation}\label{eq:outsidezero}
            X a^{-i}D z^{-j}Y\subseteq
                 F_0=\pi(L_0)^{-1}F\pi(R_0)^{-1}.
\end{equation}

Call a pair of subsequences of \(L',R'\) successful if the set on
the left of \eqref{eq:outsidezero} contains \(1\). The empty pair is
successful. From any successful pair we can insert a nonempty subset
of any \(m\) specified unused positions of \(L',R'\) and still have
a successful pair. To see this, suppose the assertion fails for
\(u_0\) specified positions on the left and \(v_0\) on the right,
with \(u_0+v_0=m\). Use \eqref{eq:outsideupdate} for insertions,
now with \(B=Dz^{-i_0-j_0}\), \(x=a\), \(y=z\). Then
\(g=X_0^{-1}Y_0^{-1}\in B\). Form the sets
\[
        M=\bigcup_{u,P}P a^{-u}B,\qquad
        N=\{z^{-v}Q:\text{all right choices of length }v\},
\]
where the union ranges over all left choices. By
\eqref{eq:outsidezero}, \(MN\subseteq X_0^{-1}F_0Y_0^{-1}\).
The only representation of \(g\) in \(MN\) is \(g\cdot1\),
since any nonempty choice giving \(g\) would be successful.

Starting at \(B\), read the transformed left terms from right to
left. At a term \(w\) the set of products updates by
\(T\mapsto T\cup wTz^{-1}\), since \(a^{-1}B=Bz^{-1}\).
The new translate misses \(g\), which belongs to \(T\), so each
step increases the size by at least one. Thus \(|M|\ge h+u_0\).
For \(N\), start at \(\{1\}\) and read the transformed right terms
from left to right, updating by \(T\mapsto T\cup z^{-1}Tw\).
Each new translate misses \(1\), since otherwise the empty left
choice would give success. Hence \(|N|\ge1+v_0\). By \eqref{eq:sk},
\[
         A\ge |MN|\ge |M|+|N|-1\ge h+u_0+v_0=A+1 ,
\]
a contradiction.

Consequently there is a chain of successful pairs whose total
lengths start at zero, increase by at most \(m\) at each step and
end at some \(p\ge r-t-(A-h)\). For a successful pair of total
length \(w=i+j\), every multiple \(n\) of \(\ord(z)\) in
\([w+h-1,w+h+d]\) gives
\[
          X\Pi_{n-w}(I)Y=XDz^{n-w}Y=Xa^{-i}Dz^{-j}Y\ni1 .
\]
These intervals overlap along the chain since \(m\le d+1\).
Their union reaches at least
\(p+h+d\ge r-t-A+2h+d=l-A+1-t\).
The resulting subsequences of \(L'IR'\) retain their order in \(U\).
\end{proof}

We need bounds on the two largest distinct element orders in a
simple quotient.

Put \(n=|G|\) and let \(S\) be a nontrivial simple quotient of \(G\), with \(s=|S|\) and \(u=n/s\). Write \(M>M_2\) for the two largest distinct element orders in \(S\), including order one. We claim that if \(r(G)\ge30\), then
\begin{equation}\label{eq:thirtyorders}
   s\ge1000,\qquad
   \frac{M^2+4M}{s}\le\frac{2}{25},\qquad
   \frac{7M+M M_2}{s}\le\frac{3}{50}.
\end{equation}

Indeed \(r(S)\ge r(G)\) by inflation, so \(S\) is nonabelian.
If \(S\cong\PSL_2(q)\), the action on the projective line gives a nontrivial real representation of dimension \(q\) by removing the constant line. Thus \(q\ge30\), and \(s=q(q^2-1)/\gcd(2,q-1)\).
A determinant-one representative with distinct eigenvalues has eigenvalues in \(\mathbb F_q^\times\) or in the norm-one subgroup of \(\mathbb F_{q^2}^\times\). Its projective order divides \((q-1)/\gcd(2,q-1)\) or \((q+1)/\gcd(2,q-1)\), respectively. With a repeated eigenvalue the projective order is one or the characteristic.

For even \(q\) we have \(q\ge32\) and \(M\le q+1\). For odd \(q\) we have \(q\ge31\), \(M\le q\) and \(M_2\le(q+1)/2\).
The respective upper bounds for the two ratios in \eqref{eq:thirtyorders} are
\[
   \frac{q+5}{q(q-1)},\quad \frac{q+8}{q(q-1)}
       \quad(q\text{ even}),\qquad
   \frac{2(q+4)}{q^2-1},\quad \frac{q+15}{q^2-1}
       \quad(q\text{ odd}).
\]
These bounds decrease with \(q\) and suffice at the indicated lower endpoints.

Outside this family, the nonabelian simple groups of order below \(20000\) are \(A_7,\PSL_3(3),\mathrm{PSU}_3(3)\) and \(M_{11}\), up to isomorphism. See the small-order list in \cite[proof of Corollary~7.2 and Table~1]{EMM}. The first acts on seven points, and the last three have nontrivial complex representations of degrees \(12,6,10\), respectively. Restriction of scalars rules them out. For \(s\ge20000>27^3\), apply \cite[Lemma~4.1(1)]{Bors} to the inner automorphisms of \(S\) to get \(M<s^{1/3}\). The two ratios are then below \(1/27+4/27^2\) and \(1/27+7/27^2\). This proves \eqref{eq:thirtyorders}.

\begin{proof}[Proof of Theorem~\ref{thm:thirty}]
Suppose that a sequence of \(2n-1\) terms has no ordered product-one subsequence of length \(n\). Put \(A=\lfloor47n/500\rfloor\). Use the intervals in \eqref{eq:large} with \(A\) in place of \(a\). Since
\[
             \frac1{1+30^{2/3}}<\frac{47}{500},
\]
any six subsets of size greater than \(A\) have product \(G\) by \eqref{eq:mix}. At every cut of the sequence on a circle, there are at most five disjoint intervals satisfying \eqref{eq:large}. Indeed \(6(A+1)\le n-1\), so six would permit the choice of a total of \(n\) terms as in the proof of Theorem~\ref{thm:degree}. Mark at most five positions meeting every such interval by the same earliest-endpoint procedure. The remaining gaps, including the two end gaps, contain no such interval.

Call a gap long if its length is at least \(3A\). We can arrange that there are no marks or that at least two gaps are long. In fact \(21A+5<2n-1\), so some gap is long. If only one is long, its length is at least \(6A\). When marks are present, cut inside this gap leaving at least \(3A\) positions at each end of the new line. Mark again. A mark in the initial part of the split gap may be moved to the first position after that part, since any interval satisfying \eqref{eq:large} meeting the mark must extend farther. Move marks in the final part in the same way to the position immediately preceding it. These new positions are outside both parts since there was an original mark between them. Merge coincident marks. If any marks remain, both end gaps are long.

Index the gaps by \(i\), choosing a long one as gap \(0\), and denote their lengths by \(l_i\). If \(l_i\ge2A+2\), some length in \([A+1,l_i-A-1]\) has at most \(A\) products. Lemma~\ref{lem:local} gives \(h_i\le A\), \(d_i\ge l_i-2A+1\) and a term \(z_i\). Write \(m_i\) for its order in the quotient \(S\). Then \(\ord(z_i)\mid u m_i\) since the kernel has order \(u\).
By \eqref{eq:localmid} every multiple of \(u m_i\) in
\[
            [A_i,B_i]=[h_i-1,h_i+d_i]
\]
is a length at which the gap admits an ordered product-one subsequence. In a long gap \(d_i\ge A-h_i\), so by Lemma~\ref{lem:outside} we may increase \(B_i\) to \(\max\{B_i,l_i-A+2-u m_i\}\).

Let \(C_i\) consist of zero and the positive multiples of \(u m_i\) in this interval. For \(l_i<2A+2\), put \(C_i=\{0\}\) and \(m_i=M\). In a long gap the width before rounding is at least \(l_i-2A+2\ge A+2\). Rounding inward to positive multiples loses at most \(uM\) at either end. By \eqref{eq:thirtyorders}, \(A+2-2uM>uM^2\).
Thus, writing \(m=m_0\), the smallest and largest positive members \(L,H\) of \(C_0\) satisfy
\begin{equation}\label{eq:thirtyspan}
 L\le A+uM,\qquad l_0-H\le A+2um-1,\qquad H-L\ge uM^2.
\end{equation}
If there are no marks, \(L\le n\le H\) and \(um\mid n\), a contradiction. There are therefore at least two long gaps.

\smallskip
\noindent\emph{The congruence condition.}
Choose \(c_i\in C_i\) for \(i\ne0\) to maximize \(T=\sum_{i\ne0}c_i\) subject to \(um\mid T\). Let \(f_i\) count the members of \(C_i\) larger than \(c_i\). Then
\begin{equation}\label{eq:thirtyinc}
          \sum_{i\ne0} f_i\le m-1,\qquad f_i>0\ \Longrightarrow\ m_i\ne m.
\end{equation}
Indeed consider, in \(C_m\), the sets of residues of \((c-c_i)/u\) for \(c\in C_i\) with \(c\ge c_i\). No positive increase can give zero, even in combination with increases in other gaps. Within one gap the positive increases after division by \(u\) are consecutive multiples of \(m_i\). Their residues are distinct, since a full period of consecutive multiples contains zero. Thus each set has size \(1+f_i\), and zero is uniquely represented in their sum. Repeated application of \eqref{eq:sk} gives \eqref{eq:thirtyinc}.

For \(i\ne0\) we have
\[
                l_i-c_i\le 2A+u m_i-1+f_i u m_i .
\]
For a short gap of length at most \(2A+1\) this follows from \(uM\ge2\). If \(c_i>0\), round down from \(B_i\ge l_i-2A+2\) to \(c_i+f_i u m_i\). Otherwise, when \(l_i\ge2A+2\), the interval has width less than \((f_i+1)u m_i\) since it contains just \(f_i\) positive multiples. In any long gap \(c_i>0\), since its positive members span at least \(uM^2\), contradicting \eqref{eq:thirtyinc} if \(c_i=0\). Thus in a second long gap we may use \(A+2u m_i-1+f_i u m_i\) instead, by the increased upper endpoint.

Pad to six gaps with empty gaps if necessary. We have
\[
             \sum_i m_i+\sum_{i\ne0} f_i m_i\le5M+MM_2 .
\]
If all \(m_i=M\), this follows from \eqref{eq:thirtyinc}. Otherwise the first sum is at most \(5M+M_2\). The second is at most \((M-1)M_2\) when \(m=M\), and at most \((M_2-1)M\) when \(m<M\). Adding the losses over six gaps, with the two improved bounds and at most five marks, gives
\[
       2n-1-(H+T)\le 10A+u(7M+MM_2)-1\le n-1 .
\]
Thus \(H+T\ge n\).

\smallskip
\noindent\emph{Attaining length \(n\).}
While \(L+T>n\), allow each positive \(c_i\) to decrease in steps of \(u m_i\) down to the smallest positive member of \(C_i\), which is at most \(A+uM\). At least \(m\) steps remain available in total, since otherwise
\[
             L+T\le 6(A+uM)+(m-1)uM<n
\]
by \eqref{eq:thirtyorders}. Among any \(m\) steps, comparison of partial sums modulo \(m\) after division by \(u\) gives a nonempty collection with sum divisible by \(um\). Perform these steps. This is possible since all steps within a gap are equal. The decrease in \(T\) is at most \(umM\le H-L\), so \(H+T\ge n\) persists. The process terminates with \(L+T\le n\le H+T\) and \(um\mid T\). Now \(n-T\in C_0\). Concatenating the chosen subsequences in gap order gives the desired contradiction.
\end{proof}

\section{Lifting and product estimates in extensions}\label{sec:lifting}

The argument of Section~\ref{sec:lengths} can be applied to products in a
normal subgroup. We must also control how many terms of the original
sequence are used to form these products.

\begin{theorem}\label{thm:normal}
Let \(N\) be a nontrivial normal subgroup of a finite group \(G\), and
put \(m=|N|\). Suppose that \(k\ge2\) and \(a\ge4\) are integers such
that \(F_1\cdots F_k=N\) whenever \(F_1,\ldots,F_k\subseteq N\) and
\(|F_i|>a\) for every \(i\). Then \(\EGZ(G)\) holds under either of
the following conditions.
\begin{itemize}
\item[\rm (i)] \(\EGZ(G/N)\) holds and \(m\ge k(5a+P(N)-1)\).
\item[\rm (ii)] \(2\exp(N)\mid m\), \(a\ge5\), and \(m\ge k(7a+2P(N)-1)\).
\end{itemize}
\end{theorem}

For \(k\ge3\), the hypothesis on products of subsets follows from
\eqref{eq:mix} whenever \(a\ge\lfloor m/(1+r(N)^{1-2/k})\rfloor\).
Part~{\rm(ii)} makes no assumption on the quotient.

Assume the hypotheses of Theorem~\ref{thm:normal}. Take \(e=1\) in
case~{\rm(i)} and \(e=2\) in case~{\rm(ii)}. Write \(q=[G:N]\),
\(P=P(N)\) and put
\[
 Q=eq,\qquad M=m/e,\qquad \lambda=1+1/e,
 \qquad \Delta=(3\lambda-1)a-2\lambda+2 .
\]
In both cases
\begin{equation}\label{eq:normalbudget}
 \exp(N)\mid M,\qquad M\ge k(\Delta+P+\lambda-1),\qquad
 \Eo_Q(G/N)\le\lambda Q-1 .
\end{equation}
The last inequality follows from \(\EGZ(G/N)\) in case~{\rm(i)}
and from Theorem~\ref{thm:multiple} in case~{\rm(ii)}.

For \(V\in\Fseq(G)\) and \(j\ge0\) write
\[
                    B_j(V)=\Pi_{jQ}(V)\cap N.
\]
We call \(j\) the rank of a subsequence of length \(jQ\).
By \eqref{eq:extension} in \(G/N\), the set \(B_j(V)\) is nonempty
if \(|V|\ge(j+\lambda-1)Q-1\). We always have \(B_0(V)=\{1\}\).

We shall use independent choices of insertions or deletions.
Fix a subsequence of product \(g\in N\), and transform the unused
terms for insertion, or the selected terms for deletion, as in
\eqref{eq:insert} or \eqref{eq:delete}. In each successive block of
\(\lambda Q-1\) transformed terms, choose \(Q\) with product in \(N\)
by \eqref{eq:normalbudget}. Any subset of these blocks may be used.
Each block used changes the rank by one and right multiplies the
current product by its chosen product, processing the blocks from
left to right. We can instead use left multiplication. For this,
replace the term \(g_i\) by \(p_i g_i p_i^{-1}\) for insertion or
\(p_i g_i^{-1}p_i^{-1}\) for deletion, where \(p_i\) is the product
of the originally selected terms strictly before \(i\). By cancellation
the product of the transformed terms in increasing order now occurs
to the left of \(g\), so we process the blocks from right to left.
All conjugating products in either convention are computed before
making any changes.

We call a block of \(\lambda Q\) consecutive terms a cell, allowing
one cell in the sequence to have length \(\lambda Q-1\).
An interval \(U\) of \(t\) cells supplies every rank from \(0\) through
\[
           H(t)=\max\{0,\lfloor\lambda t-(\lambda-1)\rfloor\}
                        \ge\lambda t-1 ,
\]
since \(|U|\ge\lambda tQ-1\) and \(\lambda\in\{2,3/2\}\).
For \(t\ge2a+2\) define the nonempty integer interval
\begin{equation}\label{eq:normalranks}
 J_t=
 \begin{cases}
   \{t-a\},& 2a+2\le t\le3a+e-1,\\
   [2a+1,\lfloor\lambda t-(3\lambda-2)a-1\rfloor],& t\ge3a+e .
 \end{cases}
\end{equation}
Call \(U\) large if \(t\ge2a+2\) and \(|B_j(U)|>a\) for every
\(j\in J_t\).

\begin{lemma}\label{lem:normalgap}
If an interval \(U\) of \(t\) cells is not large, there are
\(y\in N\) and integers \(0\le u\le b\) with
\begin{equation}\label{eq:normaloffers}
 u\le a-1,\qquad b-u\ge\lambda t-\Delta,\qquad
 1\in B_n(U)\quad\text{whenever }n\in[u,b]\text{ and }\ord(y)\mid n .
\end{equation}
\end{lemma}

\begin{proof}
If \(t\le2a+1\), use \(u=b=0\) and \(y=1\), since
\(\lambda(2a+1)\le\Delta\). Otherwise choose \(r\in J_t\) with
\(|B_r(U)|\le a\).

\smallskip
\noindent\emph{A central interval.}
Put \(w=t\) if \(t\le3a+e-1\), and \(w=3a-2\) otherwise.
From each of the first \(w\) cells choose a product of rank one
in \(N\). The resulting sequence \(W\) over \(N\) satisfies
\(|\Pi_{w-a}(W)|\le a\). Indeed, for \(w=t\) we have \(r=t-a\).
For \(w<t\), we have \(0\le r-w+a\le H(t-w)\) by
\eqref{eq:normalranks}. Thus we can right multiply by a fixed
product of rank \(r-w+a\) from the remaining cells to obtain a
subset of \(B_r(U)\).

Apply Lemma~\ref{lem:local} to \(W\). Since \(W\) itself qualifies
at length \(w-a\), the maximizing interval \(I\) of length \(\ell\)
and the corresponding \(h\) satisfy
\[
                    h\le a,\qquad \ell\ge w-2a+2h .
\]
For some \(y,z\in N\) and \(D\subseteq N\) with \(1\in D\) and
\(|D|=h\), the lemma gives
\begin{equation}\label{eq:normalcenter}
 yD=Dz,\qquad
 \Pi_j(I)=Dz^j=y^jD\qquad (u=h-1\le j\le b_0=\ell-h+1).
\end{equation}
If \(w=t\), we have \(b_0-u\ge t-2a+2\ge\lambda t-\Delta\).
Since each term of \(I\) represents a rank one subsequence in its
own cell, this proves \eqref{eq:normaloffers} with \(b=b_0\).

Now \(w=3a-2\) and \(\ell\ge a+2h-2\). We can arrange equality.
If the inequality is strict, take the first \(w'=a+2h-2\) terms
of \(I\). Their products of length \(w'-h\) form a subset of
\(\Pi_{w'-h}(I)\), of size \(h\) by \eqref{eq:normalcenter}.
Apply Lemma~\ref{lem:local} to this shorter sequence. The resulting
\(h'\) and \(\ell'\) satisfy \(h'\le h\) and
\(\ell'\ge w'-2h+2h'=a+2h'-2\). Repetition terminates since the
interval lengths strictly decrease. Keep the notation in
\eqref{eq:normalcenter} for the resulting interval. Thus
\[
             \ell=a+2h-2,\qquad b_0-u=a .
\]
Let \(C\) be the interval of cells corresponding to \(I\).
We have \(\Pi_j(I)\subseteq B_j(C)\). Write \(U=LCR\), with
\(p\) cells in \(L\) and \(v\) cells in \(R\).

\smallskip
\noindent\emph{Bounds on consecutive ranks.}
Set
\[
 X_i=B_i(L)y^{-i},\quad Z_j=z^{-j}B_j(R),\quad F=B_r(U),
 \qquad A=r-b_0,\quad B=r-u .
\]
For \(i,j\ge0\) with \(A\le i+j\le B\), using rank \(r-i-j\) in \(C\)
gives
\begin{equation}\label{eq:normalinclusion}
               X_i D z^r Z_j\subseteq F .
\end{equation}
We claim that for every interval \(J\) of at most \(a+1\)
consecutive nonnegative integers,
\begin{equation}\label{eq:normalunion}
       \left|\bigcup_{j\in J}D Z_j\right|\le a,\qquad
       \left|\bigcup_{i\in J}X_i D\right|\le a .
\end{equation}

For the first bound put \(i_0=H(p)\). Fix \(x_i\in X_i\) for
each \(0\le i\le i_0\). Since \(Dz^r=y^rD\), we have
\[
       D Z_j\subseteq E_i=(x_i y^r)^{-1}F
           \qquad (A-i\le j\le B-i,\ j\ge0).
\]
Each \(E_i\) has size at most \(a\). The intervals \([A-i,B-i]\)
have \(a+1\) integers and their initial points are consecutive.
It suffices to extend the containment for \(E_{i_0}\) to every
lower nonnegative rank and that for \(E_0\) to every higher rank.
Then any \(J\) in \eqref{eq:normalunion} is covered by one of the
resulting intervals.

Write \(c=a-h+1\). For the lower ranks suppose that \(j<A-i_0\)
is the largest nonnegative rank at which containment in \(E_{i_0}\)
fails. Take a subsequence of \(R\) of product \(g\in B_j(R)\)
such that \(D z^{-j}g\) has \(\delta\ge1\) elements outside \(E_{i_0}\).
Using \(i_0\ge\lambda p-1\), \eqref{eq:normalranks} and
\(\ell=a+2h-2\), we obtain
\begin{align*}
 \lambda v-j
 &\ge\lambda t-r-(\lambda-1)\ell-h+1\\
 &\ge\lambda(c+1)+(\lambda-1)(a-h)\ge\lambda(c+1).
\end{align*}
There are at least \(\lambda(c+1)Q-1\ge(c+1)(\lambda Q-1)\)
unused terms of \(R\). Choose \(c+1\) independent insertions
by the right multiplication convention. An insertion of transformed
product \(w_1\) acts on the normalized set \(D z^{-j}g\) by
\[
                       T\longmapsto y^{-1}T w_1 ,
\]
since \(y^{-1}D=Dz^{-1}\). Every nonempty combination of the insertions
gives a set inside \(E_{i_0}\). Indeed the new rank is between
\(j+1\) and \(j+c+1\le B-i_0\), so we can use maximality of \(j\)
and the original containment.

At each step take the union of the sets obtained by all choices
so far. The next step adjoins its image under a bijection of \(N\).
This image misses the \(\delta\) initial elements outside \(E_{i_0}\),
which are still in the union by the empty choice. The size therefore
increases by at least \(\delta\). The final union has size at least
\(h+(c+1)\delta>a+\delta\), whereas it lies in the union of
\(E_{i_0}\) and those \(\delta\) elements. This proves the lower
extension.

For the upper extension take the smallest failing rank \(j>B\) for
\(E_0\). Since \(j\ge r-h+2\ge\lambda(c+1)\), there are enough
selected terms for \(c+1\) independent deletions. These act by
\(T\mapsto y T w_1\). All nonempty choices give ranks from
\(j-c-1\ge A\) through \(j-1\), so the same argument applies.

For the second bound of \eqref{eq:normalunion}, fix
\(z_j\in Z_j\) for \(0\le j\le H(v)\).
Equation~\eqref{eq:normalinclusion} gives
\(X_iD\subseteq F(z^r z_j)^{-1}\) for \(A-j\le i\le B-j\).
Interchange \(p,v\) in the counts above and use left multiplication
on \(L\), processing the blocks from right to left. On sets of the
form \(f y^{-i}D\), insertion and deletion now act by
\(T\mapsto w_1 T z^{-1}\) and \(T\mapsto w_1 T z\), respectively.
This proves \eqref{eq:normalunion}.

\smallskip
\noindent\emph{Combining the two sides.}
In \(R\), start with the empty subsequence and extend a subsequence
of product \(g\in B_j(R)\) satisfying \(1\in D z^{-j}g\).
Whenever at least \(c(\lambda Q-1)\) unused terms remain, choose
\(c\) independent insertions by right multiplication. If no
nonempty combination gives a normalized set containing \(1\),
the union grows by at least one at each step, since each new image
misses \(1\). Its final size is at least \(h+c>a\), contrary to
\eqref{eq:normalunion} on \([j,j+c]\). Thus we obtain a sequence
of ranks starting at zero, with successive increases at most \(c\).
Its last rank is at least
\[
             M_R=\max\{0,\lfloor\lambda(v-c)\rfloor+1\}.
\]
Indeed fewer than \(c(\lambda Q-1)\) unused terms remain out of
at least \(\lambda vQ-1\), so this rank exceeds \(\lambda(v-c)\).

For each \(d\in D\), apply the same argument on \(L\) to the condition
\(d\in f y^{-i}D\), where \(f\in B_i(L)\). It holds at the empty
subsequence. By left multiplication and the second bound of
\eqref{eq:normalunion}, these ranks also start at zero and increase
by at most \(c\), reaching at least
\(M_L=\max\{0,\lfloor\lambda(p-c)\rfloor+1\}\).

Let \(n\in[u,b_0+M_L+M_R]\) be divisible by \(\ord(y)\).
Choose a rank \(j\) from the right side with
\(n-j\in[u,b_0+M_L]\). This is possible since successive translates
of this interval by the available ranks overlap, as \(b_0-u=a\ge c\).
Write \(z^{-j}g=d^{-1}\) for some \(d\in D\). For this particular
\(d\), choose a rank \(i\) on the left with \(s=n-j-i\in[u,b_0]\),
possible by the same argument. As \(Dz^n=y^nD=D\), we get
\[
       B_n(U)\supseteq fDz^s g
          = f y^{-i} D z^n d^{-1}= f y^{-i} D d^{-1}\ni1 .
\]
Finally, \(\lfloor\lambda x\rfloor+1\ge\lambda x+\lambda-1\)
for every integer \(x\) and both values of \(\lambda\). Thus
\(b=b_0+M_L+M_R\) satisfies
\[
 \lambda t-(b-u)
 \le \lambda\ell-a+2\lambda c-2(\lambda-1)=\Delta .
\]
This proves \eqref{eq:normaloffers}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
From a sequence of length \(2mq-1=2MQ-1\) form
\(T=\lfloor2M/\lambda\rfloor\) consecutive cells, one of length
\(\lambda Q-1\) and the others of length \(\lambda Q\).
Discard any surplus. In both cases \(\lambda T\ge2M-1\).

Suppose there are \(k\) disjoint large intervals. Use the range \(J_t\)
in each such interval of \(t\) cells and \([0,H(t')]\) in each of
the at most \(k+1\) remaining gaps of \(t'\) cells. The sum of the
lower endpoints is at most \(k(2a+1)\le M\). For each large interval
the upper endpoint is at least \(\lambda t-(3\lambda-2)a-3/2\)
by \eqref{eq:normalranks}. Hence the upper endpoints sum to at least
\[
          2M-1-k\big((3\lambda-2)a+3/2\big)-(k+1)\ge M
\]
by \eqref{eq:normalbudget}. Choose ranks of total \(M\), since sums
of integer intervals fill an integer interval. Fix a product in \(N\)
in each gap at its chosen rank. Absorbing these products into the
neighboring sets preserves their sizes. By the product hypothesis
we obtain \(1\) at rank \(M\).

Otherwise, mark the last cell of a large interval ending earliest
and discard all large intervals containing that cell. Repeating as
in Section~\ref{sec:lengths} uses at most \(k-1\) marks. Allowing
empty gaps gives \(k\) gaps of sizes \(t_i\) with
\(\sum_i t_i\ge T-k+1\). None is large. Apply
Lemma~\ref{lem:normalgap} to each, obtaining \(u_i,b_i,y_i\).

For the arithmetic, start with a longest gap, say the first.
Then \(\lambda t_1\ge 2M/k-\lambda\ge\Delta+2P\), so
\(b_1-u_1\ge2P\). Put \(x=\ord(y_1)\). Retain all multiples of
\(x\) in \([u_1,b_1]\). They span at least every multiple of \(x\)
up to \(P\), since the first one is less than \(x\) above \(u_1\).
In each other gap retain all multiples of
\(\lcm(x,\ord(y_i))\le P\) in \([u_i,b_i]\), or just zero if
there are none. All retained ranks give ordered product-one
subsequences. In each gap the least retained rank is at most
\(a+P-2\) and the greatest at least \(\lambda t_i-\Delta-(P-1)\)
by inward rounding. If no multiple was present, then
\(b_i-u_i<P-1\), so the latter bound holds for zero.

Adding these sets of ranks successively gives all multiples of
\(x\) between the sums of the minima and maxima, since translates
of the initial progression by each successive step overlap.
The minima sum to at most \(k(a+P-2)\le M\), and the maxima to at least
\[
            2M-1-\lambda(k-1)-k(\Delta+P-1)\ge M .
\]
As \(x\mid M\) by \eqref{eq:normalbudget}, we can choose ranks of
total \(M\). Concatenating the subsequences in the original gap order
gives the identity at length \(MQ=mq\).
\end{proof}

We apply the preceding theorems to alternating and projective linear groups and to their overgroups.
The four columns give different hypotheses on the quotient.

\begin{corollary}\label{cor:families}
Let \(N\) be a normal subgroup of \(G\) and a direct product of one or
more groups \(S\) from the table, with repetitions allowed. Choose one
of the last four columns whose heading holds. If each factor has \(R\)
at least the entry in that column, then \(\EGZ(G)\) holds.
Here \(q\) is a prime power.
\[
\begin{array}{l|c|r|r|r|r}
 S & R & G=N & [G:N]=2 & \EGZ(G/N) & \text{arbitrary}\\ \hline
 A_b & b-1 &30&30&130&199\\
 \PSL_2(q),\ q\not\equiv1\pmod4 & q-1 &30&40&142&224\\
 \PSL_2(q),\ q\equiv1\pmod4 & (q-1)/2 &30&35&136&212\\
 \PSL_t(q),\ t\ge3 & q^{t-1}-1 &30&35&136&212
\end{array}
\]
In particular, the conjecture holds for \(A_b\) and the symmetric group
\(S_b\) when \(b\ge31\), and for both \(\PSL_2(q)\) and
\(\mathrm{PGL}_2(q)\) when \(q\ge71\).
\end{corollary}

\begin{proof}
We first verify \(r(S)\ge R\). For the linear groups, lift a nontrivial
real representation to \(\mathrm{SL}_t(q)\). The subgroup with arbitrary
entries above the diagonal in the first row and otherwise equal to the
identity acts nontrivially, since its conjugates contain all elementary
matrices, which generate by row reduction. In the complexification,
a nontrivial character of this additive group occurs, along with its
orbit under the normalizer. Parameterize the characters by column
vectors \(v\) via \(x\mapsto\psi(xv)\) for a fixed nontrivial additive
character \(\psi\) of \(\mathbb F_q\). For \(t\ge3\), the lower block
\(\mathrm{SL}_{t-1}(q)\) acts transitively on the nonzero vectors.
For \(t=2\), diagonal conjugation gives all square multiples and
complex conjugation gives their negatives. This gives the stated \(R\).

For \(A_b\), suppose that a nontrivial irreducible real representation
\(V\) has dimension at most \(b-2\). Write \(A_j\) for the subgroup on
the first \(j\) letters. A three-cycle on the last three letters acts
nontrivially, since three-cycles are conjugate and generate. Its two
nontrivial complex eigenspaces are fixed pointwise by \(A_{b-3}\).
Indeed, otherwise on each there is a nontrivial character of a product
of \(w=\lfloor(b-5)/3\rfloor\) disjoint three-cycles, by the same
generation and conjugacy. Their permutations and independent inversions
are realized in \(A_{b-3}\), using two spare letters to correct parity.
A character nontrivial on \(j\ge1\) cycles has at least
\(2^j\binom wj\ge2w\) conjugates. This gives dimension at least
\(4w>b-2\).

Thus \(\dim V^{A_{b-3}}\ge2\). For the action of \(A_j\) on \(j\)
points, its real permutation module is a trivial line plus an
irreducible of dimension \(j-1\) with scalar endomorphisms, by double
transitivity. The dimension of \(V^{A_{j-1}}\) is the sum of the
multiplicities of these two modules in the restriction to \(A_j\),
since an equivariant map from the permutation module is determined
freely by the image of the last basis vector in \(V^{A_{j-1}}\).
Taking \(j=b\) gives \(V^{A_{b-1}}=0\). Taking \(j=b-2\) shows
\(V^{A_{b-2}}\ne0\), since two copies of dimension \(b-3\) do not fit.
Thus for \(j=b-1\) the restriction is exactly the module of dimension
\(b-2\), so the fixed spaces for \(A_{b-2},A_{b-3}\) have dimensions
one and two, respectively.

Use an invariant inner product. For each unordered pair of letters take
a unit vector on the line fixed by the pointwise stabilizer. For pairs
sharing a letter the absolute inner product is \(1/(b-2)\), since in
the standard module of the stabilizer of that letter these lines are
spanned by the coordinate vectors minus their average. The three pairs
on the last three letters give three vectors in \(V^{A_{b-3}}\)
with strictly diagonally dominant Gram matrix, a contradiction.

\smallskip
\noindent\emph{Order estimates.}
Let \(s=|S|\) and let \(u(S)\) be its maximum element order. For
\(R\ge30\) we have \(s\ge R^2\) and
\[
  \frac{P(S)}s\le\eta,\qquad
  \eta=
   \begin{cases}
     10^{-6}&\text{in row one},\\
     1/R&\text{in row two},\\
     1/(2R)&\text{in rows three and four}.
   \end{cases}
\]
At the thresholds of the index-two column we also have
\(u(S)/s\le\eta/20\).
For \(A_b\) use \(u(S)\le 2^b\) by multiplying the cycle lengths and
\(s=b!/2\). For \(\PSL_2(q)\) put \(e=\gcd(2,q-1)\).
As in Section~\ref{sec:lengths}, the orders divide \(q\),
\((q-1)/e\) or \((q+1)/e\). Hence \(P(S)\le q(q+1)/e\),
\(u(S)\le q+1\) and \(s=q(q^2-1)/e\).

For \(t\ge3\), counting bases and dividing by the determinant and
scalar factors gives
\[
 s=\frac{q^{t^2-1}}{\gcd(t,q-1)}
       \prod_{j=2}^t(1-q^{-j})\ge\frac{q^{t^2-1}}{2t}.
\]
In particular \(s\ge800R\) and \(s\ge R^2\), since \(q^{t-1}\ge31\).
For \(t\ge4\) we have \(u(S)<q^t\). Indeed an irreducible factor of
degree \(f\) and multiplicity \(c\) in the characteristic polynomial
gives order at most \((q^f-1)p^{\lceil\log_p c\rceil}<q^{fc}\)
on the primary component by Jordan form, where \(p\) is the
characteristic. Multiply over the components. Thus
\(u(S)^2/s\le 1/(2R)\) since \(4t\le q^{t(t-3)}\).
For \(t=3\) we have \(q\ge7\) and \(u(S)\le q^2+q+1\).
An irreducible cubic gives a norm-one eigenvalue. Other semisimple
orders divide \(q^2-1\), and in the repeated-root case all eigenvalues
lie in \(\mathbb F_q\) with unipotent order at most \(q\).
Hence \(u(S)^2/s\le 6(q^2+q+1)^2/q^8<1/(2R)\), as required.

\smallskip
\noindent\emph{Products and quotients.}
In the chosen column let \(D\) be the least threshold among the rows
used, and let \(\delta\) be the value of \(\eta\) for that row at \(R=D\).
Put \(m=|N|\). A nontrivial representation restricts nontrivially to
a factor, so \(r(N)\ge D\). Also \(P(N)/m\le\delta\), since the least
common multiple of two element orders divides the product of the
corresponding least common multiples in the factors. Likewise
\(u(N)/m\le\delta/20\) in the index-two column. The first column now
follows from Theorem~\ref{thm:thirty}.

For the last two columns take \((k,c,f)=(9,5,1)\) and \((10,7,2)\),
respectively. For each of the three possible pairs \((D,\delta)\)
in either column,
\[
             k\left(\frac c{1+D^{1-2/k}}+f\delta\right)<1 .
\]
This can be checked by raising
\(kc/(1-kf\delta)-1<D^{1-2/k}\) to the \(k\)th power.
Use \(a=\lfloor m/(1+D^{1-2/k})\rfloor\ge5\) in
Theorem~\ref{thm:normal}. For part~{\rm(ii)}, \(m\) is even by the
order formulas, and the regular action has trivial sign since
\(r(N)>1\), so \(2\exp(N)\mid m\).

\smallskip
\noindent\emph{Index two.}
Write \(n=2m\), \(P=P(G)\), \(U=u(G)\).
Squaring into \(N\) gives \(P/n\le\delta\) and \(U/n\le\delta/20\).
For \(D=30,40,35\), respectively, take
\(\alpha=0.0996,0.086,0.092\). With \(F(x)=(1-x)/x\) we have
\[
 F(\alpha)^4 F(2\alpha)<D^3,\qquad
 10\alpha+5(\delta+\delta/20)<0.997,\qquad 2\delta<\alpha .
\]
Here \(n>10000\) in all cases.

If all \(2n-1\) terms lie in one coset, take \(2m-1\) consecutive
disjoint pairs and use Theorem~\ref{thm:thirty} on their products in
\(N\). Otherwise rotate a mixed adjacent pair to the end and reserve it.
Set \(a=\lceil\alpha n\rceil\). Test each interval of length \(l\)
by \eqref{eq:large} with \(a\) replaced by
\(t=\max(a,\min(2a,\lfloor l/3\rfloor))\).
Take four successive shortest prefixes passing the test, then the
remainder, within the \(2n-3\) terms. If no such prefix exists, take
the remainder and pad with empty intervals.

If all five intervals pass, choose permitted lengths totaling \(n-1\).
Indeed \(t_i\le(l_i+a)/3\) on a passing interval, giving
\(\sum_i(t_i+1)\le(2n-3+5a)/3+5<n-2\).
At each length take the larger coset part of the product set.
Its relative density in its coset is at least
\(x_i=\min(2\alpha,(t_i+1)/n)\ge\alpha\).
We have \(\sum_i x_i\ge6\alpha\), since if no value is capped then
\(t_i<2a\) and the sum exceeds \((2n-3)/(3n)\).
The chord bound for the decreasing convex function \(\log F\)
on \([\alpha,2\alpha]\) yields
\(\prod_i F(x_i)\le F(\alpha)^4 F(2\alpha)<D^3\).
Moving coset representatives to the right conjugates later subsets
of \(N\). By the matrix estimate in the proof of \eqref{eq:mix} the
product fills a coset. One of the reserved terms corrects that coset,
giving the identity at length \(n\).

Otherwise delete the final term of each shortest passing prefix.
The resulting five intervals all fail their own tests and have total
length at least \(2n-7\). For \(l\ge2t+2\) apply
Lemma~\ref{lem:local} as in \eqref{eq:offers}, obtaining multiples
of \(x_i=\ord(z_i)\) in an interval starting at \(h_i-1\le t-1\)
of width at least \(l-2t+2\).
If \(l\ge3a\), then \(l\ge3t\) and Lemma~\ref{lem:outside}
extends the upper endpoint to at least \(l-t+2-U\).
Such an interval has width at least \(a+2>2P\), and at least one
such interval exists by total length.

In one such interval keep the multiples of its \(x_i=x\). Elsewhere
keep the multiples of \(\lcm(x,x_i)\), or just zero if none occur
or \(l<2t+2\). Each minimum is at most \(2a+P\) and each maximum at
least \(l-2a-U-P\), by rounding. Indeed for \(l<3a\) we have \(t=a\),
and absence of a multiple in the indicated range implies width less
than \(P\). As in the proof of Theorem~\ref{thm:degree}, the sums
fill all multiples of \(x\) between the sums of the extrema.
These straddle \(n\), since \(5(2a+U+P)<0.997n+10\le n-7\).
This proves the index-two column.
\end{proof}

Since \(\mathrm{PGL}_t(q)/\PSL_t(q)\) is cyclic by the determinant
modulo \(t\)th powers, the third column also gives the conjecture for
arbitrary direct powers of the corresponding projective general linear
groups and symmetric groups. The same bounds apply to the special and
general linear groups and their powers by lifting through the scalar
kernels with Theorem~\ref{thm:solvable}.

We give a further lifting argument for smaller representation degrees.
For this argument suppose that \(1\ne N\trianglelefteq G\). Put
\[
       m=|N|,\quad Q=G/N,\quad q=|Q|,\quad n=mq,\qquad
       \rho:G\longrightarrow Q .
\]
A \emph{match} for \(y\) is a nonempty subsequence with product \(y^j\),
where \(j\) is its length. Thus a match for \(1\) is an ordered
product-one subsequence of positive length.

\begin{theorem}\label{thm:two}
Suppose \(r(N)\ge12\). Each of the following conditions implies \(\EGZ(G)\).
\begin{enumerate}
\item For some integer \(J\ge1\) with \((q+9)J+8q+12\le0.05n\), every sequence
of \(\lfloor3n/4\rfloor\) terms over \(G\) has a match of length at most
\(J\) for each \(y\in G\).
\item We have \(m\ge24000\) and \((q+9)\exp(N)\exp(Q)\le 0.016n\).
Every sequence of \(\lfloor0.094m\rfloor\) terms over \(N\) has
an ordered product-one subsequence of positive length at most
\(0.0036m\) divisible by \(\exp(N)\).
\end{enumerate}
\end{theorem}

The idea is to keep several short intervals available to correct
the product in \(Q\). In each remaining interval we measure how many
products can be obtained in a single fiber of \(\rho\), allowing for
subdivision. Only the two largest of these measurements enter the
product estimate.

We need a bound for translates. If \(A\) is a nonempty subset of
\(Q\) and \(H=\{x:xA=A\}\), then
\begin{equation}\label{eq:translate}
           xA\ne zA\quad\Longrightarrow\quad
           |xA\cup zA|\ge |A|+|H|.
\end{equation}
Here is a proof. Put \(w=z^{-1}x\notin H\). Draw an arc
\(gH\longrightarrow gwH\) for each \(g\in Q\). The in- and out-degrees
are \(|H|\), and each arc has multiplicity \(c=|H\cap wHw^{-1}|\).
After removing repetitions, each weak component is vertex-transitive
under left translations preserving it, of in- and out-degree
\(d=|H|/c\), without loops.

In a component let \(F\) be a smallest nonempty proper vertex set
minimizing the number of arcs leaving it. As many arcs enter as leave,
so \(F\) occupies at most half the component. Two translates in the
component are equal or disjoint. Indeed, in a partial overlap their
intersection and union would be nonempty and proper, and their total
outgoing boundary would be at most the original sum, by counting arcs.
This contradicts minimality of \(|F|\). Hence the stabilizer of \(F\)
acts transitively on it. Each vertex of \(F\) has at least
\(\max(1,d-|F|+1)\) outgoing arcs leaving \(F\), giving at least
\(d\) in all. Restoring multiplicities, every nonzero outgoing
boundary has size at least \(|H|\). Apply this to the cosets in
\(A^{-1}\), whose boundary has size
\(|A^{-1}w\setminus A^{-1}|=|xA\setminus zA|\).

Let \(S\) be a sequence of \(2n-1\) terms over \(G\).
By Theorem~\ref{thm:multiple}, \(n\) positions have product one in \(Q\).
Among such choices take \(F\) with as few even positions as possible.
There are at most \(q-1\) of them. Indeed, pair the chosen even
positions with the omitted odd positions in disjoint or nested
pairs, by successively removing adjacent opposite types in their
combined list. Switching any nonempty set of pairs changes the
quotient product. In every interval containing only complete pairs
and fixed positions, the original choice therefore gives a uniquely
represented product. A pair around an inner set \(B\) of possible
products gives \(xB\cup By\), where \(x,y\) are its terms in the
quotient. The original product lies in exactly one of these sets,
so the size increases by at least one. For disjoint adjacent pieces
use \eqref{eq:sk}. Induction gives at least one more product than
the number of pairs, proving the bound.

For an interval \(U\) let \(j(U)\) count its positions in \(F\) and
\(e(U)\) the positions where \(F\) differs from the odd positions.
Then
\begin{equation}\label{eq:balance}
      |2j(U)-|U||\le1+2e(U),\qquad e(S)\le2(q-1).
\end{equation}

\begin{lemma}\label{lem:partition}
There is a partition into at most \(q\) intervals \(I\) with labels
\(1\le h_I\le q\) and at most \(q-1\) further intervals \(T\), such that
\[
       \sum_I h_I\le 2q-1,\qquad
       \sum_T |T|\le3(q-1)+2\sum_T e(T).
\]
For every interval \(U\) in \(I\) one has
\(|\rho(\Pi_{j(U)}(U))|\le h_I\). Arbitrary choices of \(j(I)\)
terms in the intervals \(I\) can be completed to a product one in
\(Q\) by choosing \(j(T)\) terms in each \(T\).
\end{lemma}

\begin{proof}
Work over \(Q\), from right to left. In the processed suffix we
maintain a nonempty set \(A\) of products all still possible for
every choice in the labelled intervals, by varying the other
intervals. It contains the original suffix product from \(F\).
Start with \(A=\{1\}\). Write \(h\) for the order of its left
stabilizer. Take the longest suffix \(U\) of the remaining prefix
on which all products \(p\) of \(j(U)\) terms have the same image
\(pA=B\). If the prefix is exhausted, label \(U\) by \(h\),
replace \(A\) by \(B\) and stop.

Otherwise let \(x\) precede \(U\). We show that \(xU=TR\) with
\(|T|\le3h+2e(T)\), so that a change within \(T\) at its prescribed
length changes the image on \(A\) from the one given by \(F\).
Write \(U=y_1\cdot\ldots\cdot y_l\), \(j=j(U)\), and
\(d=1+\lfloor\log_2 h\rfloor\). If \(\min(j,l-j)<d\), take
\(T=xU\), using \eqref{eq:balance} and \(d\le h\).

Suppose first that \(x\) is selected and \(\min(j,l-j)\ge d\).
Using \(x\) gives image \(xB\). Omitting it gives image \(y_iB\),
where \(i\le l-j\) is the first chosen index. We claim
\[
                    y_iB=y_{i+1}B\qquad(d\le i<l-j).
\]
Fix such \(i\). Put \(H=\{g:gB=B\}\), \(Y_c=y_1\cdots y_c\)
and \(H_c=Y_c^{-1}HY_c\), with \(Y_0=1\). For \(0\le c<d\)
take \(Y_c\), then either \(y_i\) or \(y_{i+1}\), then the same
\(j-c-1\) terms after \(i+1\). Both choices give \(B\) on \(A\),
so \(w=y_i y_{i+1}^{-1}\in H_c\). For \(1\le c<d\), the prefixes
\(Y_c\) and \(Y_{c-1}y_i\) can likewise be completed by the same
\(j-c\) terms after \(i\). Hence
\(Y_c^{-1}B=y_i^{-1}Y_{c-1}^{-1}B\), so \(H_c=y_i^{-1}H_{c-1}y_i\).
Thus \(J_b=\bigcap_{c=0}^b H_c\) satisfies
\(J_b=H\cap y_i^{-1}J_{b-1}y_i\) for \(1\le b<d\).
An equality \(J_b=J_{b-1}\) makes that subgroup invariant under
conjugation by \(y_i\), and all later intersections equal it.
If all inclusions are strict, \(|J_{d-1}|\le h/2^{d-1}<2\).
In either case \(y_i^{-1}wy_i=y_{i+1}^{-1}y_i\in H\), proving the claim.

Some \(y_i B\ne xB\) by maximality, so one can take \(i\le d\).
Take \(T\) through the \(d\)-th unselected position of \(U\).
On omitting \(x\), its part in \(U\) can supply one extra term
starting at \(i\), since at most \(d-1\) positions precede \(i\)
there. Applying \eqref{eq:balance} before the last position of
this part gives \(|T|\le 2d+1+2e(T)\le3h+2e(T)\).

If \(x\) is unselected, use \eqref{eq:delete} on the full sequence
\(xU\). In the resulting sequence of conjugated inverses, choose
the positions to delete, complementing both \(F\) and the reference
alternating choice. This preserves the mismatch counts and selects
\(x\)'s position. The replacements on \(U\) are unchanged by
prepending \(x\). Multiplication on the left by the full product
preserves equality and inequality of images on \(A\), so the
previous argument applies.

Label \(R\) by \(h\), omitting empty intervals. All its products
at the prescribed length give the same image on \(A\), by completing
on the left within \(U\) and cancelling. Replace \(A\) by the union
of the two images obtained on \(TR\). This preserves the stated
property and increases the size by at least \(h\) by \eqref{eq:translate}.
Thus the labels at growth steps sum to at most \(q-1\), and the
final label is at most \(q\). This proves the two sums and the
completion assertion. In a labelled interval all projected products
at the prescribed length lie in one coset of the relevant stabilizer.
Fixing the choices outside any subinterval proves its bound as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Suppose \(\Pi_n(S)\) misses \(1_G\). Use Lemma~\ref{lem:partition}
and put \(\alpha=39/40\), \(c=\alpha/4\). For \(1\le k\le4\)
let \(p_k(I)\) be the largest integer \(p\) for which \(I\) contains
\(k\) disjoint nonempty intervals \(U\) each with
\(|\Pi_{j(U)}(U)|\ge p\), putting \(p_k(I)=0\) if \(|I|<k\).
If \(p_1(I)<cmh_I\), set \(x_I=p_1(I)/(mh_I)\) and call
\(I\) small. Otherwise set
\[
    x_I=\min\left(\{1\}\cup
       \left\{\frac{k p_k(I)}{m h_I}:1\le k\le4,\
                       p_k(I)<c m h_I\right\}\right).
\]
For small intervals restrict \(k\) to 1 in the next assertion.
For \(0<z\le\min(c,x_I/k)\) there are \(k\) such intervals
each giving at least \(mz\) products in one fiber of \(\rho\),
by averaging over the at most \(h_I\) images.

Write \(x\ge y\) for the two largest values of \(x_I\), padding with
zeros. We claim \(x+y<\alpha\). Otherwise let \(v=\min(y,\alpha/2)\),
\(u=\alpha-v\), so \(u\le x\). Put \(R(z)=(1-z)/z\).
The following table gives choices with \(u/k\le c,\ v/j\le c\)
and upper bounds for the indicated ratio. Omit terms involving
\(v/j\) when \(j=0\).
\[
\begin{array}{c|cc|c}
 v& k&j& R(u/k)^k R(v/j)^j\,/\,12^{k+j-2}\\ \hline
 [0,0.078]&4&0&<0.995\\
 {[0.078,c]}&4&1&<0.980\\
 {[c,\alpha/2]}&3&2&<0.898
\end{array}
\]
Substitution at the endpoints suffices since
\((\log R)''(z)=z^{-2}-(1-z)^{-2}\ge0\) for \(0<z\le1/2\).
The first interval cannot be small since \(x\ge\alpha/2\).
If the second is small then \(v<c\), so \(j\le1\).
Take \(k\) fibers with at least \(mu/k\) products each in the first
interval and \(j\) with at least \(mv/j\) each in the second if
\(j>0\). Use \(F\) elsewhere in labelled intervals and correct the
quotient product by Lemma~\ref{lem:partition}. The correction works
for every choice within the fibers. Moving fixed factors to the
right by conjugation gives a product of \(k+j\) subsets of \(N\)
followed by a fixed element of \(N\). Their densities satisfy the
strict inequality in the matrix argument proving \eqref{eq:mix}.
Hence this product covers \(N\), a contradiction. In particular,
\begin{equation}\label{eq:xtotal}
             m\sum_I h_I x_I\le m(qx+(q-1)y)<\alpha n .
\end{equation}

At most three intervals are not small. Indeed, four such intervals
would supply four fibers of densities at least \(c\), and
\(R(c)^4<12^2\) gives the same contradiction.
For each small \(I\) take \(k=1\). Otherwise take a minimizing
\(k\) in the definition of \(x_I\), possible since \(x_I<1\).
Put \(a=p_k(I)\). Mark at most \(k-1\)
positions hitting all intervals \(U\) in \(I\) with
\(|\Pi_{j(U)}(U)|>a\). Indeed, mark the final position of such an
interval ending earliest and continue to the right. The marked
intervals are disjoint. This gives at most nine marks
and at most \(q+9\) remaining pieces
\(V\), each with \(|\Pi_{j(V)}(V)|\le a<cmh_I\le cn\).
By \eqref{eq:xtotal} the sum of their bounds \(a\) is less than
\(\alpha n\), counting \(a\) at most \(k\) times for each \(I\).

On a piece of length \(l\ge2a+2\) with \(a\le j(V)\le l-a\),
apply Lemma~\ref{lem:local} within \(V\). It gives an interval
\(I_i\) of length \(2h_i+d_i-1\) with \(d_i\ge l-2a+1\), hence
\(h_i\le a\), and an element \(z_i\) such that
\[
              z_i^j\in\Pi_j(I_i)\qquad(h_i-1\le j\le h_i+d_i).
\]
All other pieces satisfy \(l\le2a+1+2e(V)\) by \eqref{eq:balance}.
Consequently
\begin{equation}\label{eq:dtwo}
 \sum_i d_i\ge 2n-1-7(q-1)-9-(q+9)-2\alpha n
                   =0.05n-8q-12 .
\end{equation}
The first loss pays for the intervals \(T\) and twice all mismatches,
the next two for marks and remaining pieces.

\emph{Case 1.} By \eqref{eq:dtwo} some \(d_i\ge J\). Write
\(h=h_i,\ d=d_i,\ z=z_i\). Rotate to \(I_i V\).
We have \(h+d<n\) since \(z^n=1\). Put \(b=n-h\), so
\(|V|=2b-d\). There is no match for \(z\) in \(V\) of length
in \([b-d,b+1]\), since \(I_i\) would supply the inverse at the
complementary length. Choose the largest \(p<b-d\) with
\(z^p\in\Pi_p(V)\), allowing zero. At least \(b+1>3n/4\) terms
are unused. Apply the hypothesis to their conjugates in
\eqref{eq:insert}, with \(y=z\). Inserting a match of length
\(1\le j\le J\le d\) gives \(z^{p+j}\) at a length strictly
between \(p\) and \(b\), a contradiction.

\emph{Case 2.} Put \(E=\exp(N)\exp(Q)\). Then
\(\exp(G)\mid E\mid n\). Each interval \(I_i\) supplies an identity
at every positive multiple of \(E\) in \([h_i-1,h_i+d_i]\).
Let \(w_i\) be the difference between the last and first such
multiples, zero if there are fewer than two. Thus
\[
  W=\sum_i w_i\ge\sum_i d_i-2(q+9)E\ge 0.017n .
\]
Every sequence of \(D=\lfloor0.282n\rfloor\) terms over \(G\)
has an ordered product-one subsequence of positive length divisible
by \(E\) and at most \(0.0072n\). Indeed, in each of
\(\lfloor0.094m\rfloor\) successive intervals of \(3q-1\) terms
select \(2q\) terms with product in \(N\) by Theorem~\ref{thm:multiple}.
Apply the hypothesis to these products and expand.

Discard zero widths and take intervals in order of increasing
\(h_i/w_i\) until their width first totals at least \(0.0072n\).
With a fractional last interval the cost in \(\sum h_i\) would
be at most \(0.0072n\cdot\alpha n/W\), by weighted averaging.
Taking it whole adds at most \(cn\). Let \(\ell\) be their total
length. The sums of the available multiples fill the multiples of
\(E\) between two multiples \(L,B\) with \(B-L\ge0.0072n\).
By rounding at either end,
\[
   \max(L,\ell-B)+D
   \le (0.0072\alpha/0.017+c)n+(q+9)E+D<n .
\]
Outside these intervals take an ordered product-one subsequence of
greatest length divisible by \(E\), allowing zero. Fewer than \(D\)
terms remain unused there by \eqref{eq:insert}, so its length is
at least \(2n-\ell-D\ge n-B\). While it exceeds \(n-L\), use
\eqref{eq:delete} to remove a positive multiple of \(E\) of size
at most \(0.0072n\), keeping the product one. The length never
falls below \(n-B\). The deficit from \(n\) now belongs to
\([L,B]\) and is divisible by \(E\). Filling it with the available
subsequences preserves the product since each lies in an interval
disjoint from all outside positions. This contradiction proves the
theorem.
\end{proof}

\section{Normal direct products and a finite reduction}\label{sec:reduction}

To apply Theorem~\ref{thm:two}, we first bound the length needed
to find a product-one subsequence whose length is divisible by
a prescribed integer.

For a finite group \(X\), denote by \(\mathsf D^{\rm ord}(X)\) the
least length forcing a nonempty ordered product-one subsequence.
We abbreviate this constant to \(D(X)\).
For \(K\trianglelefteq X\) we have \(D(X)\le D(K)D(X/K)\)
by selecting into \(K\) in consecutive blocks. Also \(D(X)\le |X|\)
by comparing prefix products, including the empty one.

\begin{lemma}\label{lem:cosetshort}
Let \(H\le X\), \(I=[X:H]\), and suppose every element order in
\(X\) is at most \(M\). Let \(R\ge M\) be an integer. If
\(D(H\times C_t)\le B\), then every sequence of
\[
         B\left(1+\left\lfloor\frac{(I-1)R}{R-M+1}\right\rfloor\right)
\]
terms over \(X\) has an ordered product-one subsequence of positive
length divisible by \(t\) and at most \(RB\).
\end{lemma}

\begin{proof}
Act on the right cosets of \(H\) by right multiplication, starting
at \(o=H\). After each prefix let \(d(x)\) be the shortest length
of a subsequence reaching \(x\), with value \(R\) for unreachable
points and distances greater than \(R\). We have \(d(o)=0\).
Suppose no nonempty subsequence of length at most \(R\) returns
to \(o\). For the next term \(g\), let \(o=x_0,x_1,\ldots,x_{b-1}\)
be its cycle through \(o\). Then \(2\le b\le M\) and
\(d(x_{b-1})=R\) before the update. Afterwards
\(d'(x_i)\le d(x_{i-1})+1\) for \(1\le i<b\).
No distance increases, so their sum decreases by at least
\[
        \sum_{i=1}^{b-1}(d(x_i)-d(x_{i-1})-1)=R-b+1.
\]
The initial sum is \((I-1)R\). Hence each of the \(B\) successive
blocks of the indicated size supplies a subsequence of length
\(1\le j\le R\) with product \(h\in H\). Apply the hypothesis to
the records \((h,j\bmod t)\).
\end{proof}

We use the following elementary estimates. If \(P_i\) are groups
of prime power orders \(u_i\) for the same prime \(p\), then
\begin{equation}\label{eq:pbound}
          D\left(\prod_i P_i\right)\le 1+\sum_i(u_i-1).
\end{equation}
Indeed the augmentation ideal of \(\mathbb F_p[P_i]\), generated
by the differences \(1-g\), has \(u_i\)-th power zero. For
\(u_i>1\) take a central element \(z\) of order \(p\). Induction
in the quotient by \(\langle z\rangle\) puts the \(u_i/p\)-th
power inside the ideal generated by \(1-z\), and \((1-z)^p=0\).
For the direct product the augmentation ideal is the sum of the
extended ideals of the factors, which commute with one another.
Its power of the stated degree is therefore zero. In an ordered
product of that many differences the empty selection contributes
\(1\) to the identity coefficient and must be cancelled.

We also have \(D(S_4)\le12\). The normal Klein four subgroup
has bound three by \eqref{eq:pbound}, and \(D(S_3)\le4\).
Indeed, in an avoiding sequence of four terms the reflections are
distinct and the nonidentity rotations are equal, at most two
in number. With two reflections and two rotations, consecutive
rotations in cyclic order can cancel the product of the reflections
using one or both rotations. In alternating order the two choices
of a single rotation give opposite rotations after moving it past a
reflection, so one works. With three reflections put the rotation
first by a cyclic shift. The two products beginning with the first
reflection and ending with either of the other two give both
nonidentity rotations.

\begin{corollary}\label{cor:alternatingquotient}
Suppose \(N\trianglelefteq G\) has index at most \(3000\) and
\(r(N)\ge12\). If \(N\) has a quotient \(A_d\) with \(d\ge16\),
then \(\EGZ(G)\) holds.
\end{corollary}

\begin{proof}
Put \(X=A_d,\ s=d!/2,\ j=\lfloor d/4\rfloor\). We prove that
every sequence of \(\lfloor s/4\rfloor\) terms over \(X\) has
a match of length at most \(s/121000\) for each \(x\in X\).
Take \(j\) disjoint blocks of four letters. Let
\(H=(S_4^j\rtimes S_4)\cap A_d\), where the last \(S_4\) permutes
the first four blocks. Block permutations are even. Thus
\[
     |H|=24^{j+1}/2,\qquad D(H)\le C_j=12j(2j+1)^2.
\]
Indeed the series first taking the Klein groups, then the
alternating groups inside each block, then the even part of the
base group, and finally \(H\), has factors
\(C_2^{2j}, C_3^j, C_2^{j-1}, S_4\). Apply \eqref{eq:pbound}.

With \(M\) an upper bound on element orders, take \(t=\ord(x)\)
and \(B=C_j M\) in Lemma~\ref{lem:cosetshort}. Its conclusion
gives a match. Since the block length in parentheses is at most
\([X:H]R/(R-M+1)\), it suffices to check
\begin{equation}\label{eq:altchecks}
             \frac{R B}{(R-M+1)|H|}\le\frac14,\qquad
             121000 RB\le s.
\end{equation}
For \(16\le d\le23\) take
\[
\begin{array}{c|rrrr}
 d&16,17&18,19&20&21,22,23\\ \hline
 M&105&210&210&420\\
 R/M&2&6&2&2
\end{array}
\]
The order bounds follow by taking least common multiples of the
parts of the partitions of \(d\) with an even number of even parts.
Explicitly, starting with \(U_0=\{(1,0)\}\), form
\[
 U_i=\bigcup_{a=1}^i
 \{(\lcm(a,u),(\epsilon+a-1)\bmod 2):(u,\epsilon)\in U_{i-a}\}.
\]
The largest \(u\) paired with zero for \(i=16,\ldots,23\) are
\(105,105,140,210,210,420,420,420\). Substitution gives
\eqref{eq:altchecks}. For \(j\ge6\) take
\(M=\lfloor3^{d/3}\rfloor\), since \(a\le3^{a/3}\) for positive
integers \(a\), and \(R=2M\). The left side of the first inequality
and \(121000 RB/s\) are bounded respectively by
\[
       \frac{2j(2j+1)^2\,3^{(4j+3)/3}}{24^j},\qquad
       \frac{484000 C_j\,3^{2(4j+3)/3}}{(4j)!}.
\]
These are less than \(0.209\) and \(0.001\) at \(j=6\) and
decrease thereafter by taking successive ratios.

Write \(m=|N|,\ q=[G:N]\). For a multiplier \(z\in N\), take
\(m/s\) successive blocks of \(\lfloor s/4\rfloor\) terms in \(N\)
and obtain a match modulo the kernel in each block. If the cumulative
products and lengths are \(p_i,l_i\), then \(p_i z^{-l_i}\)
lies in the kernel. Including the empty prefix gives two equal
values, so the intervening selections give a match for \(z\) of
length at most \(m/121000\).

Finally, from \(\lfloor3mq/4\rfloor\) terms of \(G\) use
\(\lfloor m/4\rfloor\) successive blocks of \(3q-1\) terms.
Choose \(2q\) terms in each with product in \(N\) by
Theorem~\ref{thm:multiple}. A match for \(y^{2q}\) in \(N\)
gives a match for \(y\in G\) of length at most \(2mq/121000\).
The first condition of Theorem~\ref{thm:two} holds with the floor
of this bound, since \(2(q+9)/121000+20/m<0.05\).
\end{proof}

\begin{corollary}\label{cor:cube}
Let \(N\trianglelefteq G\) be isomorphic to \(S^v\), \(v\ge3\),
where \(s=|S|\) and \(S\) is one of the following groups.
\begin{enumerate}
\item \(A_d\) with \(d\ge13\).
\item \(\PSL_2(t)\) with \(t=16\) or a prime power \(t\ge19\).
\end{enumerate}
If \(\exp(G/N)\le s^{v-1}/32\), then \(\EGZ(G)\) holds.
\end{corollary}

\begin{proof}
We first check \(r(N)=r(S)\ge12\). For the linear groups use
the first-row subgroup argument of Corollary~\ref{cor:families}.
For the alternating groups it suffices to check \(A_{13}\), since
its conjugates generate \(A_d\). In the alternating group argument
of that corollary at \(b=13\), use three disjoint three-cycles in
\(A_{10}\). A character nontrivial on one, two or three cycles
has at least six conjugates in \(A_{10}\). Indeed the permutations
and inversions of the cycles give orbits of sizes \(6,12,8\).
In the first two cases inversion on a trivial coordinate is an odd
permutation fixing the character. In the last case interchange
two cycles with equal characters, also an odd permutation fixing
the character. Thus the orbits do not split on restriction to even
permutations. The two nontrivial eigenspaces in that argument would
therefore together have dimension at least twelve if \(A_{10}\)
acted nontrivially on them. The rest of the fixed-space argument
applies unchanged.

All element orders of \(S\) divide \(s/2\). Indeed the regular
permutation action has trivial sign, whereas an element of order
\(a\) with \(s/a\) odd would act with odd sign. Put \(m=s^v\)
and \(q=[G:N]\). Since \(s\ge3420\),
\[
 \frac{(q+9)\exp(N)\exp(G/N)}{mq}
 \le \frac{s^{v-1}/32+9}{2s^{v-1}}<0.016.
\]
We verify the second condition of Theorem~\ref{thm:two}.
It suffices to do the selection in \(X=S^3\). Indeed, in each
of \(s^{v-3}\) successive blocks of \(\lfloor0.094s^3\rfloor\)
terms make the selection on the first three factors. Comparing
prefix products on the other factors gives a nonempty consecutive
list of these selections whose product is one in all factors.
The total length is still divisible by \(\exp(S)\).

Apply Lemma~\ref{lem:cosetshort} with \(M=s/2,\ R=3s/2\).
It suffices to find \(H\le X\) and a multiple \(T\) of \(\exp(S)\)
with \(D(H\times C_T)\le B\) such that
\begin{equation}\label{eq:cube}
                B/|H|\le1/16,\qquad B/s^2\le0.0024 .
\end{equation}
Indeed, the input is at most \(3s^3/32\) and the length at most
\(3sB/2\).

For \(S=A_d\), put \(j=\lfloor d/4\rfloor\) and take \(H\)
to be the cube of the subgroup \(A_4^j\) on disjoint sets of
four letters. With \(T=L_d=\lcm(1,\ldots,d)\), take
\[
                     B=(6j+1)^2 L_d .
\]
This follows from \eqref{eq:pbound} on the normal subgroup
\(C_2^{6j}\) and the quotient \(C_3^{3j}\), and \(D(C_T)\le T\).
In general put \(L_b=\lcm(1,\ldots,b)\). We have \(L_b\le4^b\).
Indeed \(L_b\) divides \(L_{\lceil b/2\rceil}\binom b{\lfloor b/2\rfloor}\).
A prime power exceeding \(\lceil b/2\rceil\) and at most \(b\)
contributes its prime to the binomial coefficient by the factorial
valuation formula. Induction gives the bound since for odd \(b\)
the two equal central coefficients are each at most \(2^{b-1}\).
For the first inequality of \eqref{eq:cube} we have
\[
\begin{array}{c|rrrrr}
 i&15&19&23&27&31\\ \hline
 L_i&360360&232792560&5354228880&80313433200&72201776446800
\end{array}
\]
which gives \(B/12^{3j}<0.026\) for \(3\le j\le7\).
For \(j\ge8\), use \(L_d\le 4^d\), giving an upper bound
\((6j+1)^2 4^{4j+3}/12^{3j}\), decreasing from less than \(0.036\).

For the second inequality use \(L_d\le d!\), giving
\(B/s^2\le 4(6j+1)^2/d!<0.0024\) for \(d\ge13\).

For \(S=\PSL_2(t)\) put \(h=(t-1)/\gcd(2,t-1)\). The point
stabilizer on the projective line has normal translation group
of order \(t\) and cyclic quotient of order \(h\), by the upper
triangular matrices. Choose a prime power \(a\mid h\) with \(a\ge4\)
for odd \(t\) and \(a\ge5\) for even \(t\). This is possible since
otherwise \(h\) would divide six or, respectively, three.
Let \(H\) be the cube of the preimage of the subgroup of order
\(a\), and take \(T=s/2\).

If \(t\) is odd, then \(ta\mid T\) since \(s=th(t+1)\).
In the cyclic factor of order \(T\) take successive factors
of orders \(t,a,T/(ta)\). Combine the first with the translation
groups and the second with the three quotients of order \(a\).
By \eqref{eq:pbound} we may use
\[
            B=(4t-3)(4a-3)T/(ta)\le8s .
\]
Hence \(B/(ta)^3\le4/a^3\le1/16\) and \(B/s^2\le8/3420\).

If \(t=2^f\), take successive cyclic factors of orders
\(t/2,a,s/(ta)\). The translation groups together with
\(C_{t/2}\) have bound \(3f+t/2\) by \eqref{eq:pbound}. Thus
\[
            B=(3f+t/2)(4a-3)s/(ta)\le5s ,
\]
since \(3f\le3t/4\) for \(f\ge4\). Now
\(B/(ta)^3\le5/a^3\le1/25\) and \(B/s^2\le5/4080\).
This verifies \eqref{eq:cube} and proves the corollary.
\end{proof}

We now remove the restriction on the index in two applications.
We first show that if one of three sufficiently large sets meets
every coset of \(N\), then their ordered product is \(G\). The
quotient in this lemma can be arbitrary.

\begin{lemma}\label{lem:abchord}
Let \(N\trianglelefteq G\), \(r(N)\ge9\), and let
\(A,B,C\subseteq G\) each have density at least \(a=0.327\).
If \(C\) meets every coset of \(N\), then \(ABC=G\).
\end{lemma}

\begin{proof}
By translating \(C\) on the right it suffices to obtain \(1_G\).
Write \(m=|N|\) and call the size of the intersection of a set
with a coset of \(N\), divided by \(m\), its density in that fiber.
Suppose \(1_G\notin ABC\). The maximum fiber densities of \(A,B\)
sum to at most one. Otherwise the corresponding two fibers cover
their product coset by the pigeonhole principle, and \(C\) meets
the inverse coset. Taking inverses and cyclically shifting if necessary, we may
assume that the larger maximum \(x\) is attained in \(A\).
We use the bounds and notation
\[
        a\le x\le1-a,\qquad y=\min(x,1-x),\qquad z=\max(0,2a-x).
\]

Two fibers of densities \(s,t\) give density at least
\[
            F(s,t)=\frac{9st}{(1-s)(1-t)+9st}
\]
in their product coset. Indeed, move the representatives to the
right and apply the matrix estimate in the proof of \eqref{eq:mix}
to the two subsets of \(N\) and the inverse of the complement of
their product. Empty fibers give the bound zero.

In each output coset we can pair an \(A\)-fiber and a \(B\)-fiber
with densities summing to at least \(2a\), by averaging over the
first coset. This gives output density at least \(F(x,z)\).
To see this when \(z>0\), decrease the densities to sum \(2a\).
For this sum \(F(s,t)=9st/(1-2a+10st)\) is smallest at the
extremes \(x,z\). Also, fixing the \(A\)-fiber of density \(x\)
gives the bounds \(F(x,t)\) as \(t\) runs through the densities
of the \(B\)-fibers, one for each output coset.

Write \(h=1-x\), \(p=10x-1>0\). The function
\(F(x,t)=9xt/(h+pt)\) is increasing and concave in \(t\).
If \(x>a\), the line joining its values at \(z,y\) lies below
\(\max\{F(x,z),F(x,t)\}\) throughout \([0,y]\).
Averaging this linear lower bound gives
\[
 \frac{|AB|}{|G|}
 \ \ge\ \frac{(y-a)F(x,z)+(a-z)F(x,y)}{y-z}
 =\frac{9x(ha+pyz)}{(h+py)(h+pz)}>1-a .
\]
At \(x=a\) use \(F(a,a)>1-a\) directly.
For the last strict inequality, on each interval \([l,u]\) with
successive endpoints \(a,1/2,2a,1-a\), substitute
\(x=(l+uT)/(1+T)\) in
\[
                 9x(ha+pyz)-(1-a)(h+py)(h+pz).
\]
After multiplication by \((1+T)^4\), all five coefficients
exceed \(0.013\), \(0.139\), \(0.139\), respectively, on the
three intervals, by direct expansion. This includes the right
endpoints by the leading coefficients. Thus \(AB\) meets \(C^{-1}\),
a contradiction.
\end{proof}

\begin{theorem}\label{thm:abquotient}
Suppose that \(N\trianglelefteq G\), \(m=|N|\ge10^5\),
\(r(N)\ge9\), and \(Q=G/N\) is abelian. Assume that for each
\(x\in N\), every sequence of \(\lfloor0.33m\rfloor\) terms over
\(N\) has a match for \(x\) of length at most \(m/100\).
Then \(\EGZ(G)\) holds.
\end{theorem}

\begin{proof}
Put \(q=|Q|\), \(n=mq\), \(J=n/100\) and write \(Q\) additively.
From \(\lfloor0.66n\rfloor\) terms of \(G\) we have a match
of length at most \(J\) for any \(y\in G\). Indeed, in each of
\(\lfloor0.33m\rfloor\) successive blocks of \(2q-1\) terms,
take \(q\) with projected sum zero. Apply the hypothesis with
\(x=y^q\) to their products in \(N\) and expand.

Suppose that \(S\) of length \(2n-1\) avoids the required product.
We first record a consequence of the match bound. Delete \(e\) terms
and consider an interval \(V\) of length \(l\) in the resulting
circular sequence. If \(a\ge0\), \(a+e\le0.34n\), and
\(\min(j,l-j)\ge a\), then
\begin{equation}\label{eq:absize}
         l\ge2a+J+2\quad\Longrightarrow\quad |\Pi_j(V)|>a .
\end{equation}
Indeed, a violation gives by Lemma~\ref{lem:local} an interval
of length \(2h+d-1\), where \(h\le a\) and \(d\ge l-2a+1\),
supplying \(z^i\) for \(h-1\le i\le h+d\). We have \(h+d<n\).
The complementary interval has length \(2(n-h)-d-e\) and cannot
supply \(z^i\) at any length in \([n-h-d,n-h+1]\). Take a
largest length below this range giving such a product, allowing
zero. At least \(n-h+1-e>0.66n\) terms are unused. By
\eqref{eq:insert} a match for \(z\) among their conjugates
increases the length by at most \(J\le d\), a contradiction.

\smallskip
\noindent\emph{Restriction on a third of the circle.}
Let \(L=\lfloor(2n-1)/3\rfloor\). In every interval of length
\(L\) of \(S\), all but at most \(2q\) terms project into a
coset of a proper subgroup of \(Q\). Indeed, divide the remaining
terms into two intervals of lengths differing by at most one.
Choose ranks summing to \(n\), each within one of half the
corresponding length, with \(\lfloor L/2\rfloor\) in the first
interval. This is possible by rounding and increasing one or
both of the other lower halves by one. By \eqref{eq:absize}
with \(e=0\) all three product sets have density greater than
\(0.327\). By Lemma~\ref{lem:abchord} and cyclic rotation the
first product set misses some coset of \(N\).

In that interval, starting with the sumset \(\{0\}\), take
disjoint pairs of positions, adding the two-point set consisting
of zero and the projected difference whenever this enlarges the
sumset. At most \(q-1\) pairs are taken. If their differences
have all of \(Q\) as subset sums, one term per pair and a fixed
selection of other terms give all projected sums at rank
\(\lfloor L/2\rfloor\), a contradiction. Thus the sumset has
proper stabilizer in \(Q\). The unused positions project into
one coset of this stabilizer, since all their differences belong
to it.

\smallskip
\noindent\emph{Choosing pairs in overlapping intervals.}
We use the following observation over \(Q\). In a sequence of
more than \(12q\) terms we can discard at most \(12q\) terms so
that the rest lie in a coset \(c+H\), with \(h=|H|\), and have
the following property. Even after a further deletion of at most
\(4h\) positions, we can choose at most \(h-1\) disjoint pairs
so that the subset sums of their differences fill \(H\).

Start with \(H=Q\). If some further deletion prevents the desired
choice, make that deletion. Starting from \(\{0\}\), take disjoint
pairs one by one, adding the two-point set consisting of zero and
the difference whenever this enlarges the current sumset. At most
\(h-1\) pairs are used. The final sumset is a nonempty proper
subset of \(H\), and every difference of two unused terms belongs
to its stabilizer in \(H\). Discard the pairs and continue in the
resulting coset of this proper subgroup. The cost of the step
is at most \(6h\), and the orders at least halve at each step.
This proves the observation, including \(h=1\) with no pairs.

Divide the circle into \(50\) intervals \(V_i\) of lengths differing
by at most one, separated by \(50\) intervals of \(25q\) terms
each. Enlarge each \(V_i\) by the two adjacent separating intervals
and apply the observation to its image in \(Q\). Denote the cosets
by \(c_i+H_i\), with \(h_i=|H_i|\). Consecutive cosets intersect,
since their common \(25q\) positions lose at most \(24q\) terms
between the two applications. Let \(U_i\) consist of the retained
positions of \(V_i\) itself. We have
\[
 |U_i|\ge 0.04n-37q-2>0.039n,\qquad h_i>q/128 .
\]
For the bound on \(h_i\), the products at any fixed length
in \(U_i\) have at most \(mh_i\) possibilities. If \(h_i\le q/128\),
apply \eqref{eq:absize} with \(a=mh_i\) at length
\(\lfloor |U_i|/2\rfloor\), deleting the discarded positions of
\(V_i\).

\smallskip
\noindent\emph{Choosing the intervals for correction.}
Let \(H=\sum_i H_i\). All the cosets \(c_i+H_i\) lie in one
coset of \(H\), by their successive intersections. Choose a
shortest arc of indices whose subgroups sum to \(H\). Reserve
its first index. Reading along the arc, reserve a further index
precisely when its subgroup enlarges the sum of the subgroups
already reserved. The last index is reserved by minimality.
Write \(s\) for the number reserved and \(K_j\) for the sum
after \(j\) reservations. Since \(|K_1|>q/128\) and each
enlargement at least doubles the order, \(s\le7\).

In each reserved enlarged interval take the pairs from the
observation. Do this in order of increasing \(h_i\), avoiding
positions already used. Only its two neighbors can interfere,
and together they have used at most \(4h_i\) positions there.
Selecting one term per pair now permits a change of the
projected sum by any element of \(H\). The pairs are disjoint
from the \(U_i\) at all unreserved indices.

The unreserved indices give \(s\) gaps, possibly empty. Gap zero
runs from the last reservation back to the first. Gap \(j\),
for \(1\le j<s\), lies between reservations \(j\) and \(j+1\).
For each gap concatenate its \(U_i\) in order, obtaining a
sequence \(W_j\) of length \(L_j\). For \(1\le j<s\) put
\(d_j=|\sum_{i\text{ in gap }j}H_i|\), taking order one for an
empty gap. Then
\begin{equation}\label{eq:abgaps}
     d_j\le |K_j|/2\le q/4,\qquad \sum_{j=1}^{s-1}d_j<q/2 .
\end{equation}
Indeed, the groups in gap \(j\) lie in \(K_j\) and also in
the sum on the chosen arc with its first index omitted. The latter
sum misses part of \(K_1\) by minimality of the arc. Its intersection
with \(K_j\) is therefore proper. Now sum the geometric bounds
\(|K_j|\le q/2^{s-j}\). By the intersections of consecutive
cosets, every interval in \(W_j\) with \(j\ge1\) has at most
\(d_j\) possible images of its products at any fixed length.

\smallskip
\noindent\emph{Three intervals giving large fibers.}
Put \(d_0=q/2\), a real upper bound. The total gap length \(T\)
satisfies
\[
 T=\sum_{j=0}^{s-1}L_j\ge(50-s)(0.04n-37q-2)>1.70n.
\]
In gap \(j\) we seek disjoint intervals of length
\(\ell_j=\lceil0.66md_j+0.011n\rceil\). There are at least
three such intervals in total. Otherwise
\(p_j=\lfloor L_j/\ell_j\rfloor\) satisfy \(\sum_j p_j\le2\).
Since \(d_j\le q/2\) and \(\sum_j d_j\le q\), this gives
\[
       T<\sum_j(p_j+1)\ell_j
          \le 1.32n+9(0.011n+1)<1.70n .
\]

Choose three intervals in this way. Each chosen in gap zero
lies within an interval of length \(L\) of the original circle.
Indeed, its span is at most \(0.341n+1+37\cdot50q<L\), since
only separating intervals and discarded terms of unreserved
intervals intervene. In each such choice discard at most \(2q\)
further positions so that the remaining terms project into a coset
of a proper subgroup. Thus in every chosen interval from gap \(j\),
including gap zero, there are at most \(d_j\) possible images at
each fixed length.

To apply \eqref{eq:absize}, delete all separating intervals, all
discarded terms of the \(V_i\), and these further positions from
the circle. The three choices are now intervals, and the number of
deletions is at most
\[
                 e\le(37\cdot50+6)q<0.019n .
\]
An interval chosen in gap \(j\) has remaining length at least
\(\ell_j-2q\ge 0.66md_j+J+2\). Use half its remaining length
rounded down as its rank. With \(a=0.33md_j\le0.165n\),
\eqref{eq:absize} gives more than \(0.33md_j\) products.
Consequently each of the three sets has a fiber of density
greater than \(0.33\).

\smallskip
\noindent\emph{Completion in the original sequence.}
We now restore the positions needed for correction. Let \(T'\)
be the total length left in the gaps after the further deletions.
In every remaining portion of a gap outside the three intervals
fix half its terms rounded down. Including the three prescribed
ranks, this uses between \(T'/2-10\) and \(T'/2\) terms, since
there are at most \(s+6\) portions including the three intervals.
Let \(P\le7q\) be the number of reserved pairs. The number \(R\)
of retained terms in the reserved \(V_i\), before excluding
paired positions, satisfies
\[
 R\ge0.04n-37q-2>0.039n,\qquad T'+R=2n-1-e .
\]
One term per pair together with the choices in the gaps uses
at most \(T'/2+P<n\) terms. At least \(R-2P\) further terms
of the reserved \(V_i\) are available, and
\[
           T'/2-10+P+R-2P
             = n+(R-e-1)/2-10-P>n .
\]
Fix enough of these terms to reach \(n\).

All terms used project into one coset of \(H\), and \(nQ=0\).
Hence, once the three fibers have been specified, the pairs can
correct the total projected sum to zero. This same correction
works for every choice within those fibers. The terms restored for correction lie outside the three
chosen intervals. Rotate the circle to start at the first of them. Moving all fixed factors and coset representatives
to the right therefore gives three subsets of \(N\) of densities
greater than \(0.33\), followed by a fixed factor in \(N\).
Since \((1/0.33-1)^3<9\), the matrix estimate \eqref{eq:mix}
gives product one at length \(n\), a contradiction.
\end{proof}

\begin{corollary}\label{cor:abquotient}
Let \(N\trianglelefteq G\) with \(G/N\) abelian. Each of the following conditions implies \(\EGZ(G)\).
\begin{enumerate}
\item \(r(N)\ge9\) and \(N\) has a quotient \(A_d\) with
\(d\ge16\).
\item \(N\) is any of the direct powers in
Corollary~\ref{cor:cube}, with no restriction on the exponent
of \(G/N\).
\end{enumerate}
\end{corollary}

\begin{proof}
In the first case the proof of Corollary~\ref{cor:alternatingquotient}
gives matches in \(N\) from \(\lfloor m/4\rfloor\) terms through
length \(m/121000\), independently of the action on \(N\).
In the second case the proof of Corollary~\ref{cor:cube} gives
\(r(N)\ge12\) and an ordered product-one subsequence of positive
length divisible by \(\exp(N)\) and at most \(0.0036m\) from
\(\lfloor0.094m\rfloor\) terms. This is a match for every
\(x\in N\). In both cases \(m\ge10^5\), so the result follows
from Theorem~\ref{thm:abquotient}.
\end{proof}

The following argument treats a second class of quotients of
unrestricted order. We reserve a short interval whose products
of a fixed length project onto a set containing a subgroup of
index at most eight. This bounds the number of intervals in
Lemma~\ref{lem:partition} independently of the index of \(N\).

\begin{theorem}\label{thm:subgroup}
Let \(N\trianglelefteq G\), \(m=|N|\ge10^5\), \(r(N)\ge9\),
\(Q=G/N\), \(q=|Q|\) and \(n=mq\).
Suppose every sequence of \(\lfloor0.66n\rfloor\) terms over \(G\)
has a match of length at most \(J\le n/100\) for each \(y\in G\).
Then \(\EGZ(G)\) holds if
\[
       2\exp(Q)\mid q\qquad\text{or}\qquad
       (q+3)(J+5)\le0.12n .
\]
\end{theorem}

\begin{proof}
Let \(\rho:G\to Q\) be the quotient map. Suppose a sequence \(S\)
of length \(2n-1\) avoids product one at length \(n\).
Read it on a circle. The proof of \eqref{eq:absize} with no
deletions uses only the match hypothesis on \(G\). Thus for an
interval \(V\) of length \(l\),
\begin{equation}\label{eq:subsize}
  |\Pi_j(V)|>a\quad\text{if}\quad
 0\le a\le0.34n,\quad l\ge2a+J+2,\quad\min(j,l-j)\ge a.
\end{equation}
Let \(L_0=\lfloor(2n-1)/3\rfloor\). Then every interval \(I\)
of length \(L_0\) satisfies
\begin{equation}\label{eq:subthird}
                   \rho(\Pi_{\lfloor L_0/2\rfloor}(I))\ne Q .
\end{equation}
Indeed split the complement into two nearly equal intervals, taking
the two other ranks within one of half their lengths so that the
three ranks sum to \(n\). By \eqref{eq:subsize} each product set
has density greater than \(0.327\). Now use Lemma~\ref{lem:abchord}.

\smallskip
\noindent\emph{Reserving an interval.}
First suppose \(2\exp(Q)\mid q\). Put \(b=q/2\) and
\(L=\lceil5q/8\rceil-1\). Partition \(S\) into blocks of length
\(L\) with a final remainder of length less than \(L\).
Call a block \(I\) bad if \(1\notin\rho(\Pi_b(I))\).
There are at most \(3m-2\) other blocks. Otherwise from \(3m-1\)
of them choose products in \(N\) of length \(b\).
By Theorem~\ref{thm:multiple}, \(2m\) of these products give
product one in order, yielding the required length \(n\).
Hence there are more than
\[
                (2n-1)/L-1-(3m-2)>m/5
\]
bad blocks. In each, Proposition~\ref{prop:rankbound} gives
\[
       |\rho(\Pi_b(I))|\ge\min\{L-b+1,\lfloor b/2\rfloor+2\}
                       \ge q/8 .
\]
Extend each bad block to the right to length \(3q-1\), omitting
starts too near the end. Choose a disjoint family greedily from
the left. At most six starts are lost at the end, and each interval
accounts for at most six starts including its own, since
\(6L\ge3q-1\) for even \(q\ge4\). The family has size at least
\(m/30-1\). Around the circle take sixteen consecutive members
of least total span \(u\), including the intervening terms.
The interval \(U\) so obtained satisfies
\[
    16(3q-1)\le u\le15(2n-1)/(m/30-1)+3q<0.01n ,
\]
by averaging the sum of fifteen successive distances between starts.

For the \(i\)-th member let \(D_i\) be its set of projected
products of length \(2q\). It contains \(1\) by
Theorem~\ref{thm:multiple}, and has size at least \(q/8\) by
fixing \(2q-b\) further terms after the bad block.

We use the elementary fact that for \(1\in D\subseteq Y=\langle D\rangle\)
and \(\varnothing\ne F\subseteq Y\) with \(FD\ne Y\),
\begin{equation}\label{eq:subexpand}
                        |FD|-|F|\ge |D|/2 .
\end{equation}
Indeed let \(\kappa\) be the minimum difference, allowing also
\(D^{-1}\). Choose a smallest minimizing \(F\), inverting \(D\)
if necessary, and translate on the left so \(1\in F\).
For \(T=Y\setminus FD\), we have \(TD^{-1}\subseteq Y\setminus F\),
so \(T\) also minimizes, whence \(2|F|+\kappa\le|Y|\).
If a left translate \(F'\) overlaps \(F\), applying the minimum
to the intersection gives
\[
 |(F\cup F')D|\le 2|F|+\kappa-|F\cap F'|<|Y|.
\]
The minimum applies to the union too, forcing equality for the
intersection. Hence \(F=F'\) by minimality. Thus \(F\) is a
subgroup and \(FD\) comprises at least two right cosets of \(F\).
It follows that \(\kappa\ge\max\{|F|,|D|-|F|\}\).

Starting at \(\{1\}\), some multiplication by \(D_i\) in forming
\(D_1\cdots D_{16}\) increases the size by less than \(q/16\).
For the preceding product \(A\) and \(H=\langle D_i\rangle\),
\eqref{eq:subexpand} implies \((A\cap H)D_i=H\), since \(1\in A\)
and other coset parts cannot shrink. Subsequent sets contain \(1\).
We have proved
\[
                H\subseteq\rho(\Pi_k(U)),\qquad
                k=32q,\qquad [Q:H]\le8 .
\]
If instead we use the second hypothesis of the theorem, we simply
take \(U\) empty, \(u=k=0\) and \(H=\{1\}\).

\smallskip
\noindent\emph{The partition.}
Rotate to \(S=WU\). By Theorem~\ref{thm:multiple}, \(W\) has a
selection of length \(n-k\) with projected product one, since
\(q\mid n-k\), \(n-k\ge2q\) and \(|W|\ge n-k+q-1\).
Adjust the odd positions of \(W\) to this length by adding or
omitting positions. Among selections of this length with projected
product one take one differing least from the adjusted set.
It differs by at most \(q-1\) exchanges, by the pairing proof of
\eqref{eq:balance}, which compares any two sets of the same size.
With \(j(V)\) the number chosen in \(V\subseteq W\) and \(e(V)\)
the number of discrepancies with the original odd positions, we have
for every interval \(V\)
\begin{equation}\label{eq:subbalance}
 |2j(V)-|V||\le1+2e(V),\qquad
 e(W)\le |u/2-k|+1+2(q-1)<0.0051n .
\end{equation}

Apply the construction of Lemma~\ref{lem:partition} to \(W\),
starting with \(A=H\) supplied by \(U\). The set \(A\) contains
the original suffix product and stays available for all choices
of the prescribed ranks in the labelled intervals, by varying the
other intervals and \(U\). The boundary argument there uses only
the first inequality of \eqref{eq:subbalance} and a nonempty \(A\).
At a growth step the label is the order \(h\) of the left stabilizer
of \(A\). There is a correction interval \(T\) with
\(|T|\le3h+2e(T)\), and the union of two distinct left translates
increases the size by at least \(h\) by \eqref{eq:translate}.
The terminal step can label the remaining prefix without growth.
As before, for each subinterval \(V\) of an interval labelled \(h\),
\(|\rho(\Pi_{j(V)}(V))|\le h\).

Every available set remains invariant under right multiplication
by \(H\), so every increase is at least \(|H|\).
There are at most \([Q:H]\) labelled intervals and
\(\sum_T |T|\le3q+2\sum_T e(T)\). Write \(\beta=h/q\).
Proper labels have \(\beta\le1/2\) and sum to at most one after
normalization. Indeed growth labels sum to at most
\(|A_{\rm end}|-|H|\) before normalization, and if the terminal
set is proper its stabilizer acts on the nonempty complement,
so has order at most \(q-|A_{\rm end}|\).

Only the terminal interval can have label \(q\), and its length
is less than \(1.36n\). Otherwise the processed suffix of \(W\)
together with \(U\) has length at most \(0.64n\) and offers all
projected products at a rank differing from half its length by
less than \(0.011n\), by \eqref{eq:subbalance} and \(|u/2-k|\le0.005n\).
Extend this arc on the left to length \(L_0\). At least
\((2/3-0.64)n-2\) terms are added, so a fixed selection from them
can bring the rank to \(\lfloor L_0/2\rfloor\), contradicting
\eqref{eq:subthird}.

\smallskip
\noindent\emph{Densities in the fibers.}
Put \(w(V)=|V|-2e(V)\) and \(D=J+5\).
On a piece \(V\) of a labelled interval, \(w(V)\ge2a+J+2\)
and \(0\le a\le0.34n\) give \(|\Pi_{j(V)}(V)|>a\) by
\eqref{eq:subbalance} and \eqref{eq:subsize}. Thus one fiber
has density greater than \(a/(\beta n)\) relative to \(N\).
An interval of positive weight can be split into pieces of weights
within one of half that weight, since prefix weights change by
one in absolute value.

Choose one such fiber on each of several disjoint pieces and the
original terms elsewhere in labelled intervals. Correct the
projected product to one. The same correction works for all
choices inside those fibers. Moving representatives and fixed
factors to the right gives a product of subsets of \(N\) of the
indicated densities followed by a fixed element of \(N\). We may
use any subcollection of the pieces. Hence for lower bounds
\(0\le b_i\le0.66\) on these densities we have
\begin{equation}\label{eq:subcost}
 \sum_i f(b_i)\le2,\qquad
 f(b)=\max\{0,\log_9(9b/(1-b))\}\quad(b>0),\qquad f(0)=0 .
\end{equation}
Indeed keep only positive contributions. With at least three,
a violation contradicts the matrix estimate proving \eqref{eq:mix}.
With two, a violation gives densities summing to more than one.
A single contribution cannot exceed two in the stated range.

For an interval \(I\) with proper label let \(w=w(I)\) and
\(z_1=(w-D)_+/(2\beta n)\), where \(c_+=\max(0,c)\).
If \(z_1\le0.66\), take \(z=z_1\) and use a single bound \(z\),
omitting zero. This needs \(a=\beta nz\le0.33n\).
If \(z_1>0.66\), a bound \(0.66\) is available. At most one
interval has this property, since two would suffice by cardinality.
For this interval put
\[
                  z=\max\{0.66,(w-2D)/(2\beta n)\}.
\]
Use a single bound if \(z=0.66\). Otherwise split the interval
as above and use two bounds \(z/2\). Necessarily \(z<1\), since
for \(z\ge1\) both pieces give densities strictly greater than
\(1/2\) by taking \(a=\beta n/2\). Each piece has weight at least
\(w/2-1\ge\beta n z+J+4\), as needed. Thus \(w\le2\beta nz+D\)
with at most one extra cost \(D\) in total.

Let \(t\) be the contribution of this interval to \eqref{eq:subcost}.
Then
\[
                          z\le0.1+0.45t .
\]
For a single bound, \(z\le(1+9^{1-t})^{-1}\). Up to \(t=1\)
this function is convex and bounded by \(0.1+0.4t\).
From \(1\) to \(1.5\) use the derivative bound \((\log 9)/4<0.55\),
giving \(0.5+0.55(t-1)\le0.1+0.45t\). Thereafter \(z\le0.66\)
suffices. In the split case \(t=2f(z/2)>1\). On \([1,2]\)
the function \(2/(1+9^{1-t/2})\) is convex and its chord gives
\(z\le t/2\le0.1+0.45t\).

For the full label put \(x=(w-2D)_+/(2n)<0.68\), using two
pieces of bound \(x/2\) when positive. If absent put \(x=0\).
Write \(t_0=2f(x/2)\). By \eqref{eq:subcost} and the bounds
on proper labels,
\[
        x+\sum_{\rm proper}\beta z
          \le x+0.1+0.225(2-t_0)<0.921 .
\]
For \(x\le0.2\) this is at most \(0.75\). Otherwise substitute
\(x=2/(1+9^{1-t_0/2})\) and use convexity in \(t_0\) between
the endpoints \(x=0.2,0.68\), with \(2f(0.34)>11/8\).

On the other hand the sum of the labelled weights is at least
\(2n-1-u-3q-2e(W)\), since the correction intervals already
charge their own discrepancies. Thus
\[
 x+\sum_{\rm proper}\beta z\ \ge\
 \frac{2n-1-u-3q-2e(W)-([Q:H]+3)D}{2n}>0.93 .
\]
For the last inequality use \(u<0.01n\), \([Q:H]\le8\) in the
first case and \(u=0\), \((q+3)D\le0.12n\) in the second.
This is the desired contradiction.
\end{proof}

\begin{corollary}\label{cor:noncyclic}
The conclusions of Corollary~\ref{cor:abquotient} hold also when
the abelian quotient hypothesis is replaced by \(2\exp(G/N)\mid[G:N]\).
In particular they hold for every nonsolvable quotient.
\end{corollary}

\begin{proof}
In both applications we have matches in \(N\) from
\(\lfloor0.22m\rfloor\) terms through length \(0.005m\).
For the alternating quotient this follows from the proof of
Corollary~\ref{cor:alternatingquotient}, replacing \(R/M=6\)
by \(16\) at \(d=18,19\). In \eqref{eq:altchecks} the first
left side is now below \(0.22\) in every row and the second
inequality still holds. For the direct powers use the bounds
\(0.094m,0.0036m\) from Corollary~\ref{cor:cube}.
In each of \(\lfloor0.22m\rfloor\) successive blocks of \(3q-1\)
terms choose \(2q\) with product in \(N\) by
Theorem~\ref{thm:multiple}. Apply the match bound to these products
with multiplier \(y^{2q}\). Expanding gives the hypothesis of
Theorem~\ref{thm:subgroup} with \(J=n/100\).

For even \(q\) the condition \(2\exp(Q)\mid q\) is equivalent to
the Sylow \(2\)-subgroups of \(Q\) being noncyclic, by considering
the \(2\)-parts of element orders. Cyclicity passes to subgroups
and quotients. It is impossible for a nonabelian simple group,
which has even order by the odd order theorem \cite{FT} and whose
regular action has trivial sign. Indeed a generator of a cyclic
Sylow \(2\)-subgroup would act as an odd number of even cycles.
Thus every nonsolvable \(Q\) satisfies the condition.
\end{proof}

We now combine the preceding criteria to treat normal direct
powers without restricting the quotient.

\begin{theorem}\label{thm:unrestricted}
Suppose \(G\) has a normal subgroup isomorphic to \(S^v\).
Then \(\EGZ(G)\) holds in each of the following cases.
\begin{enumerate}
\item \(S=A_d\), \(d\ge11\), and \(v\ge1\).
\item \(S=\PSL_2(t)\), where \(t=16\) or \(t\ge19\) is a prime
power, and \(v\ge3\).
\end{enumerate}
In particular the conjecture holds for \(A_d\) and \(S_d\)
for every \(d\ge11\).
\end{theorem}

We give the extra estimates needed at the smaller alternating
degrees. In the proof of Theorem~\ref{thm:unrestricted} write \(s=|S|\).

\begin{lemma}\label{lem:smallalt}
For \(11\le d\le15\), let \(X=A_d\) or \(S_d\).
There is a subgroup \(H\le A_d\) of order \(h\) such that
\(D(H\times C_t)\le B\) for every element order \(t\) of \(X\),
and all these orders are at most \(M\), with the following parameters.
\[
\begin{array}{c|r|r|r}
 X&h&M&B\\ \hline
 A_{11},S_{11}&3456&30&1575\\
 A_{12}&41472&35&9912\\
 S_{12},A_{13},S_{13}&41472&60&16212\\
 A_{14},S_{14}&82944&84&29680\\
 A_{15},S_{15}&248832&105&53200
\end{array}
\]
\end{lemma}

\begin{proof}
For \(E=C_3^3\) we have
\[
 D(E\times C_e)\le\min(7e,3e+13),
 \qquad D(E\times C_e)\le3e\quad\text{if }3\mid e .
\]
The first bound \(7e\) uses \eqref{eq:pbound}. For the last one
take the subgroup \(C_3^4\) and the quotient of order \(e/3\).
For the middle bound every sequence in \(E\) of length 19 has a
zero sum of length at most three. Otherwise no value occurs three
times, giving ten distinct points with no three collinear.
An affine plane contains at most four of them, since five would
give ten pairs and at most two pairs in each of four directions.
Each of the thirteen parallel classes of planes thus accounts
for at most \(\binom42+\binom42+\binom22=13\) pairs. Each pair
lies in four planes, contradicting \(4\binom{10}2>13^2\).
In \(3e+13\) terms extract \(e-1\) disjoint zero sums of length at
most three in \(E\), then one more by \(D(E)\le7\).
Take a zero sum among their \(e\) tags in \(C_e\).
In \(C_3^4\) the same reasoning gives the bound \(3e+160\)
in the presence of the tag \(C_e\), since among 163 terms
three coincide.

At \(d=11\) let \(H=((S_4\wr S_2)\times S_3)\cap A_{11}\)
on two blocks of four and one triple. Take the normal Klein groups
in the two blocks, then the three normal groups of order three
in the resulting symmetric groups of degree three. The layers are
\(C_2^4,E,D_8\), where \(D_8\) is dihedral of order eight.
Indeed the sign on the triple is determined by the two other
signs and the block exchange swaps those two.

We use \(D(D_8)\le5\). In characteristic two take generating
reflections \(a,b\) and the central involution \(c=(ab)^2\).
Give \(1+a,1+b,1+c\) weights \(1,1,2\), respectively.
These three differences square to zero, and interchanging the
first two introduces the correction \(ab(1+c)\) of weight at
least two. On expanding \(ab=(1+(1+a))(1+(1+b))\) the first
two differences are in order. Thus moving the central difference
to the end and ordering the other two never decreases weight.
A second correction vanishes because \((1+c)^2=0\).
Every ordered nonzero monomial has weight at most four, so a
product of five augmentation factors vanishes. Take its identity
coefficient as in \eqref{eq:pbound}.

Write \(t=fe\), with \(f\) the \(2\)-part. Place \(C_f\) in the
bottom layer and \(C_e\) in the middle one. The bound is
\(5(4+f)D(E\times C_e)\), at most 1575 by the preceding estimates.
Indeed the orders in \(S_{11}\) are
\[
             1,2,3,4,5,6,7,8,9,10,11,12,14,15,18,20,21,24,28,30 .
\]

For \(12\le d\le15\) take
\(H=((S_4\wr S_3)\times S_{d-12})\cap A_d\), with a trivial
group on zero letters. The Klein groups give \(C_2^6\) and
the next layer is \(E\) for \(d\le14\), or \(C_3^4\) for \(d=15\).
The final quotient consists of the block permutations \(S_3\)
acting on the three signs, whose product is prescribed to be
one for \(d\le13\). For \(d\ge14\) the sign on the remaining
letters is determined by the other three. Thus the last layer
has bound \(3\cdot4=12\) or \(4\cdot4=16\) by \eqref{eq:pbound}
and \(D(S_3)\le4\).
Putting the tag on the middle layer gives respectively
\(7\cdot12(3M+13)\), \(7\cdot16(3M+13)\) at \(d=14\), and
\(7\cdot16(3M+160)\) at \(d=15\). The element orders throughout
follow by the cycle partition recurrence in the proof of
Corollary~\ref{cor:alternatingquotient}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unrestricted}]
Write \(N=S^v\), \(m=s^v\), \(Q=G/N\), \(q=|Q|\), \(n=mq\).
For \(S=A_d\) we have \(r(N)\ge9\). To see this it suffices to
check \(A_{11}\) by restriction and conjugacy. In the alternating
argument of Corollary~\ref{cor:families} at \(b=11\), a nontrivial
complex representation of \(A_8\) has degree at least seven.
Indeed the translations on \(\mathbb F_2^3\) have all seven nontrivial
characters in one orbit under \(\mathrm{GL}_3(2)\), and this linear
group acts by even permutations since transvections exchange two
pairs. By simplicity the translations cannot all act trivially.
Thus in dimension at most nine the two nontrivial eigenspaces
of the three-cycle must be fixed pointwise by \(A_8\).
The fixed-space and Gram matrix argument there applies unchanged.

\smallskip
\noindent\emph{Match bounds for \(11\le d\le15\).}
If \(v=1\), conjugation gives a quotient \(X\) of \(G\) isomorphic
to \(A_d\) or \(S_d\), since \(\Aut(A_d)=S_d\) in these degrees
(see the alternating case in \cite{Kohl}).
With \(R=4M\) in Lemma~\ref{lem:cosetshort} the table gives
\[
   \frac{RB}{(R-M+1)h}<0.66,\qquad RB\le |X|/100 .
\]
For each multiplier take \(t\) to be its order. The resulting
match in \(X\) lifts to matches in \(G\) with the same relative
bounds \(0.66,0.01\), by the prefix comparison in the proof of
Corollary~\ref{cor:alternatingquotient}.

For \(v\ge2\) use the rows for \(S=A_d\), which give
\(B/h<0.456\) and \(MB/s<1/240\).
For every element order \(t\) in \(N\) we have
\(D(H^v\times C_t)\le B^v\).
Indeed, if the coordinate orders are \(t_i\), embed \(C_t\)
in \(C_{\prod t_i}\), then take layers \(H\times C_{t_i}\)
successively. In Lemma~\ref{lem:cosetshort} use \(H^v\) and
\(R=24M^v\). The required input relative to \(m\) is at most
\[
             \frac{24}{23}(B/h)^v<0.22 .
\]
The selected length is at most \(24(MB)^v\).
Using \(2q\) terms from each block of length \(3q-1\) as in
Corollary~\ref{cor:noncyclic} gives the match hypothesis on \(G\)
with \(J=48n/240^v<n/100\).

\smallskip
\noindent\emph{The quotient.}
If \(2\exp(Q)\mid q\), apply Theorem~\ref{thm:subgroup} in these
five degrees and Corollary~\ref{cor:noncyclic} in all other cases.
Otherwise \(Q\) is solvable. The centralizer \(C_G(N)\) intersects
\(N\) trivially, so embeds in \(Q\) and is solvable. By
Theorem~\ref{thm:solvable} we can factor it out. The image of
\(N\) remains isomorphic to \(S^v\), and now
\[
          Q\le\operatorname{Out}(S)^v\rtimes S_v .
\]
Use \(G,Q,q,n\) for the groups and orders after this replacement.

For the projective groups, \(\exp(Q)\le4^v\log_2s\), since
\(L_v\le4^v\) and \(|\operatorname{Out}(S)|<\log_2s\)
by \cite[Theorem~1]{Kohl}. As \(s\ge3420,\ v\ge3\), this is
less than \(s^{v-1}/32\). Apply Corollary~\ref{cor:cube}.
For \(S=A_d,\ d\ge16\), the same argument works at \(v\ge3\).
At \(v\le2\) we have \(q\le2^v v!\le8\), so
Corollary~\ref{cor:alternatingquotient} applies.

For \(11\le d\le15\), at \(v=1\) we have \(q\le2\), so the
second condition of Theorem~\ref{thm:subgroup} holds with \(J=n/100\).
At \(v\ge2\) use \(q\le8^v\). Indeed a solvable subgroup of
\(S_v\) has order at most \(4^{v-1}\). Induct on \(v\), using
the product bound on orbits in the intransitive case. For \(a\)
blocks of size \(b\) in the imprimitive case use
\(4^{a-1}4^{a(b-1)}=4^{v-1}\). In the primitive case a minimal
nontrivial normal subgroup is elementary abelian and transitive,
hence regular. Thus \(v=p^k\), and a point stabilizer acts
faithfully on that subgroup by conjugation. The order is at most
\(p^{k(k+1)}\le4^{p^k-1}\), since \(\log_2p\le p-1\) and
\(\sum_{i=0}^{k-1}p^i\ge k(k+1)/2\).
The outer factors contribute at most \(2^v\), proving the bound.
Finally, with the match estimate above,
\[
  \frac{(q+3)(J+5)}n
       \le \frac{48(8^v+3)}{240^v}+\frac{20}{s^v}<0.12 .
\]
Theorem~\ref{thm:subgroup} completes the proof.
\end{proof}

We now use different intervals to prescribe products modulo different
direct factors. The factors need only be normal in the kernel in one
of the two cases below. For a nontrivial finite group \(Y\), let
\(d(Y)\) denote the least dimension of a complex representation
with nontrivial image.

\begin{theorem}\label{thm:several}
Suppose \(N\trianglelefteq G\) is an internal direct product
\(Y_1\times\cdots\times Y_b\), where \(2\le b\le5\) and each \(Y_i\)
is a product of nonabelian finite simple groups. Write
\[
 m_i=|Y_i|,\quad m=|N|,\quad Z_i=N/Y_i,\quad s_i=|Z_i|.
\]
Take \(e=1\) if we assume \(\EGZ(G/N)\), or \(e=2\) without this
assumption. In the following table use the pair \((D,A)\) in column \(e\).
\[
\begin{array}{c|c|cc}
 b&p&e=1&e=2\\ \hline
 2&1/20&(169,60)&(289,93)\\
 3&1/10&(196,68)&(324,101)\\
 4&1/10&(225,76)&(361,111)\\
 5&1/10&(256,84)&(400,120)
\end{array}
\]
Assume \(P(Y_i)\le p m_i\) for every \(i\), and
\(\prod_i d(Y_i)\ge D\). Then \(\EGZ(G)\) holds if, for each \(i\),
at least one of the following applies.
\begin{enumerate}
\item \(Y_i\trianglelefteq G\), \(m_i\ge10^4\) and \(r(Z_i)\ge6\).
\item \(m_i,s_i\ge10^6\), \(2e\exp(Z_i)\mid s_i\), and
\(r(Z_i)\ge33\) if \(e=1\), or \(r(Z_i)\ge43\) if \(e=2\).
\end{enumerate}
\end{theorem}

Let \(a=\lfloor m/(1+A)\rfloor\). Consider a list of nonempty subsets
of \(N\) to be multiplied in the given order. Suppose there are \(b\)
distinct members \(F_i\) mapping onto \(Z_i\), one for each \(i\),
and ten further members, each of size greater than \(a\). We claim
that the product of the list is \(N\).

On each \(F_i\) take the probability measure giving equal weights
to one representative of each element of \(Z_i\). On the ten large
sets take uniform measures, and on all other members take any
probability measures supported there. On real functions on \(N\),
use the averages of the right translation operators with these
measures. All operators fix constants and have norm at most one.
For each \(i\), the mean-zero functions constant on cosets of
\(Y_i\) form an invariant space for every operator and its adjoint.
The operator for \(F_i\) vanishes on this space, so the product
vanishes on the sum of these spaces.

On the orthogonal complement of this sum and the constants,
every nonzero singular value of each operator has multiplicity
at least \(D\). Indeed its singular space is invariant under left
translation. Each complex irreducible constituent is nontrivial on
every \(Y_i\), since the vectors fixed by a factor are functions
on the corresponding quotient. Irreducibles of a direct product
are tensor products, giving the asserted bound.
For a uniform measure on a set of density \(\beta\) the squared
Hilbert--Schmidt norm on this complement is at most
\(1/\beta-1<A\), by removing the constant direction as in
\eqref{eq:mix}. Thus the operator norm there is less than
\(\sqrt{A/D}\). Even after appending an arbitrary right translation,
the absolute trace of the product on this complement is less than
\[
                       A^5/D^4\le1 .
\]
Here we used Hilbert--Schmidt Cauchy--Schwarz at two of the ten
sets, operator norms elsewhere, and the table. The trace on the
constants is one. A right translation has trace zero unless it is
the identity. Positivity of the full trace for each appended
translation proves the claim.

Suppose that \(S\) of length \(2n-1\) avoids product one at length
\(n=|G|\). Write \(q=[G:N]\), \(Q=eq\), \(M=m/e\), and
\(\lambda=1+1/e\), as in Section~\ref{sec:lifting}.
We shall find disjoint intervals \(U_i\), each of length at most
\(0.03n\), and nonnegative integers \(k_i\) such that
\begin{equation}\label{eq:severaloffers}
             \Pi_{k_iQ}(U_i)\cap N\ \text{maps onto }Z_i .
\end{equation}

Fix \(i\) and abbreviate \(s=s_i,\ y=m_i,\ Z=Z_i\).
Partition \(S\) into blocks of length \(L\) specified below,
discarding a final remainder. Call a block bad if no subsequence
of length \(sq/2\) has product in \(Y_i\). At most \(3y-2\)
blocks are not bad. Otherwise, choosing one such product from
each of \(3y-1\) blocks, Theorem~\ref{thm:multiple} in \(Y_i\)
gives \(2y\) products whose ordered product is one, a contradiction.
This counting argument uses only that \(Y_i\) is a subgroup.

\smallskip
\noindent\emph{Case 1.}
Use \(L=\lceil9sq/14\rceil\). Since \(s,y\ge10^4\),
the number of bad blocks is at least
\(\lfloor(2n-1)/L\rfloor-3y+2>0.11y\).
The quotient \(G/Y_i\) is nonsolvable since it contains \(Z\).
Its exponent divides \(sq/2\) by the argument of
Corollary~\ref{cor:noncyclic}. Thus on each bad block the products
of length \(sq/2\) have more than \(sq/7\) distinct images in
\(G/Y_i\), by Proposition~\ref{prop:rankbound}. At least one
image lies in \(Z\), by Theorem~\ref{thm:multiple} in \(G/N\):
\(sq/2\) is a multiple of \(q\) at least \(2q\) and
\(L\ge sq/2+q-1\).

Take fourteen successive bad blocks, ignoring intervening blocks.
In each projected set choose one element in \(Z\), translate the
set to contain \(1\), and move the chosen elements to the right
by conjugation. The resulting sets still have size greater than
\(sq/7\). Starting at \(\{1\}\), some multiplication grows the
product by less than \(sq/14\). As in the proof of
\eqref{eq:subexpand} and its application, the product then
contains the subgroup generated by that set. Its index is at
most six. The action of \(G/Y_i\) on its cosets, restricted to \(Z\), must be
trivial, since otherwise removing the constant line gives a
nontrivial real representation of degree at most five.
Thus the subgroup contains \(Z\). Restoring the chosen right
factor preserves this inclusion. The span of these fourteen
blocks therefore satisfies \eqref{eq:severaloffers}, with
\(k_i=7s/e\), since an element of \(G\) mapping into \(Z\) lies
in \(N\).

\smallskip
\noindent\emph{Case 2.}
Work in cells of length \(\lambda Q\). Use
\[
\begin{array}{c|ccc}
 e&t&L&c\\ \hline
 1&\lfloor0.65s/2\rfloor&2tq&34\\
 2&\lfloor0.662s/3\rfloor&3tq&44
\end{array}
\]
There are more than \(0.076y\) bad blocks in the first row
and more than \(0.021y\) in the second. In a bad block put
\(r=s/(2e)\) and \(a'=\lfloor s/c\rfloor\).
We claim that the products of length \(rQ\) in \(N\) have
more than \(a'\) distinct images in \(Z\).

Indeed, Lemma~\ref{lem:normalgap} holds with every \(B_j\)
replaced by its image under any homomorphism from \(N\) onto
a group \(Z\), with the conclusions interpreted in \(Z\).
To see this, take the images of the rank-one products in the
initial sequence \(W\) and do all subsequent set operations in
\(Z\). For each insertion or deletion first choose an actual
subsequence in \(G\) representing the specified image. The
transformed block products are in \(N\), so their images act
by the same left or right multiplications used in the proof.
No conjugation by an element outside \(N\) is applied to an
element of \(Z\).

For the two rows above, \(t\ge3a'+e\) and
\[
  2a'+1\le r\le\lambda t-(3\lambda-2)a'-1,\qquad
  \lambda t-(3\lambda-1)a'+2\lambda-2\ge r .
\]
These follow by rounding down \(t\) at a loss of at most one,
using \(s\ge10^6\). If the claim failed, the interval would
therefore fail the largeness test \eqref{eq:normalranks} in
\(Z\) with parameter \(a'\). The lemma would give an interval
of ranks starting at most at \(a'-1\) and ending at least at
\(r\), offering the identity at all multiples of the order of
a certain element of \(Z\). Since \(\exp(Z)\mid r\), this
contradicts badness.

Take \(2c\) successive bad blocks. Their projected sets in \(Z\)
have size greater than \(s/c\). Translate them as in Case 1.
A multiplication with growth less than \(s/(2c)\) gives a
subgroup of index less than \(c\), necessarily all of \(Z\)
since \(r(Z)\ge c-1\). This gives \eqref{eq:severaloffers}
with \(k_i=2cr\).

\smallskip
\noindent\emph{Disjoint choices.}
For each \(i\) group the bad blocks consecutively into disjoint
lists of the indicated size, discarding the last incomplete list.
Take their spans. Fewer than \(2/0.03\) spans can have length
above \(0.03n\). In Case 1 we have at least
\(\lfloor0.11\cdot10^4/14\rfloor=78\) spans, and in Case 2
at least \(\lfloor0.021\cdot10^6/88\rfloor=238\).
Thus each family has at least nine disjoint candidates within
the length limit. Take a shortest remaining candidate, discard
its family and remove intersecting candidates in the other
families. At most two in each other family are removed, since
each is at least as long as the chosen interval. This gives the
desired \(b\) intervals.

\begin{proof}[Proof of Theorem~\ref{thm:several}]
Read \(S\) on a circle, which preserves avoidance. Between the
intervals just found lie \(b\) gaps. In each take as many whole
cells of length \(\lambda Q\) as possible, writing \(T\) for their
total number. With \(P=P(N)\) and \(l=b+9\) we have
\[
 P\le p^b m,\qquad
 \lambda T\ge(2-0.03b)M-2b-1 .
\]
The first inequality follows by taking the product of the coordinate
least common multiples. The following numerical inequality will
be used in both cases:
\begin{equation}\label{eq:severalbudget}
 0.03 b M+l\big((3\lambda-1)a+P\big)+100<M .
\end{equation}
Indeed \(M\ge5\cdot10^7\) and direct substitution in the table gives
\[
 0.03 b+l\left(\frac{2e+3}{1+A}+ep^b\right)<0.99 .
\]

Use the large intervals of cells of Section~\ref{sec:lifting} in
the separate gaps, now with the full kernel \(N\) and parameter
\(a\). If ten disjoint large intervals exist, use their rank
ranges \(J_t\), the fixed ranks \(k_i\) on the reserved intervals,
and \([0,H(t')]\) in each of the at most \(b+10\) remaining gaps.
The lower endpoints sum to at most
\(0.03bM+10(2a+1)<M\). By the same upper endpoint estimates as
in the proof of Theorem~\ref{thm:normal}, the upper endpoints sum
to at least
\[
 \lambda T-10\big((3\lambda-2)a+3/2\big)-(b+10)>M .
\]
Both inequalities follow from \eqref{eq:severalbudget}.
Choose ranks totalling \(M\). Using \eqref{eq:severaloffers}
and the product estimate above, we get product one at length
\(MQ=n\).

Otherwise mark at most nine cells meeting all large intervals,
by the earliest-endpoint procedure in each gap. Leave out the
reserved intervals and the marked cells. At most \(l\) intervals
of cells remain, none large. Apply Lemma~\ref{lem:normalgap} in
each. Put \(\Delta=(3\lambda-1)a-2\lambda+2\).
By \eqref{eq:severalbudget}, the sum of their cell counts times
\(\lambda\) is at least
\[
             \lambda(T-9)>M+l(\Delta+P).
\]
In particular the longest has cell count \(t\) with
\(\lambda t\ge\Delta+2P\), since \(lP<M\).
Use the progression argument at the end of the proof of
Theorem~\ref{thm:normal}, starting with this interval.
For clarity, let \(x\) be the element order supplied there.
Keep the multiples of \(x\) in its interval of ranks, and in
each other interval keep the multiples of the least common
multiple of \(x\) and its own order, or zero if there are none.
The first progression has width at least \(x\lfloor P/x\rfloor\), since it comes
from an interval of width at least \(2P\) and \(x\le P\).
Each later step is a multiple of \(x\) at most \(P\).
The sums therefore cover every multiple of \(x\) between their
extremes. The minima sum to at most \(l(a+P)<M\) and the maxima
to at least \(\lambda(T-9)-l(\Delta+P)>M\).
Since \(x\mid M\), the ordered product-one subsequences supplied
by the lemma concatenate to one of length \(n\).
\end{proof}

We prove the following quantitative form of Theorem~\ref{thm:finite}.
\begin{theorem}\label{thm:explicit}
If a finite group \(G\) fails Olson's conjecture, then
\[
                    |G/\rad(G)|<2^{34\,000}.
\]
\end{theorem}

The proof uses bounds for finite simple groups that depend on the classification. We first give a sufficient condition for a normal subgroup to force \(\EGZ(G)\), independently of its quotient.

\begin{lemma}\label{lem:lift}
Let \(N\) be a normal subgroup of \(G\), with \(|N|=m\) and \([G:N]=h\).
If \(2d\mid m\) and \(3\Eo_d(N)\le m+2d\) for some \(d\ge1\), then \(\EGZ(G)\) holds.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:multiple}, \(\Eo_{2h}(G/N)\le3h-1\). Apply \eqref{eq:extension} and \eqref{eq:block} to obtain
\[
   \Eo_{mh}(G)\le (m-2d)h+(3h-1)\Eo_d(N)
         \le 2mh-\Eo_d(N)\le2mh-1 .\qedhere
\]
\end{proof}

For a nonabelian finite simple group \(S\), write \(s=|S|\) and let \(d(S)\) denote its least nontrivial complex representation degree. We have \(r(S)\ge d(S)\) by complexification and \(s>d(S)^2\) by the sum of squares of the complex irreducible degrees.

Let \(u\) be the maximum element order in \(S\). By the odd order theorem \cite{FT}, \(s\) is even. The regular permutation action has trivial sign since \(S\) is nonabelian simple. An element of order \(v\) acts as \(s/v\) cycles of length \(v\), so \(s/v\) is even and \(\exp(S)\mid s/2\).

By \cite[Lemma~4.1(1)]{Bors}, applied to the inner automorphisms, \(u<s^{1/3}\) except possibly for \(S\cong\PSL_2(q)\), \(q\ge5\), when \(u\le q+1\). In the latter case \(s=q(q^2-1)/\gcd(2,q-1)\) and
\((q+1)^3/s\le2(q+1)^2/(q(q-1))<4\).
Since \(P(S)\le u^2\) and \(4^{2/3}<3\), in all cases
\begin{equation}\label{eq:orders}
                     u^3<4s,\qquad P(S)/s<3s^{-1/3}.
\end{equation}

\begin{corollary}\label{cor:simplepowers}
Suppose that \(N\trianglelefteq G\) is isomorphic to \(S^v\) for some \(v\ge1\).
\begin{enumerate}
\item If \(\EGZ(G/N)\) holds, then \(\EGZ(G)\) holds whenever \(d(S)\ge193\) or both \(s\ge10^{18}\) and \(r(S)\ge130\).
\item For arbitrary \(G/N\), we have \(\EGZ(G)\) whenever \(d(S)\ge353\) or both \(s\ge10^{18}\) and \(r(S)\ge199\).
\end{enumerate}
\end{corollary}

\begin{proof}
Put \(m=s^v\). We have \(\exp(N)=\exp(S)\mid m/2\) and \(r(N)\ge r(S)\), since a nontrivial representation restricts nontrivially to some factor. The least common multiple of the orders of two elements of \(N\) divides the product of the corresponding least common multiples in their coordinates. Hence \(P(N)\le P(S)^v\) and \(P(N)/m\le P(S)/s\), since \(P(S)\mid s\).

Let \(e=1,2\) denote the respective cases of the corollary. Use the corresponding case of Theorem~\ref{thm:normal} with
\[
   a=\left\lfloor\frac{m}{1+R^{1-2/k}}\right\rfloor
\]
and the parameters below. In every row \(r(N)\ge R\), so \eqref{eq:mix} gives the product hypothesis. Also \(m>R^2\), by the degree bound or the stated lower bound on \(s\), whence \(a\ge5\).
\[
\begin{array}{c|l|r|r|r|r}
 e&\text{Condition}&k&R&A&H\\ \hline
 1& d(S)\ge193                         &8&193&517807&333968\\
 1& s\ge10^{18},\ r(S)\ge130           &9&130&440735&\\
 2& d(S)\ge353                         &8&353&814387&499478\\
 2& s\ge10^{18},\ r(S)\ge199           &10&199&690370&
\end{array}
\]
When \(s\ge10^{18}\), \eqref{eq:orders} gives \(P(S)/s<3/10^6\). In the rows assuming \(d(S)\ge R\), we have \(P(S)/s<R^{-2/3}\). Indeed, outside the projective exception above, \(P(S)/s<s^{-1/3}<R^{-2/3}\). In the exception, removing the constant line from the permutation representation on the projective line gives \(q\ge d(S)\ge R\). Consequently
\[
      \frac{P(S)}s\le\frac{2(q+1)}{q(q-1)}
              <\frac3q\le\frac3R<R^{-2/3},
\]
since \(R>27\).

For the integer checks, the entries satisfy \(A^k<10^{4k}R^{k-2}\) and \(H^3<10^{12}R^2\) when \(H\) is specified. Set \(\eta=10^4/H\) in those rows and \(\eta=3/10^6\) otherwise. Thus
\[
   \frac{k((2e+3)a+eP(N)-1)}{m}
   < k\left(\frac{(2e+3)10^4}{10^4+A}+e\eta\right)<1.
\]
Indeed, subtracting the middle expression from \(1\) gives, in table order,
\[
  \frac{28680511}{11016915511},\quad
  \frac{48188677}{30049000000},\quad
  \frac{76784993}{205881584993},\quad
  \frac{1639889}{3501850000}.
\]
This verifies the remaining hypothesis of Theorem~\ref{thm:normal}.
\end{proof}

Suppose \(G\) fails the conjecture. By Theorem~\ref{thm:solvable},
\(X=G/\rad(G)\) also fails it. Since an extension of solvable groups is solvable, \(\rad(X)=1\).
Its socle, the product of its minimal nontrivial normal subgroups, is a direct product
\[
                    M=\Soc(X)=S_1\times\cdots\times S_j
\]
of nonabelian simple groups. For completeness, take a minimal nontrivial normal subgroup \(N\) of \(X\) and a minimal nontrivial normal subgroup \(T\) of \(N\). The \(X\)-conjugates of \(T\) generate \(N\), and distinct ones commute since their intersection is trivial. They are nonabelian, for otherwise \(N\) would be abelian. Each has trivial center by minimality in \(N\), so their product is direct. Every normal subgroup of \(T\) is then normal in \(N\), proving simplicity. Distinct minimal normal subgroups of \(X\) likewise commute and have trivial center.

The factors \(S_i\) are the minimal nontrivial normal subgroups of \(M\). Indeed, a normal subgroup projecting nontrivially to a factor contains it, by taking commutators with that factor. Thus every subproduct specified by isomorphism types is normal in \(X\). Also \(C_X(M)=1\), since otherwise this centralizer would contain a minimal normal subgroup of \(X\), contained in \(Z(M)=1\). Hence \(X\) embeds in \(\Aut(M)\).

Let \(S\) be a factor of \(M\). Applying Corollary~\ref{cor:simplepowers}(2) to the product of all copies of \(S\) gives
\[
                      d(S)\le352,\qquad s\le199!.
\]
Indeed, if \(s\ge10^{18}\) then \(r(S)\le198\). Every nontrivial representation of \(S\) is faithful. By complexifying and adding trivial summands, we can therefore embed \(S\) in \(\mathrm{GL}_{198}(\mathbb C)\). Collins's bound in Jordan's theorem \cite[Theorem~A]{Collins} gives \(s\le199!\), since \(S\) has no nontrivial abelian normal subgroup. For \(s<10^{18}\) the bound is immediate.

Partition the factors by least complex degree, counting multiplicities.
Each class gives a normal subproduct of \(X\).
\[
 \begin{array}{c|c|c|c}
 \text{Class}&d(S)&s\text{ less than}&
     \text{Prime divisors at most}\\ \hline
 \mathrm A&3\text{--}8&2^{40}&17\\
 \mathrm B&9\text{--}43&2^{220}&87\\
 \mathrm C&44\text{--}352&2^{1238}&705
 \end{array}
\]
A nonabelian simple group has \(d(S)\ge3\). In degree two the
determinant would be trivial, so an involution would act as the
central scalar \(-I\), contrary to faithfulness.
For class A, embed \(S^9\) in \(\mathrm{GL}_{72}(\mathbb C)\)
by the direct sum of faithful representations of degree eight,
allowing trivial summands. Each abelian normal subgroup projects
trivially to every factor, so \(s^9\le73!<2^{360}\) by
\cite[Theorem~A]{Collins}. Likewise in class B, \(s^2\le87!<2^{440}\).
In class C use \(199!<2^{1238}\). Each prime divisor is at most
\(2d(S)+1\) by \cite[Theorem~1]{FTprime}, since a larger one would
give a nontrivial abelian normal Sylow subgroup.
For class A, \eqref{eq:orders} gives \(u<2^{14}\).

For a nonabelian simple group \(S\), put \(I=\{x\in S:x^2=1\}\). We claim that
\begin{equation}\label{eq:involutions}
                    |I|\le 1+\frac{s-1}{d(S)} .
\end{equation}
Indeed, for a complex irreducible representation \(V\) with character \(\chi\), let \(\tau\) interchange the two factors of \(V\otimes V\). The average of \(x\otimes x\) over \(x\in S\), with \(x\) acting on \(V\), projects onto the invariant subspace. This subspace has dimension at most one since it identifies with \(\operatorname{Hom}_S(V^*,V)\). As \(\tau\) commutes with this projection and has square one, the average of
\(\operatorname{tr}(\tau(x\otimes x))=\chi(x^2)\) is at most one. Summing the regular character at \(x^2\) over \(x\in S\) and dividing by \(s\) now gives
\[
    |I|\le\sum_{\chi}\chi(1)
       \le1+\frac{1}{d(S)}\sum_{\chi\ne1}\chi(1)^2
       =1+\frac{s-1}{d(S)},
\]
where \(\chi\) runs over the irreducible characters.

Take the cyclic groups generated by each nonidentity member of \(I\) and by one member of each inverse pair outside \(I\). This cover has at most
\[
        |I|-1+\frac{s-|I|}{2}
          \le \frac{s-1}{2}\left(1+\frac1{d(S)}\right)
\]
members. Thus we can use at most \(\rho s\) cyclic groups with
\(\rho=2/3\), since \(d(S)\ge3\).

Suppose class A is nonempty and let \(N\) be the product of its
\(v\ge1\) factors of total order \(m\). Taking products of the cyclic covers gives at most \(\rho^v m\) abelian subgroups covering \(N\).
For each \(p\mid m\), let \(b_{ip}\) be the largest power of \(p\) occurring as an element order in the \(i\)th factor, allowing 1. Let \(q_p\) be the least power of \(p\) strictly greater than \(\sum_i(b_{ip}-1)\), and set \(q=\prod_{p\mid m}q_p\).
We have \(q\mid m\) since
\(\prod_i b_{ip}\ge1+\sum_i(b_{ip}-1)\) and \(\prod_i b_{ip}\mid m\).

We verify that \(\Eo_q(A)\le2q-1\) for every member \(A\) of this cover.
Write its Sylow \(p\)-subgroup as \(H=\prod_i C_{c_i}\), where \(c_i\le b_{ip}\) are powers of \(p\), and put \(c=\sum_i(c_i-1)<q_p\). Given \(q_p+c\) terms \(g\) of \(H\), append a coordinate \(1\) in \(C_{q_p}\), written additively. In the group algebra over \(\Fp\) of \(H\times C_{q_p}\), the product of all factors \(1-[(g,1)]\) vanishes. Indeed, writing the cyclic generators minus the identity as variables, their powers at the respective cyclic orders vanish, and the maximum possible degree of a nonzero monomial is \(c+q_p-1\). Each factor has zero constant term in these variables. The coefficient at the identity therefore requires a nonempty zero sum to cancel the contribution of the empty choice. Its length is a multiple of \(q_p\) less than \(2q_p\), hence exactly \(q_p\).

For abelian groups \(A_1,A_2\), if \(\Eo_{u}(A_1)\le2u-1\) and \(\Eo_{w}(A_2)\le2w-1\), then \(\Eo_{uw}(A_1\times A_2)\le2uw-1\). Extract \(2u-1\) disjoint \(w\)-term zero sums in the second coordinate, then take \(u\) of their first-coordinate sums totaling zero. Commutativity permits the chosen positions to interlace. Iterating proves the assertion for \(A\). It follows by counting positions in the cover that
\begin{equation}\label{eq:cover}
              \Eo_q(N)\le \rho^v m(2q-2)+1 .
\end{equation}

For every prime divisor \(p\) of \(m\), minimality of \(q_p\)
gives \(q_p\le p\sum_i(b_{ip}-1)\le p v2^{14}\).
Since the seven primes through 17 have product \(510510<2^{19}\),
we have \(q\le2^{117}v^7\). For \(v\ge320\) we obtain \(6\rho^v q<1\).
Indeed \(\log_2(3/2)>0.58\) by taking fiftieth powers, and
\(120+7\log_2v<0.58v\) at \(v=320\) and thereafter by differentiation.
In particular \(q<2^v\), since \(\rho>1/2\). As \(2^v\mid m\)
and \(q\mid m\), we have \(2q\mid m\). Equation~\eqref{eq:cover}
gives \(3\Eo_q(N)<m+3\le m+2q\), contradicting Lemma~\ref{lem:lift}.
Thus class A contains fewer than 320 factors.

For any fixed isomorphism type \(S\) in class B, let \(N=S^v\)
be the product of all its copies in \(M\). We first prove
\(v\le25\). Put \(s=|S|,\ m=s^v,\ q=[X:N]\) and \(n=mq\).
Assume \(v\ge26\). Let \(H\) be a largest Sylow subgroup of
\(S\), of order \(h\). There are at most 23 prime divisors of
\(s\), by counting the primes through 87. If there are at least
nine then \(h\ge23\) and \(s\le h^{23}\). Otherwise \(s\le h^8\).
Hence in both cases
\[
                     v s/h^{v-1}\le 26/23^2<0.05 .
\]
In the second case use \(26/2^{17}<26/23^2\), and both bounds
decrease for \(v\ge26\).

For \(t=\exp(S)\), equation~\eqref{eq:pbound} and successive
blocks clearing the cyclic coordinate give
\[
       D(H^v\times C_t)\le vht\le vhs .
\]
Apply Lemma~\ref{lem:cosetshort} in \(N\) with \(R=2s\) and
element order bound \(s\). The required input is at most
\(2vhs\,m/h^v<0.1m\), and the selected length is at most
\(2vhs^2\). Since \(t=\exp(N)\), the same selection matches
any given multiplier in \(N\). Apply this to the products of
\(2q\) terms chosen in each successive block of \(3q-1\)
terms over \(X\), using Theorem~\ref{thm:multiple} in \(X/N\).
For a multiplier \(z\in X\) take \(z^{2q}\) in \(N\).
Thus we have matches in \(X\) on input at most \(0.3n\) through
length
\[
                       J=4qvhs^2<n/100 ,
\]
since \(h\le s,\ s>9^2\) and \(v\ge26\).

If \(2\exp(X/N)\mid q\), Theorem~\ref{thm:subgroup} now
contradicts failure in \(X\). Otherwise \(X/N\) is solvable.
As \(N\) is centerless and \(\rad(X)=1\), its centralizer in
\(X\) is trivial. As in the proof of Theorem~\ref{thm:unrestricted},
the solvable permutation group on the \(v\) factors has order
at most \(4^{v-1}\), so \(q\le(4\log_2s)^v\). We obtain
\[
 \frac{(q+3)(J+5)}{n}
 \le 20vs^3\left(\frac{4\log_2s}{s}\right)^v
 \le 20\cdot26\cdot82^3\cdot3^{-26}<0.12 .
\]
For the middle inequality the expression decreases in \(s\ge82\)
and in \(v\ge26\), and \(4\log_2 82<82/3\).
Again Theorem~\ref{thm:subgroup} applies. This proves \(v\le25\).

We now show that class B cannot supply three disjoint products
of whole isomorphism types, each of order at least \(10^4\).
For any such product \(Y\) we have \(d(Y)\ge9\) and
\(P(Y)/|Y|\le1/10\). To see the latter bound, for a single
factor use \(P(S)/s<s^{-1/3}\) outside the projective line
family. For \(S=\PSL_2(u)\) use
\(P(S)/s\le2(u+1)/(u(u-1))\), as in the proof of
Corollary~\ref{cor:simplepowers}. Here \(u\ge9\), and
\(u\ge22\) when \(s\ge10^4\). In both families the ratio
is below \(0.3\) for \(s\ge82\) and below \(0.1\) for
\(s\ge10^4\). Multiply the bounds for products of two or
more factors. Three such normal subproducts now contradict
Theorem~\ref{thm:several} with \(b=3,\ e=2\), since
\(9^3>324\).

Group the types of class B as follows. Each type whose copies
together have order at least \(10^4\) forms a group of its own.
Accumulate the remaining types until their product reaches
\(10^4\), then start again. There are at most two completed
groups. Each has order less than \(2^{25\cdot220}\) and at most
25 factors, since a group formed by accumulation has order
less than \(10^8\) and every factor has order at least 82.
The remainder has order below \(10^4\), hence at most two
factors. Thus class B has at most 52 factors and their product
has order below \(2^{11014}\).

For class C the following consequence of
Theorem~\ref{thm:several} suffices.

\begin{corollary}\label{cor:fourlarge}
If a finite group \(G\) has a normal subgroup \(N\) that is a direct
product of at least four nonabelian simple groups \(S\) with
\(d(S)\ge44\) for each, then \(\EGZ(G)\) holds.
\end{corollary}

\begin{proof}
Divide the factors into two subproducts \(Y_1,Y_2\) with at least
two factors each. For every simple factor here \(s>44^2\)
and \(P(S)/s<1/10\), using the single-factor bounds above with
\(u\ge44\) in the projective case. Each \(Y_i\) therefore has
order above \(10^6\), with \(P(Y_i)/|Y_i|<1/100\).
Also \(4\exp(Y_i)\mid |Y_i|\), by taking the product of the
individual divisibilities \(2\exp(S)\mid s\).
Theorem~\ref{thm:several} with \(b=e=2\) applies, since
\(44^2>289\). Here we use its second alternative, as the two
subproducts need not be normal in \(G\).
\end{proof}

In particular, class C has at most three factors, by applying
Corollary~\ref{cor:fourlarge} to its entire product in \(X\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:explicit}]
We have \(j<320+52+3=375\). With \(T=\log_2|M|\) we obtain
\[
                 T<320\cdot40+11014+3\cdot1238=27528 .
\]
By \cite[Theorem~1]{Kohl}, the outer automorphism group of
\(S_i\) has order less than \(\log_2 |S_i|\). Use the
arithmetic--geometric mean inequality on \(1,\ldots,j\) and
on the numbers \(\log_2 |S_i|\). Since \(X\le\Aut(M)\),
\[
  |X|\le |M|\,j!\prod_i\log_2 |S_i|
         \le 2^T \left(\frac{j+1}{2j}T\right)^j
         < 2^{27528+15\cdot375}<2^{34\,000}.
\]
This proves the bound. Theorem~\ref{thm:finite} follows since there
are only finitely many multiplication tables of bounded order.
\end{proof}

\section{Normal powers of simple groups}\label{sec:powers}

We sharpen the finite reduction by excluding normal powers
of simple groups. We begin with projective line groups over
large fields.

\begin{theorem}\label{thm:linepowers}
Let \(G\) have a normal subgroup isomorphic to \(\PSL_2(q)^v\),
where \(q\ge127\) is a prime power and \(v\ge1\).
Then \(\EGZ(G)\) holds.
\end{theorem}

There is no condition on the quotient or its action on the factors.
We shall first give a variant of Theorem~\ref{thm:subgroup} that
allows longer matches. We then prove a bound for matches in a single
factor, allowing an arbitrary integer weight on each term. These
weights let us use the bound twice on a direct product.

\begin{lemma}\label{lem:lineweights}
Let \(N\trianglelefteq G\), \(m=|N|\ge10^6\), \(r(N)\ge64\),
\(Q=G/N\), \(b=|Q|\) and \(n=mb\).
Assume that for each \(y\in G\), every sequence of
\(\lfloor8n/9\rfloor\) terms has a match for \(y\) of length at
most \(J\). Either of the following suffices for \(\EGZ(G)\).
\begin{enumerate}
\item \(J\le0.1135n\), and either \(b\le6\) or \(2\exp(Q)\mid b\).
\item \(J\le0.072n\) and \(b\le10\).
\end{enumerate}
\end{lemma}

\begin{proof}
Assume that a sequence of length \(2n-1\) avoids product one at
length \(n\). The proof of \eqref{eq:absize} without deletions
gives, for every interval \(V\) on the circle,
\begin{equation}\label{eq:lineweight}
 |\Pi_j(V)|>a \quad\text{if}\quad
 0\le a\le n/9,\quad \min(j,|V|-j)\ge a,\quad |V|\ge 2a+J+2 .
\end{equation}
Indeed the number of unused terms in that proof is at least
\(n-h+1>8n/9\), since \(h\le a\).

We recall the partition in the proof of Theorem~\ref{thm:subgroup}
with a different length for the reserved interval \(U\).
When using the bound \(b\le6\) or \(b\le10\) take \(U\) empty,
\(k=0\) and \(H=\{1\}\). In the other case \(2\exp(Q)\mid b\).
Use blocks of length \(L=\lfloor9b/14\rfloor\) and call a block
bad when no product of \(b/2\) terms projects to \(1\).
There are at most \(3m-2\) other blocks by Theorem~\ref{thm:multiple}
in \(N\). Hence there are more than \(m/9\) bad blocks.
By Proposition~\ref{prop:rankbound}, each offers at least
\(\min(L-b/2+1,\lfloor b/4\rfloor+2)>b/7\) projected products
at this length. Extend to \(3b-1\) terms and use length \(2b\)
as before, so that \(1\) is also offered. Since \(6L\ge3b-1\),
the disjoint family obtained greedily has size at least \(m/54-1\).
Use the shortest span of fourteen successive members on the circle.
Its length \(u=|U|\) satisfies
\[
     14(3b-1)\le u\le13(2n-1)/(m/54-1)+3b<0.002n .
\]
Some multiplication among the fourteen increases the size by less
than \(b/14\). As in \eqref{eq:subexpand}, the resulting product
contains the subgroup \(H\) generated by the set at that step,
since its size is greater than \(b/7\) and each set contains \(1\).
Thus \([Q:H]\le6\), and \(\Pi_k(U)\) projects onto a set
containing \(H\) for \(k=28b\).

Rotate to \(WU\) and use the same selection on \(W\) as in
\eqref{eq:subbalance}. It has length \(n-k\), projects to \(1\)
and differs from the odd positions in
\(e(W)\le |u/2-k|+1+2(b-1)\le u/2+2b\) positions.
Use the partition starting with \(H\), up to the point where
Theorem~\ref{thm:subgroup} estimates the length of the full label.
We need no such estimate here. There are at most \([Q:H]\)
labelled intervals \(I\), with normalized labels \(\beta_I\)
whose sum is at most two. With \(w(V)=|V|-2e(V)\) as before,
\begin{equation}\label{eq:linewtotal}
 \sum_I w(I)\ge 2n-1-u-3b-2e(W)>1.99n .
\end{equation}

For each \(I\) put \(\beta=\beta_I\) and
\(\delta=(J+5)/(2n)\). For \(1\le j\le4\) set
\[
 z_j=\min\left\{\frac19,\,
         \frac{(w(I)/(2jn)-\delta)_+}{\beta}\right\},\qquad
 f(z)=\max\{0,\log_{64}(64z/(1-z))\},\quad f(0)=0 .
\]
If \(z_j>0\), split \(I\) into \(j\) pieces of weights at least
\(w(I)/j-1\), cutting when the successive prefix weights first
reach the prescribed integer levels. This is possible since the
weights change by one at each position. On each piece use
\eqref{eq:lineweight} with \(a=\beta nz_j\) at the rank prescribed
by the selection. Indeed its weight is at least \(2a+J+4\),
and \eqref{eq:subbalance} applies. Since the products have at
most \(\beta b\) images, some fiber has density greater than
\(z_j\) relative to \(N\).

Write \(t_I=\max_{1\le j\le4} j f(z_j)\).
The correction and matrix argument in \eqref{eq:subcost} gives
\(\sum_I t_I\le2\), now using \(64\) in place of \(9\).
In detail, use a maximizing subdivision separately in each interval
of positive contribution. Prescribe the corresponding projected
products, complete the choices to give \(1\) in \(Q\), and hold
this correction fixed. The fibers give subsets of \(N\) up to
translation and conjugation. With three or more positive contributions
from pieces, a sum above two contradicts \eqref{eq:mix} and its
proof. With fewer pieces use \(f(1/9)=1/2\).

In fact \(t=t_I<2\). Equality would require \(z_4=1/9\), and
four densities strictly above \(1/9\) already cover \(N\) by
\eqref{eq:mix}. Choose \(j\in[1,4]\) with
\((j-1)/2\le t<j/2\). Then \(z_j<1/9\) and
\[
 \frac{w(I)}{2n}
 \le j\delta+\frac{\beta j}{1+64^{1-t/j}}
 \le \delta+\frac{\beta}{65}+0.301t .
\]
For the last inequality use \(\beta\le1\) and \(\delta\le0.057\).
The function \(j/(1+64^{1-t/j})\) is convex in the stated range.
At both endpoints, for \(j=1,2,3,4\), one has
\[
 \frac{j}{1+64^{1-t/j}}-\frac1{65}+0.057(j-1)\le0.301t .
\]
At the left endpoints the powers of \(64\) are respectively
\(64,\,16\sqrt2,\,16,\,8\sqrt[4]{8}\), and at the right
endpoints they are all \(8\).
Summing gives an upper bound of
\[
     2/65+0.602+\max(6\cdot0.057,10\cdot0.0361)<0.995
\]
for the sum of the weights divided by \(2n\), since in the
second case \(\delta\le0.0361\). This contradicts \eqref{eq:linewtotal}.
\end{proof}

Let \(S\) be a nonabelian finite simple group of order \(s\),
with \(d=d(S)\). Let \(M\) bound its element orders and suppose
\(D(H)\le \tau\) for every proper subgroup \(H<S\).
Fix \(x\in S\) and assign an integer weight to each term of a
sequence over \(S\). A selection of total weight \(i\) and product
\(w\) gives the permutation
\[
                         v\longmapsto x^i v w^{-1}
\]
of \(S\). We read the sequence from right to left, adjoining the
images under these permutations to the set of states. Starting
at \(1\), this gives exactly the states \(x^i w^{-1}\), since
prepending a selection appends the inverse of its product on the
right. A nonempty selection returning to \(1\) will be called a
weighted match. Its length always counts positions.

\begin{lemma}\label{lem:linegrowth}
Let \(c,K\) be positive integers. Consider a block of \(T=c\tau\) terms with no nonempty ordered
product-one subsequence of length at most \(K\), where
\(K\ge\max(\tau,M,c)\). Put
\[
 \kappa=\frac{cT(K-M+1)}{(c+1)K}.
\]
Suppose \(R>1\) satisfies
\[
     R\ge\frac{3s}{2\kappa d}+\frac32,\qquad
     2R\kappa\le s-1 .
\]
From any set of \(a\) states, allowing all selections of at most
\(K\) positions in this block gives at least
\(a+a(s-a)/(Rs)\) states.
\end{lemma}

\begin{proof}
Write \(B\) for the products of these selections, including \(1\).
We first show that
\[
                         |B|\ge1+T(K-M+1)/K .
\]
After each prefix assign to every group element the least length
of a selection giving it, capped at \(K\), and assign \(K\) to
unreached elements. Write the cycle of \(1\) under right
multiplication by the next term as
\(1=g_0,g_1,\ldots,g_{l-1}\). Before this step the distance of
\(g_{l-1}\) must be \(K\), by the hypothesis. If \(a_i\) denote
the old distances, the decrease in their sum over the group is
at least \(\sum_{i=1}^{l-1}(a_i-a_{i-1}-1)=K-l+1\).
Only elements of \(B\setminus\{1\}\) contribute to the total
decrease, each by at most \(K\). This proves the bound.

Multiplication on the right by \(B\) or \(B^{-1}\) increases
the size of any nonempty subset by at least \(\kappa\), unless
the result is \(S\). Indeed the proof of \eqref{eq:subexpand}
shows that the minimum increase, if defined, is attained by a
subgroup \(H\), for one of these two choices. Each of the \(c\)
successive parts of length \(\tau\) generates \(S\), since
\(K\ge\tau\). Starting with \(H\), allow at most one term
from each part. At each step the union of right cosets of \(H\)
strictly increases unless it is \(S\), since otherwise it is
invariant under all the generators in the part. These products
are allowed as \(K\ge c\). For \(B^{-1}\) reverse the parts and
invert the terms. Thus a proper product at the minimum has at
least \(c+1\) cosets and size at least \(|B|\). Its increase is
at least \(c|B|/(c+1)\ge\kappa\), as claimed.

Let \(A\) be the old set of \(a\) states, \(0<a<s\), and
\(\Delta\) the increase. Every ratio of two choice permutations,
inverse times forward, moves at most \(\Delta\) points of \(A\)
outside \(A\), by comparing the two images. In fact the ratio for products \(w_1,w_2\) has right factor
\(w_2^{-1}w_1\), so these factors run over \(B^{-1}B\). For each \(g\in S\) let
\(i(g)\) be its distance from \(1\) in these steps. Lift a shortest
word to a permutation \(U_g\) of the form \(v\mapsto x^jvg\).
The number of points of \(A\) moved outside \(A\) is half
the size of the symmetric difference with its image. The triangle
inequality therefore bounds this number by \(i(g)\Delta\).

Use the induced unitary operators on complex functions, with
counting measure, and \(f=(1_A-a/s)/\sqrt{a(s-a)/s}\). Then
\begin{equation}\label{eq:lineschur}
  \langle f,U_g f\rangle\ge1-\frac{i(g)\Delta s}{a(s-a)},
       \qquad \sum_{g\in S}|\langle f,U_g f\rangle|^2\le s/d .
\end{equation}
For the second inequality decompose the mean-zero space into
eigenspaces of translation on the left by \(x\), then decompose
each orthogonally under the commuting right action. On an irreducible
summand the coefficient of a component \(v\) of \(f\) is a right
translation coefficient times a phase which can depend on \(g\).
Schur orthogonality bounds the norm of this list of coefficients
by \(\sqrt{s/d}\,\|v\|^2\). The triangle inequality gives the result.

The ball of radius \(i\) has at least \(\min(s,1+2i\kappa)\)
elements, by the successive multiplications with \(B^{-1}\) and
\(B\). If \(\Delta<a(s-a)/(Rs)\), the sum in
\eqref{eq:lineschur} is at least
\[
   1+2\kappa\sum_{i=1}^{\lfloor R\rfloor}(1-i/R)^2
   \ \ge\ 1+2\kappa(R/3-1/2)>s/d .
\]
The bound for the sum of squares uses summation by parts with the ball bounds
and decreasing weights. The next inequality follows by the trapezoidal
rule for the convex function \((1-t/R)_+^2\) on the nonnegative
axis. This contradiction proves the lemma.
\end{proof}

\begin{proposition}\label{prop:lineweighted}
Let \(S=\PSL_2(q)\), \(q\ge127\), \(s=|S|\).
For every \(x\in S\) and arbitrary integer weights, a nonempty
weighted match of length at most \(\beta s\) is guaranteed from
\(\lfloor\alpha s\rfloor\) terms, with
\[
 (\alpha,\beta)=
 \begin{cases}
 (16/27,0.1135)&\text{if \(q\) is prime},\\
 (4/9,0.072)&\text{otherwise}.
 \end{cases}
\]
\end{proposition}

\begin{proof}
Put \(h=\gcd(2,q-1)\), \(d_0=(q-1)/h\), so \(s=d_0 q(q+1)\).
We have \(d(S)\ge d_0\). Indeed a nontrivial irreducible restricts
nontrivially to the translation subgroup by simplicity, and the
square multipliers act freely on its nontrivial characters.
Also \(r(S)\ge64\). Only \(q=127\) needs explanation, and there
\(-1\) is a nonsquare, so a real representation must contain
both orbits of nontrivial characters in its complexification.
By considering a repeated eigenline or two eigenlines over the
field or its quadratic extension, element orders divide the
characteristic or one of \((q\pm1)/h\).

We use the following bounds \(M,\tau\) in Lemma~\ref{lem:linegrowth}.
\[
\begin{array}{c|cc}
 &M&\tau\\ \hline
 q\text{ prime}&q&3(q-1)/2\\
 q\text{ even}&q+1&2(q+1)\\
 q\text{ odd and composite}&(q+1)/2&2(q+1)
\end{array}
\]
To verify \(\tau\), first consider the affine group over
\(\mathbb F_u\) with \(a\) multipliers. We claim its ordered
Davenport constant is at most \(u+a-1\). Write the maps as
\(v\mapsto(v+b)/z\). The monomials \(b^i z^j\) for \(0\le i<u\),
\(0\le j<a\), are a basis of functions to the field. Right
composition by \(v\mapsto rv+t\) substitutes
\(((b+t)/r,z/r)\). Thus on total degree \(k\) the diagonal
scalar is \(r^{-k}\). For terms indexed from \(0\) to \(u+a-2\),
let \(R_k\) be these right translation operators on functions.
The product in increasing order of \(I-r_k^kR_k\) vanishes,
since it lowers the successive degree bounds starting on the
right. Apply it to the indicator of the identity and evaluate at
the identity. The empty selection contributes one, so a nonempty
ordered product-one subsequence exists.

By Dickson's list \cite[Theorems~2.1 and 2.2]{Giudici}, for a
point stabilizer we can now use \(q+d_0-1\). For the dihedral and
exceptional groups use their orders, at most \(2(q+1)/h\) and
\(60\), respectively. A subfield subgroup embeds in
\(\mathrm{PGL}_2(u)\) with \(u^2\le q\). From \(u+1\) terms we
can select a nonempty consecutive product in its affine subgroup
by comparing the left cosets containing the prefix products. Use \(2u-2\) such blocks and the
affine bound, for a total of \(2(u^2-1)\) terms. This proves
the table.

Take the following parameters. In both rows \(c=10\), \(T=c\tau\),
\(E=\lceil\epsilon s\rceil\) and \(t=\lceil\gamma q\rceil\).
\[
\begin{array}{c|cccc}
 &K&R&\epsilon&\gamma\\ \hline
 q\text{ prime}&\lceil7q/2\rceil&
  0.154q(q+1)/(q-1)+1.5 &0.0185&1.37\\
 q\text{ composite}&3q&0.12375q+1.5&0.014&1.2
\end{array}
\]
Indeed \((K-M+1)/K\) is at least \(5/7\) and \(2/3\),
respectively. Substitution of \(s/d_0=q(q+1)\) gives the lower
bound on \(R\) required in Lemma~\ref{lem:linegrowth}.
Also \(2R\kappa\le 2RT<s-1\), since \(R<q/5\),
\(T\le20(q+1)\) and \(d_0\ge63\).

Reserve \(E\) individual terms at each end and use \(M-1+t\)
blocks of length \(T\) between them. If \(M\) blocks each have
a nonempty product-one selection of length at most \(K\), take
one in each. Equal prefix sums of their weights modulo \(\ord(x)\)
give a weighted match using at most \(MK\) terms.
Otherwise retain \(t\) blocks satisfying Lemma~\ref{lem:linegrowth}.

Suppose there is no match within the stated length bound. Starting
at the right, each optional individual term adds at least one
state, since the new image misses \(1\) and the old set contains
\(1\). Hence after the first \(E\) terms the density exceeds
\(\epsilon\). A retained block takes density \(z\) to at least
\(z+z(1-z)/R\), so until full coverage the ratio \(z/(1-z)\)
increases by a factor at least \(1+1/R\). We have
\[
 t\log(1+1/R)\ge \frac{t}{R+1/2}
            > 2\log((1-\epsilon)/\epsilon).
\]
Here the first inequality follows by integration or convexity of
\(1/u\). The middle expression is above \(7.95\) for primes
and \(8.6\) otherwise, by using \(q\ge127\) and \(q\ge128\)
respectively. For instance, for each of these bounds \(L\),
\(\sum_{i=0}^{35}L^i/i!>((1-\epsilon)/\epsilon)^2\).
The density therefore exceeds \(1-\epsilon\), and the last
\(E\) terms force a match.

It remains to verify the two length bounds used above, namely
\[
 2E+T(M-1+t)\le\alpha s,\qquad
 \max\{MK,2E+tK\}\le\beta s .
\]
In both cases \(s>10^6\), \(MK/s<0.057\). For primes the two
remaining ratios are bounded by
\[
 0.037002+\frac{71.1}{q+1},\qquad
 0.037002+\frac{2(1.37q+1)(3.5q+1)}{q(q^2-1)} .
\]
They decrease and at \(127\) are below \(16/27\) and \(0.1135\).
For composite \(q\) the corresponding bounds are
\[
 0.028002+\frac{20h(M+1.2q)}{q(q-1)},\qquad
 0.028002+\frac{3h(1.2q+1)}{q^2-1}.
\]
Use \(q\ge128\) for even fields and \(q\ge169\) for odd
composite prime powers. Both bounds decrease in the respective
ranges and satisfy the required inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linepowers}]
Write \(S=\PSL_2(q)\), \(s=|S|\), \(N=S^v\trianglelefteq G\)
and \(C=C_G(N)\). For \(v\ge4\) use
Corollary~\ref{cor:fourlarge}. Suppose \(1\le v\le3\).
Since \(N\) is centerless it embeds in \(A=G/C\), which acts by
conjugation on \(N\). The action permutes the simple direct
factors, and
\[
   A/N\ \le\ \operatorname{Out}(S)^v\rtimes \mathfrak S_v .
\]
Here \(\operatorname{Out}(S)\simeq C_h\times C_f\) for \(q=p^f\),
\(p\) prime and \(h=\gcd(2,q-1)\), by \cite[Section~2]{Giudici}.
In particular \(A/N\) is solvable. Write \(o=[A:N]\).

We first show that every sequence over \(A\) of
\(\lfloor8|A|/9\rfloor\) terms gives a match for each \(y\in A\)
of length at most \(\eta |A|\), where \(\eta=0.1135\) for
prime \(q\) and \(\eta=0.072\) otherwise.
For the constants of Proposition~\ref{prop:lineweighted}, a
weighted match in \(N\) needs at most \(\lfloor\alpha^v s^v\rfloor\)
terms and has length at most \(\beta^v s^v\). Indeed use
\(\lfloor\alpha s\rfloor\) terms per block to match the first
coordinate. Record the other coordinates of the product with
weight the sum of the chosen weights. Repeat on the remaining
coordinates. The first coordinate stays correct since powers of
the same element multiply by adding exponents.

In each successive block of \(2o-1\) terms in \(A\) choose \(o\)
with product in \(N\) by Theorem~\ref{thm:solvable}. Use these
products with weight one and target \(y^o\in N\).
This fits since
\[
                       (2-1/o)\alpha^v\le8/9 .
\]
Indeed for composite \(q\) use \(\alpha=4/9\), for \(v\ge2\)
use \(2(16/27)^2<8/9\), and otherwise \(o\le2\).
Expanding the selected products proves the assertion.

It follows that the same relative input and length bounds hold
in \(G\). For a fixed target \(y\in G\) take \(|C|\) successive
blocks of \(\lfloor8|A|/9\rfloor\) terms. From each choose a match
modulo \(C\), writing its product and length as \(w_i,l_i\).
Two of the \(|C|+1\) prefixes
\[
                    w_1\cdots w_j y^{-(l_1+\cdots+l_j)}
\]
agree in \(C\), including the empty prefix among the candidates.
Cancellation gives a match from the intervening blocks.

If \(C\) is nonsolvable, it embeds in \(G/N\) since \(C\cap N=1\).
Thus \(2\exp(G/N)\mid [G:N]\), as in
Corollary~\ref{cor:noncyclic}. Lemma~\ref{lem:lineweights} applies
to \(G\), since \(r(N)=r(S)\ge64\) by restriction and projection.

Suppose finally that \(C\) is solvable. By Theorem~\ref{thm:solvable}
it suffices to prove \(\EGZ(A)\). For \(v\ge2\) apply
Theorem~\ref{thm:several} with \(e=1\) and the two factors
\(S,S^{v-1}\), using its second alternative. Indeed \(s>10^6\),
\(2\exp(S)\mid s\), \(d(S)\ge63\) and
\(P(S)/s\le(q+1)^2/s<1/20\). The ratio for a power is at most
the product of the individual ratios. The quotient \(A/N\)
satisfies \(\EGZ(A/N)\) by solvability.
For \(v=1\), if \(q\) is prime or \(o\le10\), apply
Lemma~\ref{lem:lineweights} to \(A\), using \(o\le2\) in the
prime case. Otherwise \(hf>10\), so \(q\ge 3^6\) for odd \(q\)
and \(q\ge2^{11}\) for even \(q\). Then \(d(S)\ge193\)
and Corollary~\ref{cor:simplepowers} applies to \(A\).
This proves the theorem.
\end{proof}

We next give a criterion in terms of the least dimension of a
nontrivial real representation of a simple factor.

\begin{theorem}\label{thm:normalraw}
Let \(S\) be a nonabelian finite simple group with \(r(S)\ge40\).
If \(G\) has a normal subgroup isomorphic to \(S^v\) for some
\(v\ge1\), then \(\EGZ(G)\) holds.
In particular this holds for \(S=\PSL_2(t)\) for every prime
power \(t\ge81\), and also for \(t=43,47,59,64,67,71,79\).
\end{theorem}

The proof works at the lengths of the original intervals in \(G\).
We use a selection in the quotient twice, first to obtain a short
interval on which many projected products are available, then to
specify the lengths in the other intervals. We give a second
application to two normal subgroups in Theorem~\ref{thm:rawpair}.

Write \(N\trianglelefteq G\), \(m=|N|\), \(Q=G/N\), \(q=|Q|\),
\(n=mq\), and let \(\rho:G\to Q\) be the projection.
Suppose a sequence of length \(2n-1\) avoids the required product.
On the circle reserve \(b=1\) or \(2\) disjoint intervals of
total length \(u\), with fixed selection lengths on them.
We allow one empty interval to specify a cut.
The remaining \(b\) gaps form a sequence \(W\) when read from
just after the first reserved interval, omitting the other one
if present. We use the following data.
\begin{enumerate}
\item On the first reserved interval the available projected
products include \(cH\), where \(H\le Q\) has index at most \(B\).
On the other one, if present, the product \(1\) is available in \(Q\).
\item A selection \(F\) on \(W\) has projected product \(c^{-1}\)
and brings the total selected length to \(n\). Write \(e(V)\)
for its number of discrepancies with the odd positions of \(W\)
on \(V\), and \(j(V)\) for its selected length there.
\end{enumerate}
We will use \(D=40,42\) or \(48\). Assume either \(r(N)\ge D\),
or the following special conditions. There are two reserved
intervals and \(N=Y_1\times Y_2\) with both factors normal in
\(G\). For each prescribed image in the first condition above,
the products on interval \(i\) over that image map onto the
entire corresponding coset of \(N/Y_i\) in \(G/Y_i\).
Every irreducible real representation of \(N\) nontrivial on
both factors has dimension at least \(D\).

Apply Lemma~\ref{lem:partition} from right to left, starting with
\(A=cH\), stopping at the end of each gap and carrying \(A\)
unchanged across the intervening reserved interval. Indeed we
can fix its image to be \(1\). As in the proof of
Theorem~\ref{thm:subgroup}, \(A\) stays right \(H\)-invariant
and at every growth step its size increases by at least \(|H|\)
and by at least the label \(h\). At most \(b\) terminal labels
are used. We obtain labelled intervals \(I\) and correction
intervals \(T\), with
\begin{equation}\label{eq:rawlabels}
 \#\{I\}\le B+b-1,\qquad
 \sum_I\beta_I\le b+1-1/B,\qquad
 \sum_T |T|\le3q+2\sum_T e(T),
 \qquad \beta_I=h_I/q .
\end{equation}
For every interval \(V\) in \(I\), \(\Pi_{j(V)}(V)\) has at most
\(h_I\) images. Any choices of the prescribed lengths in the
\(I\)'s can be completed to product one in \(Q\) using the
\(T\)'s and the reserved images above.

For \(1\le j\le7\), let \(p_j(I)\) be the greatest \(p\) for which
there are \(j\) disjoint nonempty intervals \(V\) in \(I\), each
with \(|\Pi_{j(V)}(V)|\ge p\), putting \(p_j(I)=0\) if necessary.
Set \(f(0)=0\), \(f(z)=\max\{0,\log_D(Dz/(1-z))\}\)
for \(0<z\le1/2\), and put
\[
 z_j(I)=\min\{1/2,p_j(I)/(\beta_I n)\},\qquad
 t_I=\max_{1\le j\le7} j f(z_j(I)).
\]
Then
\begin{equation}\label{eq:rawcost}
                            \sum_I t_I\le2 .
\end{equation}
Indeed use maximizing families for all positive contributions.
Each chosen interval gives a fiber of density at least \(z_j(I)\)
relative to \(N\). Fix the remaining choices on the labelled
intervals and correct the projected product. This correction
works for every choice within the fibers. Moving representatives
and fixed terms to the right conjugates the variable sets and
leaves a final fixed multiplier in \(N\).
In the two-factor case the two reserved sets still project onto
the respective quotients since the \(Y_i\) are normal in \(G\).
If the sum exceeds two, at least three contributing fibers occur,
since \(f\le1\). For their densities \(x_i\) and number \(a\),
\(\prod_i(1/x_i-1)<D^{a-2}\).
The proof of \eqref{eq:mix} now gives all products in \(N\).
In the two-factor case use Section~\ref{sec:reduction} with the two
uniform choices of representatives there. The absolute trace on
the remaining nonconstant space is bounded by
\((D^{2-a}\prod_i(1/x_i-1))^{1/2}<1\), by using two
Hilbert--Schmidt norms and the other operator norms. This proves
\eqref{eq:rawcost}.

For each \(I\) take \(j=\max\{1,\lceil13t_I/4\rceil\}\le7\)
and \(a_I=p_j(I)\). Since \(t_I/j<1\), the cap \(1/2\)
is inactive for this \(j\), and
\begin{equation}\label{eq:rawchord}
 \frac{j a_I}{\beta_I n}\le\frac{j}{1+D^{1-t_I/j}}
 \le\frac1{1+D}+\gamma_D t_I,\qquad
 \begin{array}{c|ccc}
 D&40&42&48\\ \hline
 \gamma_D&0.2221&0.2152&0.1975
 \end{array}
\end{equation}
For the last inequality use convexity in \(t_I\) between
\(4(j-1)/13\) and \(\min(4j/13,2)\).
The endpoint checks for \(1\le j\le7\) use only integer powers.
For \(1-t_I/j=a/d\), put \(x=1/(1+D)+\gamma_D t_I\)
and check \((j-x)^d\le D^a x^d\).

Mark at most \(j-1\) positions in \(I\) meeting all subintervals
with more than \(a_I\) products at their prescribed length,
by choosing earliest right endpoints. By \eqref{eq:rawcost}
there are at most six marks in all, since \(j-1<13t_I/4\)
for \(t_I>0\). For each remaining piece \(V\) put
\(a_V=a_I\), \(w_V=|V|-2e(V)\). Thus
\begin{align}
 \#\{V\}&\le l=B+b+5,\qquad
 \sum_V w_V\ge 2n-u-3q-2e(W)-7,\label{eq:raww}\\
 \sum_V a_V&\le n\left(\frac{b+1-1/B}{D+1}+2\gamma_D\right).
 \label{eq:rawa}
\end{align}
Here the last inequality follows by summing \eqref{eq:rawchord}
with weights \(\beta_I\le1\).

Let \(K\) be any nontrivial quotient of \(N\), of order \(s\),
with largest and second largest distinct element orders \(M,R\).
Write \(v_0=n/s\). We claim that the following two inequalities
contradict avoidance:
\begin{align}
 &l(M^2+2M)\le s,\label{eq:rawspan}\\
 &\frac{u+3q+2e(W)+7}{n}+
 \frac{lM+MR}{s}<
 1-4\gamma_D-\frac{2(b+1-1/B)}{D+1} .\label{eq:rawbudget}
\end{align}
Indeed if \(w_V\ge2a_V+1\), then both the prescribed length
and its complement are at least \(a_V\). Apply Lemma~\ref{lem:local}
in \(V\), using \(|\Pi_{j(V)}(V)|\le a_V\).
As in \eqref{eq:offers}, there is an integer interval of width
at least \(w_V-2a_V+2\) starting between zero and \(a_V\)
on which every multiple of the order of some \(z\in G\)
gives product one. If \(d_V\) is the order of the image of
\(z^q\in N\) in \(K\), then \(\ord(z)\mid v_0 d_V\mid n\).
This uses only the homomorphism on \(N\).

Keep the positive multiples of \(v_0d_V\) in this interval,
and always allow zero. For shorter pieces use zero alone
and put \(d_V=M\). By \eqref{eq:raww}--\eqref{eq:rawbudget}
we have \(\sum_V(w_V-2a_V)>n\). Hence some piece, numbered zero,
has \(w_0-2a_0>n/l\ge v_0(M^2+2M)\).
Its positive offers run from \(L\) to \(H'\) with step \(v_0d_0\)
and \(H'-L\ge v_0 M^2\).

On the other pieces maximize the sum \(T\) of offers \(c_i\)
subject to \(v_0 d_0\mid T\). As in \eqref{eq:thirtyinc},
the numbers \(f_i\) of strictly larger offers satisfy
\(\sum f_i\le d_0-1\), and \(f_i=0\) if \(d_i=d_0\).
For each such piece
\[
        c_i\ge w_i-2a_i-(1+f_i)v_0d_i .
\]
For positive \(c_i\) round down the upper endpoint. For
\(c_i=0\) use the width bound, since the interval then has
only \(f_i\) positive multiples. The same inequality with
\(f_0=0\) holds for \(H'\). Since
\(\sum f_i d_i\le MR\), by distinguishing \(d_0=M\) from
\(d_0\le R\), the budget gives \(H'+T\ge n\).

If \(L+T>n\), at least \(d_0\) downward steps to positive
minima are available on the other pieces. Otherwise
\[
         L+T\le\sum_V a_V+v_0(lM+M^2)<n
\]
by \eqref{eq:rawa}, \eqref{eq:rawbudget} and
\(M^2/s\le1/l\le1/7\). Among any \(d_0\) steps a nonempty
collection has sum divisible by \(v_0 d_0\), by prefix sums
modulo \(d_0\) after division by \(v_0\). This decrease costs
at most \(v_0M^2\le H'-L\), preserving \(H'+T\ge n\).
Continue until \(L+T\le n\), when the first progression gives
\(n-T\). Each piece gives product one separately, so concatenating
in order proves the claim.

Take \(b=1\), \(m\ge39732\). There are always data with
\(B=q\) and \(u+3q+2e(W)+7\le14q\), by taking the empty
interval and using \eqref{eq:balance}. If \(Q\) is nonsolvable,
we can instead take
\begin{equation}\label{eq:rawshort}
          B=7,\qquad u+3q+2e(W)+7\le300q .
\end{equation}
Here \(q\ge60\) and \(2\exp(Q)\mid q\) by the proof of
Corollary~\ref{cor:noncyclic}.

Begin with a selection of length \(n\) and projected product
one as in \eqref{eq:balance}, with at most \(2(q-1)\)
discrepancies. Take whole blocks of length \(L=\lfloor5q/8\rfloor\).
Call a block bad if no \(q/2\) terms in it have projected product
one. There are at most \(3m-2\) other blocks, since
Theorem~\ref{thm:multiple} in \(N\) would otherwise give \(2m\)
of their products with product one. Hence there are more than
\(m/5\) bad blocks. By Proposition~\ref{prop:rankbound},
the number of projected products at length \(q/2\) in each
bad block is at least
\[
             \min(L-q/2+1,\lfloor q/4\rfloor+2)>q/8 .
\]

Adjoin the next block to each bad block, losing at most one
start at the end. Discard pairs with more than \(L-q/2\)
discrepancies. At most 40 pairs are discarded, since each
position occurs at most twice and \(L-q/2\ge q/10\).
In a remaining pair the original selected length is between
\(q/2\) and \(2L-q/2\). Thus there are more than \(q/8\)
images at this very length, by taking the extra terms in the
second block. Greedy disjoint selection gives at least
\(m/10-21\) pairs. Group these in successive lists of fourteen,
omitting a last incomplete list. The shortest span \(U\) has
length \(u\le2n/(m/140-2.5)<285q\).

On each of the fourteen pairs vary the selection at its original
length, fixing the original choices in between. Translate each
set of images by the inverse of the original image and move all
fixed factors to the left. The images then include \(cD_1\cdots D_{14}\)
where \(c\) is the original image on \(U\) and each \(D_i\)
contains one and has size greater than \(q/8\). If the twelve increases from the second through the thirteenth set
are all at least \(q/16\), the
first thirteen sets give more than \(7q/8\) products.
Multiplication by the last set then gives all of \(Q\) by
intersection. Otherwise \eqref{eq:subexpand} gives the subgroup
generated by a set at a small increase, as in the proof of
Theorem~\ref{thm:subgroup}. In either event the product contains
a subgroup \(H\) of index at most seven.

Rotate to \(WU\). The original length \(k\) on \(U\) satisfies
\(|k-u/2|\le2(q-1)+1/2\). On \(W\) there is a selection
of length \(n-k\) and image \(c^{-1}\), by the original choice.
Adjust the odd positions of \(W\) to this length and minimize
the number of exchanges from the adjusted set among selections
with that image. The pairing argument of \eqref{eq:balance}
gives at most \(q-1\) exchanges. Thus \(e(W)\le4q\), proving
\eqref{eq:rawshort}.

\begin{proof}[Proof of Theorem~\ref{thm:normalraw}]
Write \(N=S^v\), \(s_0=|S|\), \(m=s_0^v\), and let \(M_0,R_0\)
be the largest two distinct element orders of \(S\).
We have \(r(N)=r(S)\) by restriction and projection.
We record the small orders needed below. Outside the line family
we have \(s_0\ge10^6\) with the possible exception of \(J_1\),
where \(s_0=175560\) and \(r(S)\ge42\).
Indeed the nonabelian simple groups of order below \(10^6\)
outside the line family and \(J_1\) are as follows, with upper
bounds for the real degree in the same order:
\[
\begin{array}{c|c}
 A_7,A_8,A_9&6,7,8\\
 M_{11},M_{12},M_{22},J_2&10,11,21,14\\
 \PSL_3(3),\PSL_3(4),\PSL_3(5)&12,20,30\\
 \mathrm{PSU}_3(3),\mathrm{PSU}_3(4),\mathrm{PSU}_3(5)&14,24,21\\
 \mathrm{PSU}_4(2),\mathrm{Sp}_4(4),\mathrm{Sz}(8)&15,18,28
\end{array}
\]
Use the order table in \cite[p.~239]{Atlas} and
\cite[Table~2]{HMcor} in characteristic zero. An indicator
\(+1\) gives a real form, and restriction of scalars always gives
twice the complex degree. For \(J_1\) even the smallest nontrivial
complex degree exceeds 41. For \(\PSL_2(t)\) the degrees in
\cite[Table~2]{HM} give \(r(S)=t-1\) for even \(t\) or
\(t\equiv3\pmod4\), and \((t+1)/2\) for \(t\equiv1\pmod4\),
in the range \(t\ge11\). The smaller fields are excluded by
the action on the line. Hence \(t\ge43,\ s_0\ge39732\), and
\(r(S)\ge42\) except possibly at \(t=81\).

If \(G/N\) is nonsolvable, use \eqref{eq:rawshort} with
\(K=S\), a quotient of \(N\) by any coordinate projection.
If \(G/N\) is solvable and \(v\ge4\), split \(N\) into two
powers with at least two factors each. Use the second alternative
of Theorem~\ref{thm:several} with \(e=1\). Indeed
\(d(S)\ge r(S)/2\ge20\), and each power has order above
\(10^6\), exponent dividing half its order, and ratio of \(P\)
to order at most \((M_0^2/s_0)^2<1/20\) by the bounds below.

For solvable \(G/N\) and \(v\le3\), the centralizer \(C_G(N)\)
embeds in \(G/N\) since \(N\) is centerless. By
Theorem~\ref{thm:solvable} we may divide by it. The resulting
group embeds by conjugation in \(\Aut(N)\) and still contains
\(N\). In this group take the empty reserved interval with
\(K=N\) and
\[
       B=q\le v!\,|\operatorname{Out}(S)|^v
       \le v!(\log_2 s_0)^v
\]
by the permutation of factors and \cite[Theorem~1]{Kohl}.
For line groups with \(v\ge3\) we may already apply
Theorem~\ref{thm:unrestricted}.

We check \eqref{eq:rawspan} and \eqref{eq:rawbudget} for these
choices with \(b=1\). For \(D=40\) the right side of \eqref{eq:rawbudget}
exceeds \(0.014\). For \(D=42\) it exceeds \(0.046\), and
\(0.052\) when \(B=7\).
Outside the line family use \(M_0<s_0^{1/3}\)
by \cite[Lemma~4.1(1)]{Bors}. In the nonsolvable case the
two left sides, dividing \eqref{eq:rawspan} by \(s\), are at most
\[
  13(s_0^{-1/3}+2s_0^{-2/3}),\qquad
  300/s_0+13s_0^{-2/3}+s_0^{-1/3}.
\]
In the solvable case \(M\le M_0^v\). With
\(l_0=6+v!(\log_2 s_0)^v\) the corresponding bounds are
\[
   l_0(s_0^{-v/3}+2s_0^{-2v/3}),\qquad
   14/s_0^v+l_0 s_0^{-2v/3}+s_0^{-v/3}.
\]
All decrease with \(s_0\ge10^5\). The first bounds are below
\(0.52\) there, and the second are below \(0.033\) at \(10^5\)
and \(0.013\) at \(10^6\). Use \(D=42\) for \(J_1\).

For line groups use the eigenvalue bounds of
Section~\ref{sec:lengths}. Put \(a=2t/(t^2-1)\) and
\(d=2/(t^2-1)\), so \(M_0^2/s_0\le a,\ M_0/s_0\le d\).
For odd \(t\) we may use \(R_0\le(t+1)/2\), and for even
\(t\) we have \(M_0\le t+1\). Thus \(M_0 R_0/s_0\le
(t+1)/(t^2-1)\) in either case.
In the solvable case \(l\le L_v=6+v!(2\log_2 t)^v\) by
\cite[Section~2]{Giudici}, using the outer order at most
twice the field degree. For \(K=S\) the two left sides are at most
\[
 \begin{array}{c|cc}
  &\text{span ratio}&\text{length loss}\\ \hline
  \text{nonsolvable quotient}&13(a+2d)&300d/t+13d+1/(t-1)\\
  \text{solvable quotient}&L_1(a+2d)&14d/t+L_1d+1/(t-1).
 \end{array}
\]
At \(t=43\) the first column is below \(0.83\), and the
second is below \(0.046\) in both rows. For \(K=S^2\) the
bounds \(L_2(a^2+2d^2)\) and \(14(d/t)^2+L_2d^2+a^2\)
are below \(0.54\) and \(0.003\), respectively. All decrease
with \(t\). At \(t=81\) we can use \(M_0=41\) since the
characteristic is three, giving in both single-factor rows a
loss at most \((300+19\cdot41+41^2)/265680<0.011\).
This proves the theorem.
\end{proof}

\begin{theorem}\label{thm:rawpair}
Suppose \(Y_1,Y_2\) are normal in \(G\), with trivial intersection,
and each is a nonempty product of nonabelian simple groups.
Suppose \(d(Y_1)d(Y_2)\ge48\). Then \(\EGZ(G)\) holds if
either of the following pairs of conditions holds for both \(i\):
\[
 \begin{array}{c|cc}
 & |Y_i|\text{ at least}& r(Y_i)\text{ at least}\\ \hline
  \mathrm{(i)}&6000&7\\
  \mathrm{(ii)}&10000&6
 \end{array}
\]
The degree product hypothesis may be replaced by the condition
that every irreducible real representation of \(Y_1\times Y_2\)
nontrivial on both factors has degree at least 48.
\end{theorem}

\begin{proof}
Use \(N=Y_1\times Y_2\), \(b=2\), \(D=48\), \(B=7\).
The degree product suffices by complexification and the tensor
product rule. Set \(h=8,7\) in cases (i), (ii), respectively.
For each \(i\) put \(y=|Y_i|\), \(z=|N/Y_i|\).
Use the bad blocks of Case 1 in Section~\ref{sec:reduction}
with length \(L=zq/2+\lfloor zq/h\rfloor\).
There are more than \(y(h-6)/(h+2)\) bad blocks.
Each supplies at length \(zq/2\) more than \(zq/h\) images
in \(G/Y_i\), including a member of \(N/Y_i\) since
\(L\ge zq/2+q-1\).

Group these blocks in successive lists of \(2h-2\), ignoring
a last incomplete list. Each family has at least 85 disjoint
spans. Choose a shortest span over both families and then a shortest disjoint span
in the other family. At most two spans in that family meet
the first choice, by minimality of its length. The two reserved
intervals therefore have combined length
\(u\le(2/85+2/83)n<0.05n\).

In each space between consecutive bad blocks in a chosen list,
of length \(p\), fix a selection with image one in \(Q\) and
length a multiple of \(q\) within \(2q\) of \(p/2\).
For \(p<4q\) use zero, and otherwise use
\(q\lfloor p/(2q)\rfloor\) by Theorem~\ref{thm:multiple}.
These intervening products map into \(N/Y_i\). As in
Section~\ref{sec:reduction}, move them and the chosen representatives
in \(N/Y_i\) to the right, conjugating intervening sets.
The resulting \(2h-2\) sets contain one and have size greater
than \(zq/h\). They give a subgroup of index less than \(h\).
Indeed if each increase after the first set up to the penultimate
one is at least \(zq/(2h)\), the penultimate product has size
greater than \(zq(1-1/h)\), and the last multiplication gives the
whole group. Otherwise apply \eqref{eq:subexpand} at a smaller
increase. The subgroup contains \(N/Y_i\) since the action on its
cosets restricted to \(N/Y_i\) has degree at most \(h-1\) and
\(r(N/Y_i)\ge h-1\). Restoring the right factor preserves this
subgroup. Hence the sets on the two reserved intervals have the
required projections, with \(c=1\) and \(H\) the image in \(Q\)
of the first subgroup.

The combined selected length \(k\) is a multiple of \(q\) and
\[
           |k-u/2|\le 2\cdot14\cdot n/(4\cdot6000)+52q
                         <0.002n .
\]
Indeed each bad block costs at most \(zq/4\) in this discrepancy.
On \(W\) take \(n-k\) terms with product one in \(Q\), by
Theorem~\ref{thm:multiple}, since \(k\le u<0.05n\).
As before we may take \(e(W)\le |k-u/2|+1+2(q-1)<0.0021n\).

Take \(K=N\). Write \(M(X)\) for maximum element order.
For \(X=Y_i\),
\[
         M(X)^2/|X|<1/6,\qquad M(X)/|X|<1/160 .
\]
For simple \(X\) use \eqref{eq:orders} and \(|X|>18^3\).
For a product with at least two factors multiply the ratios.
Each factor \(S\) has order at least 168, since \(A_5\) has
real degree three. Outside the line family use
\(M(S)<|S|^{1/3}\), and for \(\PSL_2(t)\), \(t\ge7\),
use \(M(S)\le t\) for odd \(t\), \(M(S)\le t+1\) for even \(t\).
The respective ratios are then at most \(7/24\) and \(1/24\)
for each factor.
Consequently \(M^2/m<1/36,\ M/m<1/160^2\). With \(l=14\)
these imply \eqref{eq:rawspan}. The left side of
\eqref{eq:rawbudget} is less than
\[
   0.05+10/m+0.0042+14/160^2+1/36<0.083 ,
\]
whereas the right side exceeds \(0.093\). This proves the result.
\end{proof}

We apply these estimates to reduce the upper bounds on the
order and the number of simple factors.

\begin{theorem}\label{thm:smaller}
If a finite group \(G\) fails Olson's conjecture, then
\(X=G/\rad(G)\) has order less than \(2^{375}\).
Its socle has at most 25 nonabelian simple factors, counted
with multiplicity.
\end{theorem}

Theorem~\ref{thm:normalraw} gives a short list of simple groups.
To bound multiplicities we use a Sylow subgroup and keep track
of the lengths of successive returns to it. We include the
numerical details so that the counting step can be checked
independently.

\begin{lemma}\label{lem:short31}
Let \(Y\) have order \(m\), with \(8M\mid m\) and \(\exp(Y)\mid M\).
Let \(P\le Y\) be a \(p\)-group of order \(U\), such that the
\(D\)-th power of the augmentation ideal of \(\mathbb F_p[P]\)
vanishes. Suppose
\[
        U^2\le m,\qquad U\ge4096 MD^2,\qquad V=2MD\le2^{90}.
\]
Then \(3\Eo_{m/8}(Y)<m\).
\end{lemma}

\begin{proof}
Set \(d=m/8,\ I=m/U,\ B=2ID,\ K=160V\).
Every \(B\) terms give a nonempty product-one subsequence
of length at most \(V\). Indeed each of \(D\) successive blocks
of \(2I\) terms has a nonempty subsequence of length at most
\(2M\) with product in \(P\), by the proof of
Lemma~\ref{lem:cosetshort}. Use the augmentation hypothesis
as in \eqref{eq:pbound}.

\smallskip
\noindent\emph{Avoiding a length modulus.}
For each prime power \(r\nmid d\), every \(4B\) terms give
a product-one subsequence of length at most \(2V\) whose
length is nonzero modulo \(r\). For a power of \(p\) this follows
from the preceding paragraph since \(r\ge U/4>2V\).

Suppose \(p\nmid r\). First, any \(4I\) terms give a subsequence
of length at most \(R=2M\) with product in \(P\) and length
nonzero modulo \(r\). For each right coset \(x\) record the
shortest lengths reaching it in each residue class, capped at
\(R\), including the empty selection and recording \(R\) for
unattained classes. Let \(\psi(x)\) be the sum of the two
smallest entries from distinct classes, and \(f(x,a)\) the
least entry outside class \(a\). Under an update, denoted by
primes,
\[
              \psi(x)-\psi'(x)\ge f(x,a)-f'(x,a)\ge0.
\]
Indeed \(\psi(x)-f(x,a)\) is the lesser of the entry at \(a\)
and the second smallest entry outside \(a\), using \(R\) if
there is no second entry. Both are nonincreasing.

At the next term \(g\) write \(x_i=Pg^i\) and let \(b\) be
the cycle length at \(P\). Since \(b\mid M\mid d\), we have
\(r\nmid b\). If the assertion fails, \(f(P,0)=R\), whereas
\(f(P,-b)=0\). Also
\(f'(x_i,i-b)\le1+f(x_{i-1},i-1-b)\).
Sum the preceding decrease bound on \(x_1,\ldots,x_b\)
with \(a=i-b\) to obtain a decrease of at least \(R-b\ge M\)
in the total of \(\psi\). Initially this total is \((2I-1)R\),
too small for \(4I\) updates.

Now take \(2D-1\) successive blocks of \(4I\) terms. The resulting
products \(g_i\in P\) have weights \(w_i\) equal to their lengths,
nonzero modulo \(r\). Some product-one subsequence of the \(g_i\)
has weight nonzero modulo \(r\). Otherwise, over the algebraic
closure of \(\mathbb F_p\) take a primitive \(r\)-th root \(\zeta\).
The coefficient of the identity in \(\prod_i(1+x_i g_i)\) is
invariant under \(x_i\mapsto\zeta^{w_i}x_i\) simultaneously.
Writing each factor as \(1-g_i+(1+x_i)g_i\) shows that this
polynomial lies in the span of products of at least \(D\)
distinct factors \(1+x_i\). By invariance it also lies in the
corresponding span for \(x_i+\zeta^{-w_i}\). In the multilinear
basis obtained by choosing either of these two linear polynomials
at each index, the first span uses at least \(D\) choices of
the first kind, the second at least \(D\) of the second kind.
These spans have zero intersection since there are only \(2D-1\)
indices. This contradicts the constant term one and proves
the assertion upon expanding the selected products.

\smallskip
\noindent\emph{A progression.}
The subset sums of any \(K\) integers in \([1,V]\) contain
\[
    \beta,\ \beta+h,\ \ldots,\ \beta+Vh,\qquad
    1\le h\le V,\quad h\mid\beta .
\]
Whenever a modulus \(g\le V\) has strictly between zero and
\(4g\) nonmultiples, discard those nonmultiples. The gcd of the
survivors at least doubles at each step and is divisible by the
corresponding \(g\). Thus the discards total less than \(8V\)
by summing backwards. The list cannot become empty since before
a last discard more than \(4V\) entries would remain.

For each surviving value of multiplicity \(a\) reserve
\(\lceil a/4\rceil\) copies. For every \(h\le V\) the reserve
subset sums modulo \(h\) contain the subgroup generated by the
survivors. Indeed let the stabilizer of these sums be the
multiples of \(g\), with \(g\mid h\). Modulo \(g\) the sumset
has trivial stabilizer. Every reserved nonmultiple of \(g\)
must strictly increase the set of sums modulo \(g\) when added,
since invariance under its translation would persist. If there
is a surviving nonmultiple, there are at least \(4g\) and hence
at least \(g\) reserved ones, an impossibility.

At least \(110V\) unreserved integers remain. Add exactly \(110V\)
of them one at a time, taking subset sums over the integers.
Until there is a progression of \(V+1\) terms with step at most
\(V\), adding a new option \(a\) grows the size by a factor at
least \(1+1/V\), by splitting the current sums into maximal
chains of step \(a\). Without such a progression we obtain at
least \((V+1)2^{109}>110V^2+1\) sums, using the first \(V\)
options for \(V+1\) sums. This exceeds the range. A reserve sum
can now cancel the initial term of the progression modulo its step,
as claimed.

\smallskip
\noindent\emph{Completion.}
Use \(K\) blocks of length \(B\), then \(V\) blocks of length
\(4B\), followed by \(d+VB\) positions. The total is
\[
 d+(K+5V)B=d+660MD^2m/U<m/3 .
\]
The first \(K\) blocks give \(K\) positive product-one lengths
at most \(V\), hence the progression above.
In each of the next \(V\) blocks use the set of all product-one
lengths through \(2V\), including zero. The gcd of these lengths
and \(h\) divides \(d\), by the prime power assertion.
Their sumsets modulo \(h\), starting from zero, attain \(d\bmod h\).
Indeed a step without growth gives invariance under the corresponding
subgroup, and \(h-1\) strict increases suffice otherwise.
Choose a resulting sum \(c\le2V^2\).

We have \(t=d-\beta-c\ge0\) since \((K+2V)V\le U^2/8\le d\),
and \(h\mid t\). In the last part take a longest product-one
subsequence of length at most \(t\) divisible by \(h\), allowing
zero. If its length were at most \(t-Vh\), at least \(hB\)
unused terms would remain. Transform them by \eqref{eq:insert}.
Each of \(h\) successive blocks of \(B\) transformed terms gives
a positive product-one length at most \(V\). Comparing prefix
sums modulo \(h\) gives a nonempty consecutive list of total
length divisible by \(h\), at most \(Vh\). Insertion contradicts
maximality. The progression therefore supplies precisely the
remaining length after the choice of \(c\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smaller}]
As in Section~\ref{sec:reduction}, the socle of \(X\) is a direct
product of nonabelian simple groups, and \(X\) embeds in its
automorphism group. A product \(Y\) of all copies of any
collection of types is normal in \(X\). For a type \(S\)
put \(s=|S|\). By Theorems~\ref{thm:unrestricted}
and~\ref{thm:normalraw} there are no alternating groups
of degree at least eleven, and \(r(S)\le39\).
In the following lists \(L_a(t),U_a(t),S_a(t),O_a^\pm(t)\)
denote the simple projective linear, unitary, symplectic and
orthogonal groups, respectively. Write \(L(t)=L_2(t)\).

Use \cite[Table~2]{HM} and \cite[Table~2]{HMcor}, keeping simple
groups with a nontrivial complex representation of degree at most
39 in characteristic zero. For the line family use the real
degrees as well. The types of complex degree at most seven are
\begin{equation}\label{eq:smalltypes}
 \begin{gathered}
 L(13),\ L(11),\ A_7,\ A_5,\ L(8),\ A_6,\ L(7),\\
 U_3(3),\ U_4(2),\ A_8,\ S_6(2).
 \end{gathered}
\end{equation}
Here \(U_4(2)\simeq S_4(3)\). The following list suffices for
the other types, allowing extra groups.
\[
\begin{array}{ll}
 & A_9,\ A_{10}\\
 L(t)&t=16,17,19,23,25,27,29,31,32,37,41,49,53,61,73\\
 &L_3(3),\ L_3(4),\ L_3(5),\ L_4(3),\ L_5(2)\\
 &U_3(4),\ U_3(5),\ U_4(3),\ U_5(2),\ U_6(2)\\
 &S_4(4),\ S_4(5),\ S_4(7),\ S_6(3),\ S_8(2),\ O_8^\pm(2)\\
 &\mathrm{Sz}(8),\ G_2(3),\ {}^3D_4(2),\ {}^2F_4(2)'\\
 &M_{11},\ M_{12},\ M_{22},\ J_2,\ M_{23},\ \mathrm{HS},\
 M_{24},\ \mathrm{McL},\ \mathrm{Co}_3,\ \mathrm{Co}_2
\end{array}
\]
Call these latter types large. A type with multiplicity \(v\)
contributes at most
\[
        F(s,v)=(s\lfloor\log_2 s\rfloor)^v v!
\]
to the order of the automorphism group, by \cite[Theorem~1]{Kohl}.

\smallskip
\noindent\emph{A single type.}
Using the orders in \cite{Atlas}, let \(h\) be the largest
Sylow order of \(S\). Let \(k\ge3\) be the first integer with
\begin{equation}\label{eq:powertest}
             h^k\ge2048s(1+k(h-1))^2 .
\end{equation}
In the lists above \(h^2\le s,\ k\le13\) and
\(s(1+k(h-1))\le2^{90}\). If \(v\ge k\), apply
Lemma~\ref{lem:short31} in \(S^k\) with \(M=s/2\) and the
\(k\)-th power of this Sylow subgroup. Here \(D=1+k(h-1)\)
by the proof of \eqref{eq:pbound}. For \(d=s^k/8\) we get
\(3\Eo_d(S^k)<s^k\). Fixing the other coordinates gives
\[
 \Eo_d(S^v)\le s^{v-k}(\Eo_d(S^k)-1)+1,
\]
since their common value has order dividing \(s/2\mid d\).
This contradicts Lemma~\ref{lem:lift} applied to the product
of all copies in \(X\). Thus \(v\le z_s=k-1\), where for a
large type \(z_s\le9\) and \(F(s,z_s)<2^{275}\). The largest
such bound is attained at \(\mathrm{Co}_3\), with
\(s=495766656000,\ h=2187,\ z_s=6\).

\smallskip
\noindent\emph{Combining types.}
Use any sublist of \eqref{eq:smalltypes}, or a sublist of
\(A_5,L(7),A_6\) together with one large type. Denote the actual
multiplicity of each type by \(v_s\), zero if absent.
Let \(u_s=2^{a_s}\) be the Sylow 2-order and put
\[
 M=\lcm_s(s/2),\qquad D=1+\sum_s v_s(u_s-1),\qquad
 A=\sum_s a_s v_s .
\]
Then
\begin{equation}\label{eq:jointtest}
                         2^A<4096 MD^2 .
\end{equation}
Indeed use just the occurring types in the lcm if needed, which
can only decrease the bound. On their whole product \(Y\) of
order \(m\), the exponent divides this smaller \(M\), and the
Sylow subgroup of order \(2^A\) has the stated augmentation bound.
If the inequality fails then \(8M\mid m\), since \(M\mid m\)
and \(2^A\ge4096M\). Moreover \(2^{2A}\le m\) and
\(2MD\le2^{90}\), the latter for the lists we use below. For \eqref{eq:smalltypes}
and its sublists this follows even at the upper multiplicities.
When adjoining a large type we use only the three types
\(A_5,L(7),A_6\) with it, and then \(2MD<2^{66}\) even at
the upper multiplicities. Lemmas~\ref{lem:short31}
and~\ref{lem:lift} give a contradiction.

Here is the count in the order of \eqref{eq:smalltypes}.
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|rrrrrrrrrrr}
s&1092&660&2520&60&504&360&168&6048&25920&20160&1451520\\ \hline
z_s&9&9&11&12&10&10&10&7&6&7&6\\
a_s&2&2&3&2&3&3&3&5&6&6&9\\
w_s&78&73&57&54&48&46&42&36&34&34&30\\
C&18&36&43&44&45&45&46&51&55&56&62
\end{array}
\]
The weights satisfy \(F(s,z_s)^{10}\le2^{w_s a_s z_s}\),
which holds also with \(v_s\) in place of \(z_s\), since
\((v!)^{1/v}\) increases. The last row bounds \(A\) on each
prefix. Start with \(C=0\) and replace it at each step by
\[
 \min\{C+a_s z_s,\ \lfloor\log_2(4096 MD^2-1)\rfloor\},
\]
using the prefix with \(v_s=z_s\) to compute \(M,D\).
By summation by parts the automorphism order for these types
is at most \(2^{3791/10}\), since the weights decrease and
\(\sum w_s\Delta C=3791\).
In fact the second prefix bound 36 may be replaced by 20.
Otherwise both \(L(13)\) and \(L(11)\) occur at least twice.
Use all copies of each in Theorem~\ref{thm:rawpair}(ii).
Their least complex degrees are seven and five, and a degree-five
constituent on \(L(11)\) is non-self-conjugate by \cite[Table~2]{HM}.
Thus every real constituent nontrivial on both has dimension at
least \(2\cdot7\cdot5\) if it involves degree five, and at least
\(7\cdot10\) otherwise, by the same table.
This gives the desired contradiction. The weighted bound decreases
by \(16(73-57)=256\), giving order at most \(2^{3535/10}\).
To count factors, sort instead by
\(a_s\) in increasing order, preserving ties. The last row
becomes
\[
              18,36,39,44,45,45,46,51,55,56,62 .
\]
With weights \(1/a_s\) the resulting bound on the number is
\(4380/180<25\).

Finally put aside \(A_5,L(7),A_6\). These three types alone
have at most 15 factors and automorphism order below \(2^{167}\).
For this small calculation take the triples of multiplicities
from \([0,12]\times[0,10]\times[0,10]\), retaining those
satisfying \eqref{eq:jointtest} with \(M=1260\), and maximize
the sum of the multiplicities and the product of \(F(s,v_s)\),
respectively. The latter maximum occurs at \((11,0,4)\).

If the product of all large types has order below \(10^4\), it
has at most one factor and contributes less than \(2^{18}\)
to the automorphism order. The preceding prefix bounds suffice since \(3535/10+18<375\).
Otherwise a single large type with all its copies has order at
least \(10^4\), or two smaller ones together reach this threshold.
Take such a product \(Y_1\). Every remaining type other than
the three put aside has \(r(S)\ge6\) and \(d(S)\ge5\).
Their joint product \(Y_2\) must have order below \(10^4\).
Otherwise use Theorem~\ref{thm:rawpair}(ii).
Indeed \(d(Y_1)\ge8\), and a degree-five complex constituent
on the other side is non-self-conjugate. A self-conjugate
irreducible of odd degree has real form. Hence a tensor product
with this degree-five constituent occurs together with its
distinct conjugate in a complexification, giving dimension at
least \(2\cdot8\cdot5\). The other constituents give at least
\(8\cdot6\). This proves the required degree condition.

Thus \(Y_2\) contributes at most one factor and less than
\(2^{18}\) in order, since each eligible simple order is at
least 504. If \(Y_1\) consists of two smaller types,
it contributes less than \(2^{36}\) and just two factors, so
the bounds follow from \(15+2+1\) and \(167+36+18\).

For a single large type of order \(s\) in \(Y_1\), extend the
preceding triple calculation by its multiplicity \(j\) from
1 through \(z_s\). For each retained triple \((x,y,z)\) keep
only the cases satisfying \eqref{eq:jointtest}, namely
\[
  2^{2x+3y+3z+a_sj}<
  4096\lcm(1260,s/2)\big(1+3x+7y+7z+(u_s-1)j\big)^2 .
\]
This gives \(x+y+z+j\le21\) and
\[
       F(60,x)F(168,y)F(360,z)F(s,j)<2^{355}.
\]
The maximum product occurs for \(\mathrm{Co}_3\) at
\((x,y,z,j)=(12,0,0,5)\).
Including \(Y_2\) gives at most 22 factors and order below
\(2^{355+18}\). This completes the proof.
\end{proof}

\section{Short matches and almost simple groups}\label{sec:matches}

A group may have a normal subgroup of large real degree and
itself have a nontrivial real character of degree one. We use
the large degree inside the subgroup and estimate the lengths
of matches by passing to a quotient. The quotient used for
this estimate can be different from the quotient by the normal
subgroup.

Say that \(Y\) satisfies the bound \((I,J)\) if for each \(y\in Y\)
every sequence of \(\lfloor I|Y|\rfloor\) terms in \(Y\) has a
nonempty subsequence of length \(i\le J|Y|\) with product \(y^i\).
As before, such a subsequence is a match for \(y\).

\begin{lemma}\label{lem:pull32}
A bound \((I,J)\) for any quotient of \(Y\) holds for \(Y\).
\end{lemma}

\begin{proof}
Let the kernel have order \(v\). Use \(v\) successive blocks,
each of the input length in the quotient. The lifted products
\(w_i\) of the matches of lengths \(j_i\) in these blocks satisfy
\[
                 w_1\cdots w_i y^{-\sum_{a\le i}j_a}
                          \in\ker\pi,\qquad 0\le i\le v,
\]
where \(\pi\) is the quotient map. Two values agree. Cancel to
obtain the match on the intervening blocks.
\end{proof}

\begin{theorem}\label{thm:reserve32}
Let \(N\trianglelefteq G\), \(m=|N|\ge9800\), \(4\mid m\),
\(Q=G/N\), \(q=|Q|\), and \(n=mq\).
Assume \(q\le6\), or \(q\ge13\) and \(p\exp(Q)\mid q\)
for \(p=2\) or \(3\). In particular every nonsolvable \(Q\)
is allowed. If \(r(N)\ge D\) and \(G\) satisfies both bounds
in one row of the following table, then \(\EGZ(G)\) holds.
\[
\begin{array}{c|cc|cccc}
 D &(I,J)&(I',J')&a&c&y_0&K\\ \hline
 13 &(.780,.058)&(.780,.058)&.220&.092&.350&.83\\
 19 &(.810,.118)&(.922,.092)&.190&.078&.323&.85\\
 20 &(.815,.129)&(.922,.092)&.185&.078&.320&.85
\end{array}
\]
\end{theorem}

\begin{proof}
Suppose there is an avoiding sequence. For a circular interval
\(V\) of length \(l\), we have
\begin{equation}\label{eq:density32}
 |\Pi_i(V)|>zn\quad\text{if}\quad
 0\le z\le1-I,\quad l\ge(2z+J)n,\quad\min(i,l-i)\ge zn .
\end{equation}
Indeed, in case of failure apply Lemma~\ref{lem:local} within
\(V\), giving \(h\le\lfloor zn\rfloor\) and
\(d\ge l-2\lfloor zn\rfloor+1\). As in the proof of
\eqref{eq:absize}, at least \(n-h+1\) unused terms would
exclude a match through length \(d\), which is impossible.
This also proves \eqref{eq:density32} with the primed parameters.

\smallskip
\noindent\emph{Four sets.}
Any four subsets of \(G\) of densities at least \(a\), one
meeting every coset of \(N\), have product containing one.
Write \(R(t)=1/t-1\). Suppose the assertion fails. List the
maximum fiber densities in the other three sets as \(x\ge y\ge z\),
measuring each density relative to \(m\). Take these fibers and
correct in the quotient with the designated set. By the proof of
\eqref{eq:mix}, \(R(x)R(y)R(z)\ge D\). Thus \(y<y_0\) since
\(R(y_0)^2R(a)<D\).

Now fix the fiber at \(x\) and one of density at least \(a\) from
the designated set. Each of the remaining two cosets determines
the other bijectively by the projected equation. Averaging gives
a pair of densities summing to at least \(2a\). Decrease them
to sum \(2a\). Their product is at least \(y(2a-y)\), so the
product of their two \(R\)-values is at most \(R(y)R(2a-y)\).
But \(R(a)R(y)^2R(2a-y)<D^2\), by convexity of the logarithm
of this expression for \(a\le y\le y_0<1/2\) and the endpoint
checks. This contradicts \eqref{eq:mix}.

Consequently on any interval of length \(n/2\), the product
set at any length within \(.01n\) of \(n/4\) has proper image
in \(Q\). Otherwise split the complement into intervals of
lengths \(n/2,n/2,n/2-1\). Choose lengths within \(.01n+1\)
of \(n/4\) to bring the total to \(n\). Apply \eqref{eq:density32}
since \(2a+J\le.499\).

\smallskip
\noindent\emph{An interval giving a coset of index at most six.}
For \(q\le6\) use the empty interval. Otherwise begin as
in Section~\ref{sec:powers} with a choice of length \(n\)
giving one in \(Q\) and satisfying \eqref{eq:balance}. Put
\(b=q/p,\ L=b+\lfloor q/7\rfloor\). Cut consecutive blocks
of length \(L\), ignoring the remainder. A block is bad if no
\(b\) terms have product one modulo \(N\). There are at most
\((p+1)m-2\) other blocks by Theorem~\ref{thm:multiple} in
\(N\) at length \(pm\). Since \(L/q\le1/p+1/7\), there are
more than \(m/9\) bad blocks. By Proposition~\ref{prop:rankbound}
each supplies at least
\(\min(L-b+1,\lfloor b/2\rfloor+2)>q/7\) images at length \(b\).

Adjoin the next block to each bad one, losing at most one start.
Discard pairs with more than \(L-b\) discrepancies. At most 56
are discarded since each term occurs at most twice and
\(\lfloor q/7\rfloor\ge q/14\). Each remaining pair has selected
length between \(b\) and \(2L-b\), so gives more than \(q/7\)
images at that length. Greedy disjoint selection gives at least
\(m/18-29\) pairs. Form lists of twelve successive pairs,
ignoring the final remainder. There are at least 42 lists.
The shortest span \(U\) has length \(u\le2n/42\).

Vary the twelve pairs at their prescribed lengths, keeping choices
between them fixed. Moving the original product to the left gives
a set of images containing \(c_0D_1\cdots D_{12}\), where each
\(D_i\) contains one and has size greater than \(q/7\).
If all ten increases from the second through the eleventh set
are at least \(q/14\), the first eleven give more than \(6q/7\)
products, so the last gives \(Q\). At any smaller increase
\eqref{eq:subexpand} gives the subgroup generated by the set
at that step, as in Section~\ref{sec:powers}. Thus \(U\)
offers \(c_0H\) with \([Q:H]\le6\).

Rotate to put \(U\) last and use the selection of the original
length and image \(c_0^{-1}\) in the complementary interval \(W\)
with \(e(W)\le4q\) constructed in Section~\ref{sec:powers}.
Apply the partition there starting with \(c_0H\). The at most
six labelled intervals have total length greater than \(1.95n\)
since \(2/42+12/9800<.05\). Each proper label \(\beta\) is
at most \(1/2\), and these labels sum to at most one.
Only the terminal interval can have label one, in which case
there are at most five proper labels with sum at most \(5/6\).
These assertions follow from \eqref{eq:rawlabels} and the
stabilizer bound in the proof of Theorem~\ref{thm:subgroup}.
They hold also for the empty reserve.

\smallskip
\noindent\emph{Counting lengths.}
Write \(f(0)=0\) and put
\[
 f(x)=\max\{0,\log_D(Dz/(1-z))\},\qquad z=\min(x,1/2)\quad(x>0),
 \qquad g(t)=\frac1{1+D^{1-t}}.
\]
For a labelled interval \(V\), let \(t\) be the maximum sum
of \(f(x)\) over disjoint subintervals of \(V\), taking one fiber
of density \(x\) at the prescribed length on each subinterval.
As in \eqref{eq:rawcost}, all these \(t\)'s sum to at most two.
Indeed a violation with \(k\) positive contributions requires
\(k\ge3\). Complete the choices to product one modulo \(N\).
The product of the \(R\)-values is less than \(D^{k-2}\), so
varying inside the fibers gives every product in \(N\).

The constants in the length estimate are given by
\[
\begin{array}{c|ccc}
 D&h&B&C\\ \hline
 13&.059&.143&.260\\
 19,20&.093&.100&.285
\end{array}
\]
For a proper label we claim
\begin{equation}\label{eq:proper32}
                  |V|/n\le h+B\beta+\gamma t
\end{equation}
with \(\gamma=.535\), or \(.28\) if \(t\le.34\).
Split into \(j\) nearly equal parts. In some part the maximum
fiber contribution is at most \(t/j<1\), so the product density
in \(G\) is at most \(\beta g(t/j)\).
At \(D=13\) use \(j=\max(1,\lceil2t\rceil)\) and \(d=J\).
At \(D=19,20\) take
\[
\begin{array}{c|cccc}
 t &[0,.40]&[.40,.81]&[.81,1.62]&[1.62,2]\\ \hline
 j&1&1&2&3\\
 d&J'&J&J&J
\end{array}
\]
For the smaller slope use \(j=1,d=J'\) in all cases.
We have \(\beta g(t/j)\le a\) with the first pair of bounds
and \(\beta g(t/j)\le c\) with the second. Thus
\[
                     |V|/n\le j(d+2\beta g(t/j)+1/n)
\]
by \eqref{eq:density32}. Above this length the discrepancy
bound \(1+2e(W)\le1+8q<dn\) ensures the required lower bounds
on both the selected and omitted lengths. The estimate holds
also if there is an empty part. Convexity of \(g\) on \([0,1]\)
proves \eqref{eq:proper32} by checking the endpoints of each
range at \(\beta=0,1/2\).

Cut the full label, if present, into pieces of length \(n/2\)
and a shorter remainder. Split each piece or remainder of
length \(l>0\) into two parts as evenly as possible. The
fractions \(b_1,b_2\) of \(Q\) occupied by their projected
product sets at the prescribed lengths sum to at most one.
Otherwise their products give \(Q\) by intersection. Extend
to length \(n/2\) by taking half the added terms, rounded down.
The discrepancy from \(n/4\) is at most \(4q+1\), contradicting
the first part of the proof.

Each part has product density at least
\[
             w=\min\{c,\max(0,(\lfloor l/2\rfloor/n-J')/2)\}.
\]
The two contributions together are at least \(\min(1,2f(2w))\).
Indeed, for \(w>0\) the maximum fiber densities are at least
\(w/b_i\). Either one contribution is one, or we use convexity
and monotonicity of \(\max(0,\log_D(Dw/(b-w)))\) in \(b>w\),
at mean argument at most \(1/2\).

Every whole piece contributes at least \(K\), since
\(2c+J'\le.249\) and \(2f(2c)>K\). Include the remainder as
a whole piece if \(w=c\). Thus their number \(b_0\) is at
most two. For a remaining part of contribution \(t'\) the
normalized length is at most \(C+.28t'\). For \(t'\le K\)
use \(l/n\le2J'+2g(t'/2)+1/n\) and convexity between 0 and
\(K\). For \(t'\ge K\) use \(l/n\le2J'+4c+1/n\).
Here \(g(K/2)<2c\).

Without a full label the normalized length is at most
\(6h+B+2\cdot.535<1.95\). With a full label it is at most
\[
                 b_0/2+C+5h+5B/6+\gamma(2-b_0K)<1.95 .
\]
Use \(\gamma=.28\) if \(b_0=2\), since the remaining
contributions sum to at most .34, and \(.535\) otherwise.
All endpoint checks use rational powers and are included in
\texttt{reserve32.py}. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:short32}
Let \(4\mid m,\ m\ge3420,\ q\ge60,\ 2\exp(Q)\mid q\).
Suppose \(N\) satisfies the match bound \((.64,.19)\) relative
to its own order. Then row 20 of Theorem~\ref{thm:reserve32}
still suffices. A second sufficient row is
\[
\begin{array}{c|cc|cccc}
 D &(I,J)&(I',J')&a&c&y_0&K\\ \hline
 18 &(.808,.115)&(.922,.092)&.192&.078&.328&.83
\end{array}
\]
\end{corollary}

\begin{proof}
First \(\Eo_{2m}(N)\le\lceil2.8m\rceil\).
Take that many terms, split them as evenly as possible into
five intervals and distribute the length \(2m\) as equally as
possible. Selected and omitted lengths in each interval are at
least \(.151m\). If all five product densities exceed .151,
use \(849^5<151^5\cdot18^3\) and \eqref{eq:mix}.
On a poorer interval Lemma~\ref{lem:local} gives \(h\le.151m\)
and \(d\ge.56m-2\lfloor.151m\rfloor\ge.258m\).
As in \eqref{eq:absize}, take in the
complement a longest choice of product \(z^i\) below the
forbidden lengths \(2m-h-d\) through \(2m-h+1\). We have
\(h+d<2m\) by the interval length. At least
\[
       \lceil2.8m\rceil-(2h+d-1)-(2m-h-d-1)\ge.649m
\]
terms are unused. A match in their conjugates through length
\(.19m\) contradicts maximality.

Use \(b=q/2,\ L=b+\lfloor q/6\rfloor\). There are fewer than
\(2.8m\) good blocks and more than \(m/5-2\) bad blocks.
Each bad block has more than \(q/6\) images at length \(b\).
Since \(\lfloor q/6\rfloor\ge q/7\), at most 28 pairs are
discarded for discrepancies. We have at least \(m/10-16\)
disjoint pairs and at least 32 lists of ten. Now eight increases
of size \(q/12\) suffice in the preceding proof, giving index
at most five. The total normalized labelled length exceeds
\(1.92\), since \(2/32+12/3420<.08\).

Use at most five labels, with at most four proper labels of sum
at most \(4/5\) when a full label occurs. At \(D=18\) use the
splitting rule for 19 with the new match bounds, taking
\((h,B,C)=(.093,.106,.291)\). The resulting upper bounds
are below \(1.92\) in both rows.
\end{proof}

We use an electronic supplement for the remaining group calculations.
Its guide, \texttt{Guide.md}, lists the proofs, the data used in
each calculation and the verification programs. We give the
reductions here and describe the parameters for the applications
of Theorem~\ref{thm:reserve32}. All subsequent filenames refer to that supplement.

\begin{theorem}\label{thm:sixteen32}
Let \(S\) be a nonabelian finite simple group with \(r(S)\ge16\).
If a finite group \(G\) has a normal subgroup isomorphic to \(S^v\)
for some \(v\ge1\), then \(\EGZ(G)\) holds.
\end{theorem}

We first describe the argument for the groups in
Table~\ref{tab:normal32}. Several of them have real degree
below sixteen. The assertion holds for all their normal powers
as well. Use the notation of Section~\ref{sec:powers}.
Write \(s=|S|\), \(o=|\operatorname{Out}(S)|\), \(N=S^v\),
\(C=C_G(N)\), \(X=G/C\), \(b=[X:N]\), identifying \(N\)
with its image in \(X\). For \(v\le4\) we have
\[
                      b\le u=o^v v!,\qquad X/N\text{ solvable}.
\]
Indeed \(C\cap N=1\), and \(X/N\) embeds in
\(\operatorname{Out}(S)\wr S_v\), since automorphisms permute
the simple direct factors. Apply Schreier's theorem and the
solvability of \(S_4\). For \(v\ge5\) the calculation in
\texttt{permute25-spor.md}, Section 3, with the proofs for
alternating groups and groups of Lie type cited there,
gives the assertion for every nonabelian simple group.
It uses the prescribed length criterion of
Lemma~\ref{lem:lift}.

\begin{table}[htbp]
\centering
\caption{Subgroups and bounds for weighted matches.}\label{tab:normal32}
\small
\begin{tabular}{lrrrrrr}
\hline
 \(S\)&\(s\)&\(D\)&\(o\)&\(h\)&\(M\)&\(B\)\\
\hline
 \(G_2(3)\)&4245696&13&2&11664&13&3042\\
 \(S_4(5)\)&4680000&13&2&7500&30&2535\\
 \(S_4(4)\)&979200&13&4&3840&17&930\\
 \(S_4(7)\)&138297600&20&2&57624&56&15675\\
 \(S_6(3)\)&4585351680&20&2&19683&36&7020\\
 \(S_8(2)\)&47377612800&20&1&65536&30&2550\\
 \(O_8^+(2)\)&174182400&20&6&4096&30&1342\\
 \(O_8^-(2)\)&197406720&20&2&4096&30&1785\\
 \(L_5(2)\)&9999360&20&2&64512&31&16368\\
 \(L_4(3)\)&6065280&20&4&2916&26&672\\
 \(U_4(3)\)&3265920&20&8&29160&12&4824\\
 \(U_5(2)\)&13685760&20&2&82944&18&21870\\
 \(U_6(2)\)&9196830720&20&6&32768&63&6678\\
 \({}^3D_4(2)\)&211341312&20&3&4096&28&1232\\
 \(M_{22}\)&443520&20&2&1920&11&870\\
 \(M_{23}\)&10200960&20&1&40320&23&18868\\
 \(M_{24}\)&244823040&20&1&40320&23&18868\\
 \(\mathrm{HS}\)&44352000&20&2&11520&20&4690\\
 \(\mathrm{McL}\)&898128000&20&2&58320&30&23400\\
 \(\mathrm{Co}_3\)&495766656000&20&1&58320&30&23400\\
 \(\mathrm{Co}_2\)&42305421312000&20&1&58320&30&23400\\
\hline
\end{tabular}
\end{table}

Here \(D\le r(S)\), \(M\) bounds the element orders, and
\(H\le S\) of order \(h\) satisfies \(D_o(H\times C_t)\le B\)
for every element order \(t\) in \(S\). The notation \(D_o\)
means the input forcing a nonempty ordered product-one subsequence
of arbitrary length. See \texttt{powers32.md}, Section 2, for
the subgroups, the proofs of the bounds and the references to
the character and subgroup tables.

For example, for \(L_5(2)\) take a plane stabilizer
\(2^6:(S_3\times L_3(2))\). Each primary component for an
irreducible factor of degree \(d\) and multiplicity \(e\)
has order at most \((2^d-1)2^{\lceil\log_2 e\rceil}<2^{de}\),
so \(M=31\). In \(C_2^6\times C_t\) any 124 terms yield
\(t\) disjoint singletons or pairs vanishing in the first
projection, since \(124-2\cdot30=64\). Combine some using
the tags in \(C_t\), with interlacing harmless in the abelian
group. The bounds \(D_o(S_3)\le4\) and
\(D_o(L_3(2))\le33\) give \(B=124\cdot4\cdot33\) by successive
selections in the quotient and then in the kernel.
The calculations appear in \texttt{powers32.py} and
\texttt{gl3-thirtythree.md}, respectively.

For \(R\ge M\) put
\[
 L=1+\left\lfloor\frac{(s/h-1)R}{R-M+1}\right\rfloor,
 \qquad A=LB,\qquad J_0=RB .
\]
For arbitrary integer weights, every \(A\) terms in \(S\)
give a weighted match for every \(x\in S\) using at most
\(J_0\) positions. In fact, on each block of \(L\) terms
use the short orbit argument of Lemma~\ref{lem:cosetshort}
on the right cosets of \(H\), at length at most \(R\).
Record the product and the sum of the selected weights modulo
\(t=\ord(x)\). A nonempty product-one subsequence of the
\(B\) records in \(H\times C_t\) works.

It follows that \(A^v\) terms in \(N\) suffice at length
through \(J_0^v\). Match the first coordinate in each
successive block of \(A\) terms and give each resulting product
the sum of the weights used. Continue with the next coordinate.
Earlier coordinates remain matched since powers of a common
element multiply by adding exponents.

By Theorem~\ref{thm:solvable}, every block of \(2b-1\)
terms in \(X\) supplies \(b\) terms with product in \(N\).
For \(y\in X\) match the target \(y^b\) on these products at
unit weights. Expanding and applying Lemma~\ref{lem:pull32}
gives the following bound in both \(X\) and \(G\)
\begin{equation}\label{eq:fractions32}
                    \left((2-1/u)(A/s)^v,\ (J_0/s)^v\right).
\end{equation}
For each required bound in row \(D\) of Theorem~\ref{thm:reserve32}
choose the least \(R\ge M\) satisfying the input inequality in
\eqref{eq:fractions32}. The integer checks in \texttt{powers32.py}
verify the length inequality in every case.

If \(C\) is nonsolvable then \(G/N\) contains a copy of \(C\).
Apply Theorem~\ref{thm:reserve32} directly in \(G\).
Otherwise it suffices by Theorem~\ref{thm:solvable} to work in
\(X\). Apply Theorem~\ref{thm:reserve32} there if \(b\le6\),
or if \(b\ge13\) and a Sylow 2- or 3-subgroup of \(X/N\) is
noncyclic. In the remaining cases
\[
                 b\le b_*=\max\{12,o\lcm(1,\ldots,v)\}.
\]
Indeed only two and three divide the wreath product order.
When both Sylow subgroups of \(X/N\) are cyclic the exponent
is \(b\) and divides the exponent bound for the wreath product.

For \(v=1\) only \(U_4(3)\) remains here and \(b\le8\).
For \(v\ge2\) use the first pair in \eqref{eq:fractions32}.
For both applications we describe the small-index calculation.
Use the empty reserve and the proof of \eqref{eq:rawcost}.
With \(t\) the contribution of a label as in
Theorem~\ref{thm:reserve32}, use \(j=\max(1,\lceil2t\rceil)\)
and \(a_V=p_j(V)\) as defined in Section~\ref{sec:powers}.
Then
\[
 \frac{a_V}{|X|}\le\frac1{1+\sqrt D}<1-I,\qquad
 \frac{j a_V}{\beta_V|X|}
     \le\frac j{1+D^{1-t/j}}\le\frac1{D+1}+\gamma t,
\]
where \(I\) is the input fraction in the first bound of the
theorem and \(\gamma=.400,.342\) for \(D=13,20\), respectively.
The last bound follows by convexity on each of the four ranges.
Mark at most \(j-1\) terms as in Section~\ref{sec:powers}.
There are at most three marks in total. Every remaining piece of
\(V\) has weight less than \(2a_V+bJ_0^v\) by the local argument
of \eqref{eq:density32}, using the match bound in \(X\).
Summing over at most \(b+3\) pieces gives a contradiction if
\[
             \frac2{D+1}+2\gamma+
             \frac{(b_*+3)J_0^v+14}{2s^v}<1 .
\]
The script verifies this inequality for \(v\ge2\). For \(U_4(3)\)
at \(v=1\) use \(b_*=12,\ R=19\), which also satisfies these
bounds. This proves the assertion for Table~\ref{tab:normal32}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sixteen32}]
By Theorem~\ref{thm:normalraw} we may assume \(r(S)\le39\).
Use the lists in Section~\ref{sec:powers} with the real form
rule of \cite[Table~2]{HMcor}. In particular the entries of
degrees 26 and 27 for the Tits group in characteristic zero
are nonreal, and it has no real representation with nontrivial
image of degree below 40. The small types in \eqref{eq:smalltypes}
have real degree at most ten, with \(L(11)\) of degree ten.
Among the remaining groups,
\(A_9,A_{10},L_3(3),M_{11},M_{12},J_2\) all have real degree
at most fourteen. The line groups have the real degrees given
in the proof of Theorem~\ref{thm:normalraw}. After
Table~\ref{tab:normal32}, the following cases suffice.

\smallskip
\noindent\emph{The Suzuki group.}
For \(\mathrm{Sz}(8)\), \(s=29120\), \(o=3\), \(r(S)=28\).
The weighted calculation in \texttt{powers32.md}, Section 3,
gives \(A=10916,\ J_0=2049\). It uses a bound of 56 for the
ordered Davenport constants of the proper subgroups and a
mean distance bound of 16 for generating ratio sets.
Substitute these parameters into \eqref{eq:fractions32}
and the small-index calculation with \(D=20\).

\smallskip
\noindent\emph{Projective lines.}
Theorem~\ref{thm:unrestricted} treats \(v\ge3\).
The cases \(v=1,2\) occur in \texttt{path32-lift.md} for
\(t=27,31,32,37,41,49,53,61,73\), and in
\texttt{path32-extra.md} for \(t=19,23\). For one copy at
\(t\ge27\) the match bounds in the conjugation image satisfy
row 19 or 20 of Theorem~\ref{thm:reserve32}. For the smaller
fields the ordinary match bounds, given as input and maximum
length in \(S\), are
\[
 \begin{array}{c|c|cc}
 t&s&\text{first bound}&\text{second bound}\\ \hline
 19&3420&(1842,393)&(2102,314)\\
 23&6072&(3200,558)&(3200,558)
 \end{array}
\]
For instance at 19 the input fraction in the conjugation image
is at most \(3\cdot1842/(2\cdot3420)<.808\) for the first bound.
Both rows satisfy Corollary~\ref{cor:short32} for nonsolvable
\(C\). For solvable \(C\) use the results on \(S\) and
\(\mathrm{PGL}_2(t)\) cited in \texttt{path32-extra.md}.
For a square use an ordinary match in the first factor and a
weighted match in the second. The resulting bounds satisfy
row 13 when \(C\) is nonsolvable. For solvable \(C\) apply
the small-index calculation in \(X\) as specified in the two
files.

\smallskip
\noindent\emph{Projective planes.}
The groups left here are \(L_3(4),L_3(5),U_3(4),U_3(5)\).
For \(v\ge3\) use \texttt{permute26-powers.md}. For one or
two copies of \(L_3(5)\), the calculation in
\texttt{plane32-five.md} gives a match on at most 32740 out
of 151536 terms in that simple group. Since
\(2\cdot151536/372000<.815\) and \(32740/372000<.092\),
Lemma~\ref{lem:pull32} and the \(2b-1\) term argument suffice
for row 20. The same file treats the indices between 7 and 12.

For the other three groups at \(v=1\) we have \(b\le12\).
The calculation in \texttt{plane32-small.md}, Sections 1 and 2,
gives both bounds of row 20 in \(X\), and proves \(\EGZ(X)\).
Use Lemma~\ref{lem:pull32} and Theorem~\ref{thm:reserve32}
if \(C\) is nonsolvable, and Theorem~\ref{thm:solvable}
otherwise. At \(v=2\) use \texttt{plane32-powers.md}.
There a match using at most \(.09s\) out of \(\lfloor.55s\rfloor\)
terms in the first coordinate is combined with a weighted
match in at most \(.705s\) terms in the second coordinate.
This completes the list.
\end{proof}

We use three results from the electronic supplement. The first
establishes \(\EGZ(S)\) for each finite simple group \(S\)
(\texttt{simple-remaining.md}). The second establishes
\(\EGZ(G)\) if \(G\) has a nontrivial subgroup \(P\) of prime
index with \(r(P)\ge7\) (\texttt{index31-summary.md}).
The third treats groups of order at most 10080
(\texttt{through-10080.md}). Each file gives the division into
cases and links to the corresponding proofs and finite checks.

\begin{theorem}\label{thm:almost32}
If \(G/\rad(G)\) is almost simple, then \(\EGZ(G)\) holds.
\end{theorem}

\begin{proof}
It suffices by Theorem~\ref{thm:solvable} to treat
\(S\le G\le\Aut(S)\), where \(S\) is nonabelian simple and is
identified with its inner automorphisms. By the simple group
result and Theorem~\ref{thm:sixteen32} we can take \(S<G\)
and \(r(S)\le15\). For prime index and \(r(S)\ge7\)
apply the prime-index result.

The simple groups with \(r(S)<7\) are
\(A_5,A_6,A_7,L(7),U_4(2)\), by \cite[Table~2]{HMcor}
and the line degrees. In the first four cases even \(\Aut(S)\)
has order at most 10080. In the last case \(|S|=25920\) and
\(|G|=51840\). We give the reduction to the finite estimates
in this case. In \(S\) three subsets of size at least 7750
have product \(S\) by \texttt{u42-three.md}.
In \(G\) any 35585 terms give a match of length at most 3480
for every target by \texttt{index32-main.md} and the distance
calculation in \texttt{index32-distance.md}.

Rotate to place two adjacent terms in different cosets at the
end, using any two adjacent terms if all have the same image.
Split the rest into three intervals of length 34559 and take
lengths \(17280,17280,17279\). If all three sets have more
than 15498 products, each has 7750 products in a single coset.
Choose a final term giving the correct projection, possible
also in the constant case since the total length is even.
Translate and conjugate the three fibers into \(S\) as in
Section~\ref{sec:lifting}. Their product covers \(S\). Otherwise
\eqref{eq:density32} gives a contradiction, since
\[
        51840-15498=36342>35585,\qquad
        34559-2\cdot15498=3563>3480 .
\]

It remains to take \(7\le r(S)\le15\) and composite index.
In the line family the outer order at \(t=p^f\) is
\(\gcd(2,t-1)f\) by \cite[Section~2]{Giudici}.
Only \(t=16,25\) remain, both at index four. The respective
quotients are \(C_4,C_2^2\). They are treated in
\texttt{path32-lines.md}, including the four-coset calculation
in \texttt{path32-l16.md}. For the other types in this range
the outer order is at most two, by the lists of
Section~\ref{sec:powers} and \cite{Atlas}. This proves the theorem.
\end{proof}

\begin{theorem}\label{thm:last32}
Suppose \(\EGZ(G)\) fails. Among the quotients of \(G\) for
which the assertion fails, take \(X\) of least order. Then
\[
       \rad(X)=1,\qquad 10080<|X|<2^{131},\qquad
       \Soc(X)=S_1\times\cdots\times S_t,\quad 2\le t\le11 .
\]
The quotient \(X/\Soc(X)\) is nontrivial and solvable.
Each \(S_i\) belongs to the following list of twenty simple groups
\begin{equation}\label{eq:twenty32}
\begin{gathered}
 A_5,\ A_6,\ A_7,\ A_8,\ A_9,\quad
 L(7),\ L(8),\ L(11),\ L(13),\ L(16),\ L(17),\ L(25),\ L(29),\\
 L_3(3),\ U_3(3),\ U_4(2),\ \mathrm{Sp}_6(2),\
 M_{11},\ M_{12},\ J_2 .
\end{gathered}
\end{equation}
\end{theorem}

\begin{proof}
The radical is trivial by Theorem~\ref{thm:solvable} and minimality.
Thus \(X\) embeds in the automorphism group of its socle \(M\)
as in Section~\ref{sec:reduction}. The lower bounds follow from
the small-order result and Theorem~\ref{thm:almost32}.
The product of all copies of each simple type is normal in \(X\).
Apply Theorem~\ref{thm:sixteen32}, Table~\ref{tab:normal32}
and the exclusion of \(A_{10}\) for a least failing quotient
in \texttt{anchor28-alt.md}. The lists of
Section~\ref{sec:powers} now give \eqref{eq:twenty32}.

Each type occurs at most four times by the five-copy bound
used in the proof of Theorem~\ref{thm:sixteen32}. Thus \(X/M\) is solvable by
Schreier's theorem and solvability of \(S_4\). It is nontrivial
by the proof for perfect groups in \texttt{perfect29.md}.
That proof reduces a least failing perfect quotient to a direct
product of two simple groups and treats the remaining pairs by
separate calculations.

We outline the order count, detailed in \texttt{several32.md}
and checked by \texttt{several32.py}. Call a type large if its
least nontrivial complex degree is at least eight. If all large
types together have order at least \(10^4\), take one type of
order at least \(10^4\) or two smaller ones to form \(Y\).
All remaining types apart from \(A_5,A_6\) together have order
below \(10^4\). Otherwise use Theorem~\ref{thm:rawpair}(ii).
Indeed in this remaining product the real degree is at least
six, and every nontrivial complex irreducible of degree below
six is non-self-conjugate and of degree at least three.
Thus any such constituent tensored with a nontrivial one from
\(Y\) occurs together with its conjugate in a complexified real
space, contributing at least \(2\cdot3\cdot8=48\) dimensions.
In all other cases \(6\cdot8\) suffices.

At most one singleton can remain outside \(Y,A_5,A_6\).
Its automorphism order is at most 31200. There are at most
two copies each of \(A_5,A_6\). Four copies of \(J_2\) in
the presence of any other type are excluded by the subgroup
calculation in \texttt{several32.md}, Section 1. A socle
\(J_2^4\) alone satisfies the required bounds directly.
In the remaining cases \(Y\) contributes at most
\[
                  \max\{31200^2,\,24\cdot362880^4,\,
                              6\cdot1209600^3\}
\]
to \(|\Aut(M)|\). Multiplying by \(31200\cdot120^2\cdot
1440^2\cdot4\) gives the asserted order bound, with at most
nine factors.

Otherwise there is at most one large factor. Put \(\epsilon=1\)
if present and zero otherwise. Use the subgroup estimates for
the eleven types of \eqref{eq:smalltypes} in
\texttt{several31.md}, Sections 2 and 3, on every subcollection
of whole types. In \(A_8\) and \(\mathrm{Sp}_6(2)\) take
the Sylow 2-subgroups in dimensions four and six, with
augmentation indices at most 11 and 36, respectively, by the
triangular calculation of \texttt{several32.md}, Section 2.
The enumeration gives at most \(11-\epsilon\) factors from
the eleven types, contributing less than \(2^{126-10\epsilon}\)
to \(|\Aut(M)|\). Multiplication by \(31200^\epsilon\) proves
the result.
\end{proof}

\section{The socle of a least failing quotient}\label{sec:socle}

We sharpen the bounds on the degree, the order and the number
of simple factors. The electronic supplement contains the proofs of the estimates
used below and the corresponding verification programs. We keep the convention of Section~\ref{sec:matches}
that a match bound specifies first the fraction of the group order
used as input and then the fraction allowed for the selected length.

Let \(N\trianglelefteq G\), \(m=|N|\), \(4\mid m\), \(Q=G/N\),
\(q=|Q|\). Suppose \(q\le6\) or \(p\exp(Q)\mid q\) for \(p=2\)
or 3. We need the following additional cases of the argument
of Theorem~\ref{thm:reserve32}. Each row gives \(\EGZ(G)\)
when \(r(N)\ge D\), \(m\ge m_0\), and \(G\) satisfies the
indicated match bound.
\begin{equation}\label{eq:reserve33}
\begin{array}{c|r|c|l}
 D&m_0&(I,J)&\text{proof in the supplement}\\ \hline
 15&4000&(.790,.078)&\texttt{reserve33.md}\\
 13&3420&(.782,.064)&\texttt{reserve33.md}\\
 11&2400&(.768,.035)&\texttt{reserve33.md}\\
  7&5500&(.674,.0145)&\texttt{reserve33-seven.md}
\end{array}
\end{equation}
In the first three rows the shorter reserve uses blocks of
length \(q/p+\lfloor q/7\rfloor\) when \(q>6\). The number
of bad blocks exceeds \(m/9\). After the discrepancy exclusions
there are at least \(\lfloor(m_0/18-29)/12\rfloor\) lists.
The last row uses three sets in place of four.

Here is the reason for imposing a condition on the projection
of just one of the three sets. Let all three sets have density at
least \(a=.326\) in \(G\), with one mapping onto \(Q\). If a
product is missed, translate to make it the identity. The maximum
relative densities of the other two sets on cosets of \(N\) have
sum at most one, by choosing a representative from the first set
to correct the image in \(Q\). Write \(x,y,z\) for the three
maxima, with \(x\) the largest, so \(y+z\le1\). Fix the coset
giving \(x\) and pair the cosets of the other two sets by the
product equation in \(Q\). If \(x\ge1/2\), the paired densities
\(u,v\) satisfy \(u+v+6uv\le1\) by \eqref{eq:mix}. Averaging
and using \(uv\ge zu+yv-yz\) gives
\[
  1-2a\ge6\{a(y+z)-yz\}\ge6(a-1/4)>1-2a .
\]
If \(x<1/2\), choose a pair with \(u+v\ge2a\). With
\(R(t)=(1-t)/t\), convexity of \(\log R\) gives
\(R(x)R(u)R(v)\le R(x)^2R(2a-x)\).
The calculation in \texttt{reserve33-seven.md}, Section 1,
uses the third moments of three matrix coefficients to rule out
the remaining interval of \(x\). Thus the three sets have product
\(G\). In a sequence avoiding the required identity, this prevents
full projection at nearly central ranks on intervals of length
\(\lfloor(2|G|-1)/3\rfloor\). The partition and length estimates
are given in Section 2 of the same file.

We apply these estimates to the following normal subgroups.

\begin{theorem}\label{thm:powers33}
For a finite group \(G\), \(\EGZ(G)\) holds if \(G\) has a
normal subgroup of one of the following forms.
\begin{enumerate}
\item \(S^v\), \(v\ge1\), where \(S\) is nonabelian simple and satisfies \(r(S)\ge13\)
or \(S\in\{\mathrm{Sp}_6(2),M_{12}\}\);
\item \(A_8^i\times A_9^j\) or \(M_{11}^i\times M_{12}^j\),
where \(i,j\ge0\) and \(i+j\ge2\);
\item \(U_4(2)^v\), \(v\ge2\).
\end{enumerate}
\end{theorem}

\begin{proof}
Use the conjugation image \(X=G/C_G(N)\) and identify the
normal subgroup \(N\) with its image. A nonsolvable centralizer
makes \(G/N\) nonsolvable, so we may use \eqref{eq:reserve33}
in \(G\) with matches from \(X\) by Lemma~\ref{lem:pull32}.
With solvable centralizer we may work in \(X\) by
Theorem~\ref{thm:solvable}. In particular a single simple factor
then follows from Theorem~\ref{thm:almost32}.

By Theorem~\ref{thm:sixteen32} we need only degrees 13 through 15
for the first degree assertion. The lists in
\cite[Table~2]{HM} and \cite[Table~2]{HMcor}, with the real form
rule, give
\[
\begin{array}{c|l}
 13&A_{14},L(25),\mathrm{PSp}_4(5)\\
 14&A_{15},J_2,G_2(3)\\
 15&A_{16},L(16),L(29).
\end{array}
\]
See also \texttt{triple13.md} and \texttt{degree14-structure.md}.
The alternating cases and the two groups
\(\mathrm{PSp}_4(5),G_2(3)\) were treated in
Sections~\ref{sec:powers} and~\ref{sec:matches}
and in \texttt{anchor28-alt.md}.

For \(L(25),L(29)\), the ordinary match bounds in the simple
groups, in numbers of terms, are \((4059,499)\) and \((6333,706)\).
For example at 25, among 104 blocks of length 36, thirteen
with nonempty returns give a match by comparing prefix sums
of their lengths modulo the target order. Otherwise there are
92 blocks without returns. Allowing up to two terms in each,
the estimate in \texttt{path33-25.md} gives growth from \(a\)
products to at least \(a+\lceil a(7800-a)/93600\rceil\).
Starting at 166 this gives 7651 after 92 steps, and 150 more
single terms give a contradiction. The input and rank are
\(165+104\cdot36+150\) and \(165+92\cdot2+150\).
At 29 the block estimates are in \texttt{path33-29.md}.
For one copy the passage to \(X\) multiplies the input fraction
by at most \(3/2\) and preserves the rank fraction. This gives
\((.782,.064)\) at 25, using the improved degree-thirteen row,
and \((.780,.058)\) at 29. For a square combine the first
match with a match using arbitrary integer weights in the
second factor. For both squares the resulting fractions in \(X\)
are at most \((.780,.058)\). The cited files verify the quotient
conditions, and \texttt{permute26-powers.md} deals with higher
powers of all three line groups.

For \(L(16)\), write \(s=4080\). For one copy with nonsolvable
centralizer the two estimates in \texttt{path33-16.md} are
\[
 \left(\frac{7\cdot1660}{4s},\frac{318}{s}\right),\qquad
 \left(\frac{17\cdot2256}{12s},\frac{31\cdot510}{50s}\right).
\]
The first applies to a target acting by an outer automorphism.
For an inner action the target is a product of commuting
elements in the simple subgroup and the centralizer. The
weighted estimate in Section 4 of that file for a nonsolvable
group gives the second bound. Both fit row 15. For two copies
use \((2(2256/s)^2,(510/s)^2)\), with the separate index-eight
calculation there. For \(J_2\), \texttt{j2-33.md} gives
\((.780,.058)\) in the conjugation image, using the order of
the target to choose the subgroup and the rank. This proves
the degree assertion.

For the symplectic group the input 778680 and rank 18144 fit
row 7. For \(M_{12}\) use row 11 and \texttt{m12-33-single.md}.
For each pair in (2) the match in the pair itself has fractions
\((.337,.0145)\), by the subgroup calculations in
\texttt{powers33.md}. This also holds for the symplectic square
by matching the coordinates successively. Lemma~\ref{lem:pull32}
allows additional copies. At index \(b=[X:N]\) with solvable
\(X/N\), choose \(b\) terms with product in \(N\) in each block
of \(2b-1\) and apply the match in \(N\) for the target raised
to \(b\). This gives row 7. The same file verifies the quotient
condition or uses the empty reserve for \(q\le8\), reducing to
at most four copies of one type by the power estimates.

Finally \texttt{u42-33.md} proves the three-set assertion for
\(U_4(2)^v\) with \(a=.33\), using the degree-six coefficient
bound for one copy. The only nontrivial real irreducibles of
degree below ten come from a single coordinate. Averaging over
all other coordinates therefore preserves the relevant correlation.
The resulting match requirement is \((.670,.006)\).
In the square use the subgroup \((3^3:S_4)^2\) of index 1600.
The maximum element order is 60, so a return to the subgroup
through rank 85 costs at most
\(1+\lfloor1599\cdot85/26\rfloor=5228\) terms.
Record the length modulo the target order. The ordered Davenport
bound for the subgroup with this cyclic tag is 24300. Thus
the input and rank in the square are at most
\(5228\cdot24300\) and \(85\cdot24300\), giving
\((.335,.006)\). Finish as for the preceding pairs.
\end{proof}

Corollary~\ref{cor:degree34} will deal with the remaining
degrees in Theorem~\ref{thm:combined32}.

\begin{theorem}\label{thm:last33}
Take \(X\) as in Theorem~\ref{thm:last32}, and put \(M=\Soc(X)\).
Then
\[
  \rad(X)=1,\qquad 10080<|X|<2^{84},\qquad
  M=S_1\times\cdots\times S_t,\quad 2\le t\le7.
\]
The quotient \(X/M\) is nontrivial and solvable. The possible
simple factors and upper bounds for their multiplicities are
\[
\begin{array}{c|l}
 \text{upper bound}&\text{simple factors}\\ \hline
 1&A_6,\ A_8,\ A_9,\ U_4(2),\ M_{11}\\
 2&A_5,\ L(8),\ L(11),\ L(13),\ L(17),\ U_3(3),\ L_3(3)\\
 3&L(7)\\
 4&A_7 .
\end{array}
\]
There are at most 767 possibilities for the isomorphism type of \(M\).
\end{theorem}

\begin{proof}
The product of all copies of a given simple group is normal
in \(X\). Apply Theorem~\ref{thm:powers33} to
\eqref{eq:twenty32}. In addition to the six types eliminated,
the theorem excludes the simultaneous occurrence of \(A_8,A_9\).
The previous power estimates in \texttt{several31.md} and
\texttt{permute26-powers.md} give the remaining multiplicity
bounds except at \(A_6\).

For this last bound we use a lifting argument that also excludes
two mixed products. Namely \(\EGZ(G/N)\) implies \(\EGZ(G)\)
for each normal subgroup \(N\) in the following table.
\[
\begin{array}{l|r|r|l}
 N&s=|N|&\sum(F+M_0-d)&\text{calculation}\\ \hline
 A_6^2&129600&128215&\texttt{a5-33-square.md}\\
 A_5^2\times A_6&1296000&1225780&\texttt{a5-33-triple.md}\\
 A_5^2\times L(7)&604800&603250&\texttt{a5-33-seven.md}
\end{array}
\]
To see the criterion, partition \(N\) into classes invariant
under conjugation by \(G\). For each class let more than \(F\)
terms in the class force an ordered identity of length \(d\).
On arbitrary terms of \(N\), let \(D\) terms force a nonempty
ordered identity of length divisible by \(d\), and \(R\) terms
such an identity of length at most \(M_0\). The calculations give
\(d\mid s,\ d\mid M_0,\ d<M_0\le s\), and, writing \(b=M_0-d\),
\[
          \sum(F+b)\le s,\qquad 2(F+D)+b\le s,\qquad 2R\le s .
\]
Only the first condition sums over the classes.

Put \(q=[G:N]\). Form \(s\) successive blocks of length \(2q-1\),
each labelled by an element of \(N\) obtained as a product of
\(q\) terms using the quotient hypothesis. Reserve \(F+b\) whole blocks whose labels
belong to the same class. Outside them take a longest selection
of product one and length divisible by \(dq\), possibly empty.
Fewer than \(D(2q-1)\) positions remain unused outside the reserve,
since otherwise we can insert a further multiple of \(dq\) after
conjugating unused terms by their selected suffixes. The length
is at least \(2sq-(F+b+D)(2q-1)\ge(s-b)q\).
While above \(sq\), delete a positive multiple of \(dq\) at most
\(M_0q\), using \(R\) labels on the selected positions after the
deletion transformation. The length stays at least \((s-b)q\).
Finally insert \(dq\) terms at a time using reserved blocks.
Each unused block undergoes a common conjugation, so its label
stays in the class. This proves the lifting assertion. Apply it
by minimality of \(X\), using only products of whole types.
Also exclude \(M=A_5^2\) by \texttt{direct30-socle.md}.

We describe the two further exclusions in the count.
Let \(V\) be the product of all types in \(M\) of real degree at
least seven. In the first test suppose \(|V|\ge5500\) and \(V\ne M\).
Then \(X/V\) is nonsolvable. If \(M\) satisfies the match bound
\((.337,.0145)\), the block argument in \(X/M\) gives
\((.674,.0145)\) in \(X\). Apply \eqref{eq:reserve33} to \(V\).

For the other test take two disjoint products of whole types
outside \(A_5,A_6\), each of order at least 2520. Their least
real degrees are at least six and the mixed real degree is at
least 30. Indeed complex degrees below six are three or five
and nonreal, and degree three occurs only on the \(L(7)\) side.
A mixed tensor involving one of them occurs with its distinct
conjugate. The proof of Theorem~\ref{thm:rawpair} can now be
used with a match bound \((.88,.047)\) in \(X\), supplied by
\((.44,.047)\) in \(M\).

Here are the changes, with details in \texttt{pair33.md}.
Take \(h=7\) and use 23 disjoint spans in each family. The
two reserved intervals have combined length at most
\((2/23+2/21)|X|\). The labelled intervals cover more than
\(1.812|X|\). In \eqref{eq:rawcost} use \(D=30\) and only
\(1\le j\le5\). On each label of weight \(\beta\) put
\(t'=t_I\) and \(j=\max(1,\lceil5t'/2\rceil)\). When \(|I|\ge j\), a division
into \(j\) nearly equal pieces gives one with product density at
most \(\beta/(1+30^{1-t'/j})<.12\).
The spare terms and the match bound give
\[
 \frac{|I|}{|X|}
 \le j\left(.047001+\frac{2\beta}{1+30^{1-t'/j}}\right)
 \le .047001+2\beta/31+.641t' .
\]
The inequality is immediate if \(|I|<j\). Summing gives at
most \(7(.047001)+17/93+2(.641)<1.795\), a contradiction.

For completeness, the matches in \(M\) are tested by splitting
\(M=H\times K\), \(k=|K|>1\). The factors in this calculation
need not be normal in \(X\). Let \(D_0\) be the product of the
input bounds for the coordinates of \(H\) with arbitrary integer
weights, allowing a first \(A_5\) coordinate to use weights one.
Put \(\rho=D_0/|H|\) and let \(P\) bound pairwise least common
multiples of element orders in \(K\). For a desired input
fraction \(I>\rho\) use
\[
 R=\max\{P,\lceil I(P-1)/(I-\rho)\rceil\},\qquad
 L=1+\lfloor(k-1)R/(R-P+1)\rfloor .
\]
After matching this \(A_5\) coordinate if present, a record with product \(w\)
in \(K\) and selected length \(b\) acts by \(v\mapsto u^{-b}vw\)
for target \(u\in K\). Each cycle has length at most \(P\).
A return through rank \(R\) costs at most \(L\) records.
Finish the other coordinates with their weights. This gives
input at most \(D_0L\le I|M|\) and rank at most \(D_0R\).

Use the data of \texttt{several33.md}, including the two
earlier tests of Theorem~\ref{thm:rawpair}. The integer
enumeration in \texttt{several33.py} leaves respectively
\(92,278,265,94,29,9\) multiplicity lists for \(t=2,\dots,7\)
and none for larger \(t\). The maximum of the automorphism
order bound occurs at \(A_5\times A_6\times A_7^4\times L(17)\).
Consequently
\[
 |X|\le|\Aut(M)|\le120\cdot1440\cdot5040^4\cdot4!\cdot4896
                   <2^{84}.
\]
\end{proof}

Write \(L(q)=\PSL_2(q)\) and put \(K=L(7)\). We separate the
cases in which a normal subgroup suffices by itself from those
in which we also need information about the quotient or the
centralizer.

\begin{theorem}\label{thm:families34}
Let \(N\trianglelefteq G\), with \(G\) finite.
\begin{enumerate}
\item The assertion \(\EGZ(G)\) holds if \(N\) has one of the forms
\[
 \begin{array}{c|l}
 v\ge1&M_{11}^v,\ L_3(3)^v\\
 v\ge2&U_3(3)^v\\
 v\ge4&A_7^v\\
 v\ge5&K^v .
 \end{array}
\]
\item If \(\EGZ(G/N)\) holds, then \(\EGZ(G)\) holds for
\(N\simeq A_7^2,A_7^3,K^3\) or \(K^4\).
\item If \(C_G(N)\) is solvable, then \(\EGZ(G)\) holds for
\(N\simeq A_5\times A_6,A_5\times K\) or \(K^2\).
\end{enumerate}
The action of \(G\) may permute isomorphic factors.
\end{theorem}

\begin{proof}
We give the reductions and the numerical bounds. The files cited
below in the electronic supplement contain the proofs of the
individual estimates and the programs for the finite checks.

\smallskip
\noindent\emph{The linear and unitary groups in dimension three.}
Put \(C=C_G(N)\) and \(X=G/C\). As \(N\) is centerless we
identify it with its image in \(X\). For \(L_3(3)\) use the
additional row of \texttt{reserve33.md} in \eqref{eq:reserve33},
and for \(U_3(3)\) use row 7. The parameters are
\[
\begin{array}{c|r|c}
 D&m_0&(I,J)\\ \hline
 12&2700&(.775,.049)\\
 7&5500&(.674,.0145).
\end{array}
\]
The real degrees are 12 and 7. For \(v\ge3\) use \texttt{permute26-powers.md}.

For a square it suffices to obtain \((I/2,J)\) in \(N\).
Indeed \(X/N\) embeds in \(C_2\wr C_2\). At index \(b=[X:N]\)
take \(b\) of every \(2b-1\) terms with product in \(N\) and
match the \(b\)-th power of the target. This gives \((I,J)\)
in \(X\). If \(C\) is solvable, apply the indicated row in \(X\)
and lift by Theorem~\ref{thm:solvable}. The only index above
six is eight, when the quotient has exponent four. Otherwise
\(G/N\) contains a copy of \(C\) and is nonsolvable. Apply
Lemma~\ref{lem:pull32} and use the row in \(G\).

For \(N=U_3(3)^2\) take \(H=(P:C_8)^2\) of index 784, where
\(P\) is the unitriangular subgroup of order 27. Its augmentation
ideal in characteristic three has ninth power zero. Indeed the
two generators modulo the center and a central generator have
weights \(1,1,2\) on subtracting one. Their differences from one
cube to zero and commuting the first two past one another does
not decrease weight. The largest weight of an ordered monomial
is eight. For an element order \(t\) in \(N\) let \(f,g\) be
its 3-part and 2-part, respectively. Passing through
\(P^2\times C_f\) in \(H\times C_t\) gives
\[
 D_o(H\times C_t)\le (16+f)(14+g)t/(fg)\le2618 .
\]
Here \(t\) is a least common multiple of two members of
\(\{1,2,3,4,6,7,8,12\}\). Use Lemma~\ref{lem:cosetshort}
with \(M=84,\ R=120\) and \(t\) the target order. The input
and rank are at most \(2540\cdot2618\) and \(120\cdot2618\),
within the required fractions of \(6048^2\). See
\texttt{reserve34.md}, Section 3.

For \(S=L_3(3)\), put \(s=5616\). In a weighted match the
exponent of the target is the sum of prescribed integer weights
on the selected terms. In a direct product, match one coordinate
in successive blocks, then match the other on the resulting
products with their selected lengths as weights. Both costs
multiply. We use the following bounds in numbers of terms from
\texttt{path34-l33.md}.
\[
\begin{array}{l|l|r|r}
 \text{group}&\text{match}&\text{input}&\text{rank}\\ \hline
 S&\text{ordinary}&3737&603\\
 S&\text{ordinary}&4448&548\\
 S&\text{weighted}&6217&421\\
 S&\text{weighted, target order different from 13}&2730&2730\\
 \Aut(S)&\text{ordinary}&8687&550
\end{array}
\]
For example, a target of order different from 13 fixes a point
of the projective plane.
The point stabilizer has a normal subgroup \(C_3^2:C_2\) with
quotient \(S_4\). A nonempty product in the stabilizer costs
13 terms by comparing prefix cosets. On the resulting records
a weighted match in \(S_4\) costs 15, and a return under the
induced permutations of \(C_3^2:C_2\) costs 14, giving 2730.
For the second ordinary bound one uses 72 blocks of 55 terms.
At target order 13, either thirteen blocks give returns of
length at most 24, or 60 blocks give growth
\(a\mapsto a+\lceil a(s-a)/55000\rceil\) at cost one per block.
In the former case compare prefix lengths modulo 13. In the
latter use 245 and 243 optional terms at the ends. The same
growth holds at the smaller target orders with at most seven
exceptional blocks, now allowing returns through length 54.

In the square take the second and fourth rows when possible.
If both targets have order 13, use the product of two subgroups
\(C_{13}:C_3\) containing them. In each coordinate successively
a product in this subgroup costs 164 terms at rank 96 by the
proof of Lemma~\ref{lem:cosetshort}. Five records suffice to
reach \(C_{13}^2\), where after subtracting the targets with
their weights, 25 suffice. Thus the two pairs of costs are
\[
  (4448\cdot2730,548\cdot2730),\qquad
  (125\cdot164^2,125\cdot96^2).
\]
Both fit \((I/2,J)\) relative to \(s^2\).

For one copy of \(S\) a solvable centralizer is covered by
Theorem~\ref{thm:almost32}. Otherwise, if \(X=\Aut(S)\), use
the last row and Lemma~\ref{lem:pull32}. This leaves \(X=S\),
when \(G=S\times C\).

\smallskip
\noindent\emph{Two direct product calculations.}
Write \(G=S\times C\) with \(S=L_3(3)\) or \(M_{11}\). The
Mathieu group has trivial outer automorphism group, so this
also treats any normal copy of \(M_{11}\). Higher powers of
\(M_{11}\) follow from Theorem~\ref{thm:powers33}. By solvable
lifting and the simple group case we may assume \(\rad(C)=1\)
and \(C\ne1\). Write \(k=|C|\).

For \(M_{11}\) the sufficient match bound is \((.694,.0546)\).
We adapt the three-set argument following
\eqref{eq:reserve33} as in \texttt{m11-34-main.md}.
The density is \(a=.306\). With \(x\) the largest of the
three maximum fiber densities, \eqref{eq:mix} suffices for
\(x\ge.343\). For \(a\le x\le.343\) the top singular space
in the correlation estimate has dimension 10 or 11, since
\(R(x)^2R(2a-x)<12\), where \(R(u)=1/u-1\). In each of these
modules the invariant cubic is unique up to scale. The three
correlations exceed .925 and the third moments are positive,
contradicting the sign of their product. In the length estimate
a full label is divided into pieces of length
\(\lfloor(2|G|-1)/3\rfloor\) and a remainder. On each whole
piece the two halves give credit at least
\(\min\{1+f(.137),2f(.274)\}>1\), where
\(f(u)=\max\{0,\log_{10}(10u/(1-u))\}\) for \(0<u\le1/2\).
Indeed if neither half has credit one, use convexity in the
two projected support fractions, whose sum is at most one.
Thus there is at most one whole piece. The total length bound
in Section 2 of that file is then below \(1.93|G|\), whereas
the labelled length exceeds \(1.93|G|\).

Put \(P(C)=\max_{u,v\in C}\lcm(\ord(u),\ord(v))\). For
\(P(C)\le k/h\) we use the ordinary costs in \(S\) and the
weighted costs in \(C\) given below.
\[
\begin{array}{c|r|c|c}
 S&h&\text{ordinary}&\text{weighted}\\ \hline
 L_3(3)&16&(3737,603)&(912k/787,.456k)\\
 M_{11}&12&(4603,720)&(1.19k,.6k)
\end{array}
\]
In the second row a target in \(M_{11}\) of order eleven
instead uses \((5496,427)\) followed by \((k,k)\).
For these two Mathieu group estimates see
\texttt{m11-34-match.md}. At order eleven one tracks growth on
individual orbits of \(C_{11}\times H\), where \(C_{11}\) acts
by powers of the target on the left and \(H\), of order 360 or
660, acts on the right.
For \(C\), read the records from the right. A record with product
\(w\) and weight \(j\) acts by \(v\mapsto y^jvw^{-1}\) for target
\(y\). Each cycle has length at most \(P(C)\), so at rank \(B\)
the proof of Lemma~\ref{lem:cosetshort} gives the input
\(1+\lfloor(k-1)B/(B-P(C)+1)\rfloor\). Taking the integer part
of the displayed rank gives the stated bounds. Multiplication
now gives the required fractions in \(G\).

If \(P(C)>k/h\), the order estimates in
\texttt{path34-l33.md} and \texttt{m11-34-main.md} leave
\(\Soc(C)\) simple of type
\[
                  A_5,\ K,\ L(8),\ L(11),\ L(13),
\]
with \(L(13)\) needed only for \(h=16\). Indeed \(P(C)/k\)
cannot increase on passing from the socle to \(C\), by raising
both elements to the index. On a direct product the ratio is
at most the product of the ratios, each at most \(1/4\) for a
nonabelian simple group. Now \(C\) is almost simple. If it is
simple use the perfect group result, and for the last three
types otherwise use the prime-index result of
Section~\ref{sec:matches} on \(S\times\Soc(C)\).
For \(C=S_5,\mathrm{PGL}_2(7)\), respectively, the weighted
bounds \((142,72),(399,201)\) still give the Mathieu group row.
For \(L_3(3)\) take \(C\) first with ordinary bounds
\((69,69),(235,219)\), respectively, followed by the weighted
bound \((6217,421)\) in \(L_3(3)\). This completes the two
direct product calculations.

\smallskip
\noindent\emph{Powers of \(A_7\) and \(K\).}
For \(K^v\) with \(v\ge4\) use \texttt{permute25-line.md},
which requires \(\EGZ(G/N)\) at \(v=4\). For \(A_7^4\) the
calculation in \texttt{a7-34.md} gives
\[
       \Eo_{529200}(A_7^4)\le11473795984728<2520^4/3 .
\]
The length is divisible by 420 and twice the length divides
\(2520^4\). Fixing the other coordinates in \(A_7^v\) by
pigeonholing multiplies the input by at most \(2520^{v-4}\).
Apply Lemma~\ref{lem:lift}.

For the remaining powers in (2) use the reserve criterion
in the proof of Theorem~\ref{thm:last33}. In its notation put
\(b=M_0-d\). The three quantities to be compared with \(|N|\)
are as follows.
\[
\begin{array}{c|r|r|r|r}
 N&|N|&\sum(F+b)&\max(2(F+D)+b)&\max 2R\\ \hline
 A_7^2&6350400&6303734&6327120&6133124\\
 A_7^3&16003008000&13668137727&5669412208&9777927550\\
 K^3&4741632&4607165&3691974&3570430
\end{array}
\]
The calculations are in \texttt{a7-34-square.md},
\texttt{a7-34.md} and \texttt{l7-34-cube.md}. Group positions
by the orders of the coordinates, combining all permutations
of a given type to ensure invariance under \(G\). For example,
the cover of \(K\) uses seven copies of \(A_4\) for orders
\(1,2,3\), then 21 cyclic groups of order four and eight of
order seven. In the cube the resulting classes have step 168.
For \(A_7^3\) use step 2520, and in \(A_7^2\) use 420 and 1260.

One estimate for the square illustrates the use of incidences.
On \(A_4\times C_3\) give weight two to \(C_2^2\times C_3\)
and one to its complement. Total weight 34 forces an ordered
return of length six by the finite check in
\texttt{a7-34-square.cs}. The check can restrict the shortest
prefix of weight at least 16 to at most 18 three-term products.
Indeed this prefix and the corresponding suffix are disjoint,
and their three-term product sets, with the second inverted,
must be disjoint under avoidance. Reverse and invert if needed.
Among the 35 subgroups obtained by choosing a triple in seven
points, each element of order \(1,2,3\) or 6 contributes total
weight at least two. Thus more than \(\lfloor35\cdot33/2\rfloor
=577\) such terms give six. Together with the other order classes
this gives \(\Eo_d(A_7)\le d+3487\) for \(420\mid d\), and hence
in the square
\[
       D=(d+3487)356,\qquad R=(d+3487)646,\qquad M_0=99d .
\]
Here one first selects \(d\) in the first coordinate of each
block, then takes a return in the second, of length at most
99 when using \(R\).

\smallskip
\noindent\emph{Solvable centralizer.}
For (3) pass to the conjugation image by
Theorem~\ref{thm:solvable} and again denote the group by \(G\).
Write \(Q=G/N\), \(q=|Q|\). For \(N=A_5\times A_6\) it suffices
in fact that \(\Eo_a(Q)\le3q/2\) for some \(a\mid q\).
Use blocks of length \(\Eo_a(Q)\) labelled by products of \(a\)
terms in the reserve criterion. With \(s=|N|\) the tests become
\[
       3\sum(F+b)<4s,\qquad 3(F+b+D)\le2s,\qquad 3R\le2s .
\]
The first supplies the blocks, the second leaves a longest
selection outside the reserve of length at least \(sq\) divisible
by \(ad\), and the third permits deletion down to
\([sq-ab,sq]\). Insert \(d\) labels at a time to finish.
In \texttt{mix-34-six.md} the five classes at \(d=60\) give
\(\sum(F+b)=27798,\ \max(F+b+D)=13990,\ R=14196\), as required
for \(s=21600\). Here \(Q\le C_2^3\), so one may use \(a=q\)
since \(\Eo_q(Q)\le q+\log_2 q\le3q/2\).

For \(A_5\times K\) and \(K^2\) the respective outer groups
are \(C_2^2\) and \(C_2\wr C_2\). The case \(Q=1\) follows by
perfectness. For the other cases use \texttt{mix-34-seven.md}
and \texttt{l7-34-square.md}. In a coset interchanging the two
copies of \(K\), write a term as \((x,y)\tau\) with \(\tau\)
the interchange. Choose a subgroup \(H\le\mathrm{PGL}_2(7)\)
covering \(xy\) and fix the coset \((H\cap K)x=(H\cap K)z\).
Conjugation by \((1,z)\) gives \((xz^{-1},zy)\tau\), so pairs
of these terms have product in \(H^2\). This supplies the
additional exact lengths needed in the interchanging cosets.

In each group partition the alphabet into invariant classes
with exact lengths \(d\) and thresholds \(F_d\). From \(k_d\)
terms of one class one can insert any multiple of \(d\) through
\(S_d=d\max(0,\lceil(k_d-F_d)/d\rceil)\). In particular
\(\sum S_d\ge2|G|-1-\sum F_d\). For two classes, with
\(g=\gcd(d,e)\) and \(c=\lcm(d,e)-d-e+g\), the sums of the
two progressions contain every multiple of \(g\) between \(c\)
and \(S_d+S_e-c\) once each progression spans the residues of
its step modulo \(\lcm(d,e)\). The cited calculations bound
the total supply under avoidance by fixing a largest \(S_d\)
and testing each other class against it. In the four extensions
of \(A_5\times K\) the lower bound exceeds this upper bound by
at least 564. In the seven cases for \(K^2\) the difference is
at least 13657. This proves (3).
\end{proof}

\begin{corollary}\label{cor:socles34}
If \(\Soc(G)\) is isomorphic to \(A_5\times A_6\),
\(A_5\times L(7)\) or \(L(7)^2\), then \(\EGZ(G)\) holds.
\end{corollary}

\begin{proof}
The centralizer of this socle meets it trivially. If nontrivial
it would contain a minimal normal subgroup of \(G\), contrary
to the definition of the socle. Apply Theorem~\ref{thm:families34}(3).
\end{proof}

\begin{corollary}\label{cor:degree34}
Let \(S\) be nonabelian simple, \(r(S)\ge10\) and
\(S\not\simeq L(11)\). If \(G\) has a normal subgroup \(S^v\),
\(v\ge1\), then \(\EGZ(G)\) holds.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:powers33} for \(r(S)\ge13\).
The remaining entries of the small degree tables
\cite{HM,HMcor} are as follows, with details in
\texttt{simple-remaining.md} and \texttt{degree12-structure.md}.
\[
 \begin{array}{c|l}
 r(S)& S\\ \hline
 10&A_{11},\ M_{11},\ L(11)\\
 11&A_{12},\ M_{12}\\
 12&A_{13},\ L_3(3)
 \end{array}
\]
Apply Theorem~\ref{thm:unrestricted} to the alternating groups,
Theorem~\ref{thm:powers33} to \(M_{12}\), and
Theorem~\ref{thm:families34} to \(M_{11}\) and \(L_3(3)\).
Together with the results on perfect and almost simple groups
this proves Theorem~\ref{thm:combined32}.
\end{proof}

We can now list the possible socles of a least failing quotient.

\begin{theorem}\label{thm:last34}
Suppose that \(\EGZ(G)\) fails. Among the quotients of \(G\)
for which it fails, let \(X\) have least order. Then
\[
   \rad(X)=1,\qquad 10080<|X|\le104704524288<2^{37}.
\]
Write \(M=\Soc(X)\). We have \(M\le X\le\Aut(M)\) and \(X/M\)
is nontrivial and solvable. The group \(M\) is a direct product
of two or three nonabelian simple groups. The possible factors
and their multiplicity bounds are
\[
\begin{array}{c|l}
 \text{upper bound}&\text{simple factors}\\ \hline
 1&A_6,\ A_7,\ A_8,\ A_9,\ U_3(3),\ U_4(2)\\
 2&A_5,\ L(7),\ L(8),\ L(11),\ L(13),\ L(17).
\end{array}
\]
There are at most 54 isomorphism types of \(M\) with two
factors and at most 54 with three.
\end{theorem}

To shorten a match we first match in a conjugation image.
We then use the element orders of the other factors to limit
the number of selected terms. This permits a small bound on
the selected length even when the conjugation image supplies
only a bound on the input.

\begin{lemma}\label{lem:cent34}
Let \(M=N\times K\le X\le\Aut(M)\), with \(M\) a direct product
of nonabelian simple groups identified with its inner automorphisms.
Suppose \(N,K\) are normal in \(X\). Write
\[
 C=C_X(N),\quad D=|C|,\quad H=X/C,\quad
 k=|K|>1,\quad P\ge \max_{a,b\in K}\lcm(\ord(a),\ord(b)).
\]
Fix \(y\in X\). Suppose there is a match bound
\((\rho,\sigma)\) for \(yC\) in \(H\) such that, at every
selected length \(j\) used, \(y^{jc}\) acts on \(K\) as some
element of \(C\), for a fixed positive integer \(c\).
Then \((I,J)\) is a match bound for \(y\) in \(X\) if
\begin{equation}\label{eq:cent34}
            \rho<I,\qquad \sigma IcP\le J(I-\rho)k .
\end{equation}
\end{lemma}

\begin{proof}
Take matches on successive blocks in projection to \(H\).
A lifted product \(w\) of length \(j\) belongs to \(y^jC\),
so \(v\mapsto y^{-j}vw\) permutes \(C\).
Its cycle at 1 has length at most \(T=c(D/k)P\).
Indeed \(w\) and \(y^j\) act alike on \(N\), and their \(c\)-th
powers act on \(K\) through \(C\). Raising both further to
\(D/k\) makes the actions on \(K\) inner, since \(K\le C\)
and \(C\) acts faithfully on \(K\). The least common multiple
of the two resulting orders in \(K\) is at most \(P\).
After this last powering the actions on both factors agree,
so the resulting elements of \(X\) are equal.

Take \(R=\lfloor JD/\sigma\rfloor\).
By \eqref{eq:cent34}, \(T\le JD(I-\rho)/(\sigma I)\).
Thus \(R\ge T\) and \(R-T+1\ge R\rho/I\).
By the permutation argument of Lemma~\ref{lem:cosetshort}
a nonempty selection of at most \(R\) of
\[
          1+\left\lfloor\frac{(D-1)R}{R-T+1}\right\rfloor
             \le DI/\rho
\]
records returns 1 to itself. Expanding gives a product equal
to \(y\) raised to the total selected length. The input is at most
\(DI|H|\) and the selected length at most \(R\sigma|H|\),
as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:last34}]
We start with the lists of Theorem~\ref{thm:last33}.
Every proper quotient of \(X\) satisfies the conjecture.
Taking \(N\) to be a whole type in Theorem~\ref{thm:families34}
gives the displayed multiplicity bounds. Use
Corollary~\ref{cor:socles34} to remove three further socles.

\smallskip
\noindent\emph{Testing matches.}
For a desired bound \((I,J)\) in \(X\) we may use
\((I/2,J)\) in \(M\) as in Theorem~\ref{thm:last33},
or apply Lemma~\ref{lem:cent34} with the following parameters.
Here \(N\) is one whole type and \(K\) its complement.
\[
\begin{array}{c|c|c|c}
 N &\rho&\sigma&c\\ \hline
 A_5& (3/2)\sigma&23/60&1\\
 A_5^2& (15/8)\sigma&920/3600&1\\
 A_6,\ L(7),\ A_7&2/3&2/3&2\\
 U_4(2)\ \text{inner}&1/2&1/2&1\\
 U_4(2)\ \text{outer}&(3/2)\sigma&375/960&1\\
 L(8)&2/3&2/3&1
\end{array}
\]
The two unitary rows apply according to the target in \(H\).
We give the reasons for these choices. See
\texttt{several34.md}, Sections 3 and 4, for the details.

If a target lies in a subgroup, any weighted match bound
in the subgroup holds with the same input fraction in the
whole group, allowing the rank fraction to equal the input
fraction. Indeed on successive blocks of length the index,
use prefix cosets to obtain products in the subgroup.
Keep the sum of the weights in each such selection.

For the first two rows write \(b=[H:N]\le2,8\), respectively.
Take \(b\) terms with product in \(N\) from each \(2b-1\)
and match the \(b\)-th power of the target. In the square,
if one coordinate of the target has order at most three,
use 23 in the other coordinate first, then 40 with arbitrary
weights. The latter bound follows at order three by using
eight in \(A_4\), and at orders dividing two by \(2\cdot15\).
If both orders are five, first take an ordered identity of
length divisible by five in 36 terms in one coordinate, then
an ordinary return in 15 such products in the other.

The weighted bounds in \(A_4\) at a three-cycle and in the
dihedral groups of orders 12 and 20 at generators of their
rotations are \(8,8,12\), respectively. In \texttt{tags34.py}
start with the state \(\{1\}\) and update \(A\) by adjoining
\(x^{-t}Aw\) for every possible letter \(w\) and weight \(t\)
modulo the order of the fixed target \(x\). Discard the
transition if the new translate contains 1. Each update
increases the size, so one may discard a state when the
remaining number of updates exceeds the number of missing
elements. No state survives to the asserted length.

For the third row we use the inner bounds from the proof of
Theorem~\ref{thm:last33}. For an outer target of 2-power order
take a Sylow 2-subgroup in the extension generated by the
target and \(N\). It is nonabelian of order 16. Its binary
augmentation ideal has tenth power zero, by passing to the
quotient by a central involution. If the augmentation ideal
has zero \(h\)-th power, then \(h\) terms suffice even with
arbitrary weights. Indeed on the group algebra the operator
\(v\mapsto v-x^{-t}vw\) takes every ideal power into the next,
and the all-empty choice must cancel in the identity coefficient.
At orders six and ten use the two dihedral bounds. At order
twelve in \(S_7\) use the product of a dihedral group of order
eight and \(C_3\), with weighted cost \(5\cdot3\).
The outer groups have exponent dividing two.

For the unitary outer row take two of each three terms in
projection to \(H/N\) with product one and match the square
of the target, of order at most six. At orders through five
use the subgroup of order 960 with ordinary cost 75, and
at six use \(3^3:S_4\) with an extra tag in \(C_6\). The
normal \(C_3^4\) costs nine and the quotient \(S_4\times C_2\)
costs twelve, giving ratio \(108/648\).

At \(L(8)\) the outer group has order three and
\(|\Aut(K)/K|\) is a power of two. Hence \(X\) and \(C\)
have the same image on \(K\). For an inner target use the
torus and point stabilizer estimates of \texttt{psl8-coset.md}
and \texttt{psl8-borel.md}, or \(C_2^3\) at order two.
An outer target has order three, six or nine. At orders three
and nine the Sylow 3-subgroup has order 27 and augmentation
bound 15. At six it lies in \(C_2\times A_4\) with second
component of order three, giving ratio \(16/24\).

\smallskip
\noindent\emph{From matches to ordered products.}
We use the following refinements of the interval estimates.
First suppose \(Y\trianglelefteq X\) with \(Q=X/Y\)
nonsolvable. Write \(m=|Y|\) and \(q=|Q|\).
The following rows suffice, in each case with \(4\mid m\).
\[
\begin{array}{c|c|c}
 Y & (I,J)&\text{additional conditions}\\ \hline
 A_7,\ U_4(2)&(.670,.006)&\\
 r(Y)\ge7 &(.674,.0145)&
 m\ge504,\quad 72\max_{a\in Q}\ord(a)\le q\ \text{if }m<1092
\end{array}
\]
For the first row use the three-set estimate at density .33
of \texttt{a7-34-range.md} or \texttt{u42-33.md}. For the
second use density .326 as in the argument following \eqref{eq:reserve33}.
One set must map onto \(Q\). The details of the interval
lengths and their numerical verification are in
\texttt{reserve34.md}. For instance, when \(504\le m<1092\),
put \(A=\lfloor q/11\rfloor\) and use blocks of length
\[
               q/2+A+\max_{a\in Q}\ord(a)-1 .
\]
If a block misses the projected identity at rank \(q/2\),
every rank between \(A\) and the block length minus \(A\)
has more than \(A\) products in \(Q\), by the extension of
the interval of return lengths. After accounting for the
discrepancies with the odd positions, more than 140 such
blocks remain. The shortest of seven disjoint spans of twenty
blocks costs at most \(2|X|/7\) positions. In both rows the
labelled length exceeds \(1.69|X|\) and the upper bound from
the three-set estimate and \eqref{eq:rawcost} is below
\(1.66|X|\).

Apply the first row whenever its type is present and its
match test succeeds. For the second row let \(Y\) be the
product of all the types of real degree at least seven,
requiring \(1<|Y|<|M|\). At \(m<1092\) require at least two
factors outside \(Y\). Each has maximum element order at most
one twelfth of its order. These ratios multiply as upper bounds
on a direct product and cannot increase on passing from
\(M/Y\) to \(X/Y\), by raising elements to the index.

Next take two disjoint products of whole types other than
\(A_5,A_6\), of orders \(v\ge504\), \(w\ge2520\).
The mixed degree is at least 30 by the proof of
Theorem~\ref{thm:last33}. Use the match bound \((.90,.031)\)
for \(v<2520\) and \((.90,.0473)\) otherwise. The calculation
in \texttt{pair34.md} uses circular spans of successive bad
blocks. For the smaller range it needs the group \(Z\) of order
\(w\) to have no nontrivial action on seven points or to
satisfy \(3\exp(Z)\mid w\). This holds by the real degree
bound for \(r(Z)\ge7\), and by the exponent bound otherwise.
Indeed each simple order is divisible by three, and the only
single factors of real degree six reaching 2520 are \(A_7\)
and \(U_4(2)\), with exponents dividing 420 and 180.

\smallskip
\noindent\emph{The last two four-factor cases.}
After these tests the only lists of length at least four are
\(A_5\times B\times L(7)^2\), with \(B=A_5,A_6\).
Use the reserve criterion of Theorem~\ref{thm:last33}
with the four classes of \texttt{four34.md}, of steps
\(420,420,720,1260\). For orders \(1,2,3\) use covers by
\(A_4\), and otherwise cyclic covers. In a cyclic group of
order four encode the generators \(1+2b\) by the bit \(b\),
requiring the length to be divisible by four. This reduces
the cover calculation to products of \(A_4\) and elementary
abelian groups. For unrestricted terms take a return of
length \(d\) in one coordinate of order \(a\) by
Theorem~\ref{thm:multiple}, using \(A_5\) for \(d=720\)
and \(L(7)\) otherwise. In each remaining coordinate take
an ordinary return on successive records. If the product of
the latter three costs is \(z\), we may take
\(D=R=(d+a-1)z\) and \(M_0=dz\). With \(b=M_0-d\) we obtain
\[
\begin{array}{c|r|r|r|r}
 B& |M| & \sum(F+b)&\max(2(F+D)+b)&\max 2R\\ \hline
 A_5&101606400&94073461&79935770&25449930\\
 A_6&609638400&548506643&551033054&113676354
\end{array}
\]
This excludes both lists since \(\EGZ(X/M)\) holds.

The enumeration in \texttt{several34.py} starts with 767 lists.
After the successive exclusions the numbers remaining are
\[
                  408,\quad 405,\quad 315,\quad 179,\quad 110,\quad 108 .
\]
The last 108 split equally between pairs and triples.
The largest automorphism group order on these lists occurs
for \(L(13)\times L(17)^2\). Thus
\[
              |X|\le|\Aut(M)|\le2184\cdot4896^2\cdot2
                      =104704524288<2^{37}.
\]
This completes the proof.
\end{proof}

The list counts socles. Each still allows a choice of the
subgroup \(X/M\) of \(\Aut(M)/M\). We first reduce the
list to twelve pairs and then treat their extensions in
Section~\ref{sec:final}.

The following two tables list the 108 possibilities for the socle.
Each row gives the groups \(B\times S\) obtained by choosing one
entry in each column. The first table lists the 54 pairs and
the second the 54 triples. In these tables alone write \(L_q=\PSL_2(q)\) and
\(U_d(q)=\mathrm{PSU}_d(q)\).
\begingroup
\small
\renewcommand{\arraystretch}{1.12}
\[
\begin{array}{l|l}
 B & S\\ \hline
 A_5 & A_7,\ U_4(2),\ L_{8},\ L_{11},\ L_{13},\ U_3(3),\ L_{17} \\
 A_6 & L_{7},\ A_7,\ U_4(2),\ L_{8},\ L_{11},\ L_{13},\ U_3(3),\ A_8,\ A_9,\ L_{17} \\
 L_{7} & A_7,\ U_4(2),\ L_{8},\ L_{11},\ L_{13},\ U_3(3),\ A_8,\ A_9,\ L_{17} \\
 A_7,\ L_{8} & L_{8},\ L_{11},\ L_{13},\ U_3(3),\ L_{17} \\
 U_4(2) & L_{11},\ L_{13},\ L_{17} \\
 L_{11} & L_{11},\ L_{13},\ U_3(3),\ A_8,\ A_9,\ L_{17} \\
 L_{13} & L_{13},\ U_3(3),\ A_8,\ A_9,\ L_{17} \\
 U_3(3),\ A_8,\ A_9 & L_{17} \\
 L_{17} & L_{17} \\
\end{array}
\]
\[
\begin{array}{l|l}
 B & S\\ \hline
 A_5^2 & A_7,\ L_{8},\ L_{11},\ L_{13},\ U_3(3),\ L_{17} \\
 A_5\times A_6 & L_{7},\ L_{8} \\
 A_5\times L_{7} & L_{7},\ L_{11},\ L_{13},\ L_{17} \\
 A_5\times L_{8} & L_{11},\ L_{17} \\
 A_5\times L_{11},\ A_6\times L_{13},\ L_{11}^2 & L_{13},\ L_{17} \\
 L_{11}\times L_{13} & L_{13},\ L_{17} \\
 A_6\times L_{7} & L_{7},\ A_7,\ L_{8},\ L_{11},\ L_{13},\ U_3(3),\ L_{17} \\
 A_6\times L_{8} & L_{8},\ L_{11},\ L_{13},\ L_{17} \\
 A_6\times L_{11},\ L_{7}\times L_{11},\ L_{8}^2 & L_{11},\ L_{13},\ L_{17} \\
 A_6\times L_{17},\ L_{7}\times L_{17},\ L_{11}\times L_{17} & L_{17} \\
 L_{13}^2,\ L_{13}\times L_{17} & L_{17} \\
 L_{7}^2 & L_{11},\ L_{13},\ U_3(3),\ L_{17} \\
 L_{7}\times L_{8} & L_{8},\ L_{11} \\
 L_{7}\times L_{13} & L_{13} \\
\end{array}
\]
\endgroup

Continue with a least failing quotient \(X\) as in
Theorem~\ref{thm:last34}, and put \(M=\Soc(X)\), \(Q=X/M\),
\(m=|M|\), \(q=|Q|\), \(n=|X|\).
Write
\[
 L(t)=\PSL_2(t),\quad U_d(t)=\mathrm{PSU}_d(t),\quad
 \mathcal L=\{L(8),L(11),L(13),L(17)\}.
\]
The proofs in the electronic supplement will be specified by
filename. All choices there, including choices in a quotient,
retain the original order.

\begin{proposition}\label{prop:12}
The only remaining possibilities for \(M\) have the form \(S\times T\)
with the following choices.
\[
\begin{array}{c|l|r|r}
 S&T&\text{socles}&\text{groups}\\ \hline
 A_5&A_7&1&4\\
 A_6& L(7), A_7, L(8), L(11), L(13), L(17)&6&84\\
 L(7)& A_7, L(8), L(11), L(13), L(17)&5&19
\end{array}
\]
For each such pair \(X\) is the full inverse image of a nontrivial
subgroup of \(\operatorname{Out}(S)\times\operatorname{Out}(T)\)
in \(\Aut(S)\times\Aut(T)\).
\end{proposition}

We describe a common step in removing cases from the two
tables following Theorem~\ref{thm:last34}. The detailed constructions and
integer comparisons are in \texttt{three35.md} and the files below.
Let \(M=Y_1\times\cdots\times Y_b\), where each \(Y_i\) is normal
in \(X\) and \(b=2\) or \(3\). A reserved interval for \(Y_i\) has
a prescribed rank. Over a given element of \(Q\) its products of
that rank give every lift in
\(X/\prod_{j\ne i}Y_j\). The other coordinates of these products
can depend on the value prescribed in \(Y_i\).

For instance put \(y=|Y_i|\) and \(k=m/y\). Suppose
\(p\exp(Y_i)\mid y\), \(p\ge2\), and \(h\ge2p\).
In the quotient of order \(yq\) use
\[
 a=yq/p,\quad l=a+\lfloor yq/h\rfloor,\quad
 C=\lfloor(2n-1)/l\rfloor-(p+1)k+2 .
\]
At least \(C\) of the successive disjoint intervals of length \(l\)
omit the identity at rank \(a\) in this quotient. Indeed, otherwise
\((p+1)k-1\) projected identities yield that many products in
the kernel of order \(k\). By Theorem~\ref{thm:multiple} one can
take \(pk\) of them, giving length \(apk=n\).
In each interval omitting the identity, the rank bound of
Section~\ref{sec:lengths} gives more than \(yq/h\) products.
In the applications \(a\) is a multiple of \(q\) at least \(2q\)
and \(l-a\ge q-1\), so one can first prescribe product one in \(Q\).
Normalize the resulting sets by these choices. Across \(2h-2\)
such intervals, fixing intermediate selections and conjugating as in
Section~\ref{sec:powers}, the product contains a subgroup of
index less than \(h\). When the coset action is trivial on \(Y_i\)
this supplies all the required lifts. For the smaller coordinates
\(A_5,A_6\) the supplement also gives a construction in the
conjugation image, using \texttt{s5-35.md} for one of the ranks.

Choose disjoint reserves. The first may allow all images in a
subgroup of index at most \(B\) in \(Q\). On each of the others
prescribe the identity of \(Q\). Concatenate the gaps and balance
the remaining rank. In the partition of Section~\ref{sec:powers}
each additional reserve with projected value one introduces at most
one further terminal interval, since the set of attainable images
can be carried unchanged across it. Thus the number of labelled
intervals is at most \(B+b-1\), and the sum of their normalized
labels is at most \(b+1-1/B\).

After correcting the product in \(Q\), on reserve \(i\) choose a
representative for each value of coordinate \(i\), with equal
weights. Moving fixed factors past the choices preserves this
uniform marginal. The convolution on \(M\) annihilates the space
of mean-zero functions of coordinate \(i\) alone. All the other
convolution operators preserve this space. Consequently it suffices
to estimate the trace on the sum of the irreducibles nontrivial on
at least two coordinates. Even for \(b=3\) the degree estimate
must hold for constituents supported on just two coordinates.
For \(A_5\times A_6\) a degree 15 can occur. The use of 18 in
the estimates of \texttt{three35.md} here is justified by the
third-moment bound of \texttt{path28-wider.md}, with the relevant
densities cut down to at most \(1/4\).

For clarity, let \(U\) bound the fraction of \(n\) used by the
reserves and \(E\) bound twice the discrepancy count divided by
\(n\). In the applications of this partition with \(m\ge m_0\) put
\[
 A=2-U-E-4/m_0,\qquad h_0=J+1/m_0,\qquad
 g(v)=(1+D^{1-v})^{-1},
\]
where \(D\) is the parameter in the trace estimate and \(J\) the
rank fraction in the match bound. The labelled intervals have
total length greater than \(An\). As in Section~\ref{sec:powers},
the trace estimate bounds the sum of the interval costs \(t\)
by two. With normalized label \(\beta\) choose
\(j=\max(1,\lceil t/\alpha\rceil)\) nearly equal parts. The
small-set estimate, with the indicated match bound, gives a
normalized length at most
\[
 j(h_0+2\beta g(t/j))\le h_0+\frac{2\beta}{D+1}+\gamma t,
 \qquad
 2\gamma=A-(B+b-1)h_0-\frac{2(b+1-1/B)}{D+1}.
\]
The last inequality is tested at \(\beta=0,1\) and at the
endpoints for \(t\) on each range of \(j\), by convexity.
Summation gives at most \(A\), a contradiction. The individual
proofs specify the choice of parameters, the bounds for matches
and the modifications when fewer coordinates are reserved.

\begin{proof}[Proof of Proposition~\ref{prop:12}]
From the two tables following Theorem~\ref{thm:last34} we obtain
disjoint lists. The last column gives the corresponding proofs in
the electronic supplement. The terminology of a repeated factor
refers to multiplicity in the socle, regardless of the action on
the copies.
\[
\begin{array}{l|r|l}
\text{Triples}&\text{number}&\text{proof}\\ \hline
\text{At least one of }A_5,A_6,L(7),\ \text{none of these repeated}
 &32&\texttt{three35.md}\\
\text{All in }\mathcal L&10&\texttt{lines35.md}\\
 A_5^2\times T&6&\texttt{pair35-five.md}\\
 L(7)^2\times L(p),\ p=11,13,17&3&\texttt{lines35-seven.md}\\
 L(7)^2\times U_3(3)&1&\texttt{pair35-unitary.md}\\
 L(7)^2\times A_6&1&\texttt{pair35-six.md}\\
 L(7)^2\times A_5&1&\texttt{last35.md}
\end{array}
\]
In the first row all 153 combinations of a socle and a possible
nontrivial quotient order are included. In the last row an action
interchanging the two copies of \(L(7)\) forces dimension at least
twelve for a real representation of \(X\) nontrivial on their
product. This supplies the three-set estimate used there.
The counts sum to 54. For pairs we exclude the following 42 entries.
\[
\begin{array}{l|r|l}
\text{Pairs}&\text{number}&\text{proof}\\ \hline
\text{A factor } A_8\text{ or }U_3(3)&13&\texttt{larger35.md}\\
\text{A factor } A_9\text{ or }U_4(2)&11&\texttt{high35.md}\\
\text{Two distinct members of }\mathcal L&6&\texttt{distinct35.md}\\
L(8)^2,\ L(11)^2&2&\texttt{eight35.md},\ \texttt{eleven35.md}\\
L(13)^2,\ L(17)^2&2&\texttt{squares35.md}\\
A_5\times L(8)&1&\texttt{path35-eight.md}\\
A_5\times L(p),\ p=11,13&2&\texttt{path35-lines.md}\\
A_5\times L(17)&1&\texttt{path35-seventeen.md}\\
A_7\times T,\ T\in\mathcal L&4&\texttt{seven35.md}
\end{array}
\]
The square arguments allow interchanges. In the distinct pairs both
simple factors are normal. For \(A_5\times T\) with \(T\in\mathcal L\)
we use the progressions of attainable lengths developed in
Section~\ref{sec:final}. The partition of the two tables can
also be checked
by \texttt{several35.py}.

The twelve pairs left are precisely those in the proposition.
Since \(S,T\) are nonisomorphic simple groups,
\(\Aut(M)=\Aut(S)\times\Aut(T)\). The kernel of the map to the
outer group is \(M\), so the correspondence theorem gives the
full inverse images asserted, without any splitting assumption.
The outer groups of \(A_6\) and \(L(8)\) are \(C_2^2\) and
\(C_3\), respectively. The others are \(C_2\).
For five pairs the product of outer groups is \(C_2^2\), with
four nontrivial subgroups. For five more it is \(C_2^3\), with
seven lines, seven planes and the full group. Finally \(C_6\)
has three nontrivial subgroups, and \(C_2^2\times C_3\) has
\(5\cdot2-1=9\) by taking the Sylow subgroups separately.
This gives \(5\cdot4+5\cdot15+3+9=107\) inverse images.
\end{proof}

\section{The remaining extensions and the proof of the main theorem}\label{sec:final}

We treat the 107 groups in Proposition~\ref{prop:12} in two stages.
For eleven of the twelve socles we compare the lengths of ordered
product-one subsequences available in different conjugation-invariant
classes. For the last socle we use two disjoint intervals to vary
the two coordinates separately.

Let \(G\) be of order \(n\). A \emph{return} is a nonempty ordered
product-one subsequence. A triple \((a,c,r)\) means that \(c\)
arbitrary terms give a return of length divisible by \(a\) and at
most \(r\). To obtain a triple for a step \(d\), put \(z=d/\gcd(a,d)\).
Use the triple on \(z\) successive disjoint intervals of length \(c\).
Compare prefix sums of the return lengths divided by \(a\) modulo
\(z\). The intervening returns give the triple
\[
                (d,zc,d\lfloor zr/d\rfloor).
\]
For each step let \(D_d\) be the smallest input among the triples
used, and let \(M_d(p)\) be the smallest length bound among those
of input at most \(n-p\). These minima may come from different
triples.

\begin{lemma}\label{lem:progression36}
Suppose \(d\mid n\). In a sequence of \(2n-1\) terms reserve
\(\ell\) positions. Suppose they supply all multiples of \(d\)
in \([b-M+d,b]\), even after arbitrary individual conjugations,
allowing length zero. Here \(d\mid b\), \(d\mid M\) and
\(0\le b-M+d\le b\le n\). If
\[
              \ell-b+D_d\le n
     \quad\text{and}\quad (d,n-b+M,M)\text{ is a valid triple},
\]
then \(1\in\Pi_n\) of the original sequence.
\end{lemma}

\begin{proof}
Outside the reserve take a longest product-one subsequence of
length divisible by \(d\), allowing the empty choice. Fewer than
\(D_d\) unreserved positions remain unused, by \eqref{eq:insert}.
Hence its length is at least \(2n-\ell-D_d\ge n-b\).
While the length is at least \(n-b+M\), delete a return on
the transformed sequence in \eqref{eq:delete} using the triple.
The length stays at least \(n-b\). Upon stopping the missing length
is a multiple of \(d\) between \(b-M+d\) and \(b\). Apply the
hypothesis to the reserve with the conjugations in \eqref{eq:insert}.
\end{proof}

Partition the alphabet into classes indexed by steps \(d\mid n\)
and invariant under conjugation. Suppose more than \(F_d\) terms
in class \(d\) guarantee a return of length \(d\). If the sequence
has \(k_d\) terms of that class, put
\[
           S_d=d\max(0,1+\lfloor(k_d-F_d-1)/d\rfloor).
\]
Then
\begin{equation}\label{eq:need36}
        \sum_d S_d\ge 2n-1-\sum_d F_d .
\end{equation}
For each positive multiple \(U\le S_d\) of \(d\), reserve
\(U+F_d+1-d\) positions of this class. They supply all multiples
of \(d\) through \(U\) by repeated insertion. Two disjoint reserves
can be used successively, even if their positions interlace,
since \eqref{eq:insert} updates the conjugations.

Assume avoidance of length \(n\). When \(d<M_d(0)\le n\) and
\(F_d+1-d+D_d\le n\), we have
\begin{equation}\label{eq:cap36}
                         S_d\le M_d(0)-2d .
\end{equation}
Otherwise take \(b=U=M_d(0)-d\) in Lemma~\ref{lem:progression36}.

For distinct steps \(d,e\) define
\[
\begin{aligned}
 g&=\gcd(d,e),& L&=\lcm(d,e),& C&=L-d-e+g,\\
 u&=\max(d,L-d),& v&=\max(e,L-e),&
 p&=\max(u+v,C+\max(d,e)).
\end{aligned}
\]
Put \(M=M_g(p)\) and \(h=M+2C\). Use this pair only if
\begin{equation}\label{eq:jointcost36}
 \begin{split}
      F_d+1-d+F_e+1-e+C+D_g&\le n,\\
                 \max(u+v,h+\max(d,e)-1)-C&\le n .
 \end{split}
\end{equation}
Then the three inequalities
\begin{equation}\label{eq:joint36}
                S_d\ge u,\qquad S_e\ge v,\qquad S_d+S_e\ge h
\end{equation}
cannot hold simultaneously. Indeed start at \(U=u,V=v\)
and increase in steps of \(d,e\), respectively, within the two
supplies until \(U+V\ge h\). Then
\(U+V\le\max(u+v,h+\max(d,e)-1)\).

The two reserves supply every multiple \(w\) of \(g\) between
\(C\) and \(b=U+V-C\). For \(w\le U\), choose
\(y\in\{0,e,\ldots,L-e\}\) with \(y\equiv w\bmod d\).
Then \(y\le V\), and \(w-y\ge-d+g\) is a multiple of \(d\),
so it is nonnegative. Use \(w-y\) and \(y\).
For \(w\le V\) interchange the roles. Otherwise apply the
first case to \(U+V-w\) and subtract from \(U,V\).
Now \(b-M+g\ge C\), \(b\le n\) and \(b-M\le p\).
The two reserves have total size \(\ell\) with
\(\ell-b=F_d+1-d+F_e+1-e+C\).
Lemma~\ref{lem:progression36} at step \(g\) gives a contradiction.

For the upper bound on \(\sum S_d\), choose \(S_d=x\) maximal.
By \eqref{eq:cap36} and \eqref{eq:joint36} each \(S_e\), \(e\ne d\),
is at most
\[
  \min(x,M_e(0)-2e),\qquad
  \text{and also }\ \max(v-1,h-x-1)
\]
where the second bound is used only if \(M_g(p)\) exists,
\eqref{eq:jointcost36} holds and \(x\ge u\). Round down to a multiple of \(e\). Add the upper bounds to
\(x\), and maximize over \(d\) and the positive multiples \(x\)
allowed by \eqref{eq:cap36}. The lower bounds used below are all
positive, so this covers every possible maximum.

To apply these inequalities we need triples for steps that
need not divide the order of a projected group.
\begin{lemma}\label{lem:arbitrary36}
Let \(T\) be a group of order \(s\ge2\) and let \(d\) be a positive
integer. If \(L\ge\max_{z\in T}\lcm(d,\ord(z))\), then any
\(2s+L-3\) terms of \(T\) contain a return whose length is divisible
by \(d\) and at most \(s+L-2\).
\end{lemma}

\begin{proof}
Let \(r\) be the least multiple of \(d\) at least \(s-1\).
Both \(r\) and the complementary length are at least \(s-1\).
If the rank-\(r\) product set misses the identity it has at most
\(s-1\) elements. Lemma~\ref{lem:local} in this sequence gives
\(h\le s-1\), excess at least \(L\), and products \(z^i\)
at all lengths \(h-1\le i\le h+L\) for one \(z\).
The least positive multiple of \(\lcm(d,\ord(z))\) at least
\(h-1\) is at most \(h+L-1\le s+L-2\), proving the assertion.
\end{proof}

Suppose \(G\) projects onto \(T\), with kernel containing a
normal subgroup \(S\) of index \(v\) in the kernel. If \(S\) has
triple \((1,c,r)\), the kernel has \((1,vc,vr)\), by comparing
prefixes in the quotient of order \(v\). Applying this to the
successive products from Lemma~\ref{lem:arbitrary36} gives in \(G\)
\begin{equation}\label{eq:lift36}
            (d,vc(2s+L-3),vr(s+L-2)).
\end{equation}
In particular this does not require \(d\mid s\).

Take the pairs of Proposition~\ref{prop:12} other than
\(L(7),L(17)\). To construct the classes use rows in each
coordinate of the form \((i,v,h)\), where \(i\) is a multiple
of all orders in the row, \(v\) is its cardinality and more
than \(h\) letters force a return of length \(i\). A pair of
rows of assigned orders \(i,j\) has step \(d=\lcm(i,j)\).
Fix one value in the second coordinate. In the first coordinate
\(h+d-i+1\) letters suffice at length \(d\) by repeated insertion.
Multiply the threshold \(h+d-i\) by the size of the other row
and take the smaller bound over the two orientations. Where
a threshold at \(2i\) is also available, one may insert \(i\)
first if needed and then use steps \(2i\). Sum the resulting
thresholds over all row pairs of the same step present in \(G\).

For example, the inner rows at \(A_6\) are
\[
         (2,46,46),\quad(3,80,80),\quad(4,90,95),\quad(5,144,288)
\]
with threshold 210 at length ten in the last row. At \(L(7)\)
the inner rows are
\[
         (2,22,22),\quad(3,56,64),\quad(4,42,68),\quad(7,48,96)
\]
with threshold 57 at length six in the second row. Identities
are included at two. The pair of last rows contributes
\(\min(48\cdot288,144\cdot124)=13824\) at length 35.
Here one first inserts five and then three tens in the first
coordinate if it varies. All orders and thresholds for the other
rows and their proofs are specified in the files below.

For the six pairs in \texttt{lines36.md}, project onto the second
coordinate, of order \(s=ep(p^2-1)/2\), \(e=1\) or 2. In
\eqref{eq:lift36} use \(v=q/e\) and the maximum of the least common
multiples of \(d\) with \(p,e(p-1)/2,e(p+1)/2\), where \(q=[G:M]\).
For \(A_6\) use \((c,r)=(67,45),(147,11)\) and for \(L(7)\)
use \((33,33),(73,18),(119,7)\).
For the latter we use additional triples by first selecting
products in \(M\), as we also do in the other five pairs.
If \(a\) of every \(l\) terms can be selected with product in
\(M\), an ordinary bound \((c,r)\) in one coordinate and
\((c',r')\) in the other give \((a,lcc',arr')\).
For the tagged variants in \texttt{path36-pairs.md}, suppose
the first factor selects a multiple of \(i\) records of length
\(a\). Tag its product in the second factor by the number of
records divided by \(i\). A selection with product one there
and tag sum divisible by \(j\) expands to a return of length
divisible by \(aij\).

The table gives, for each pair, the number of groups and the
minimum difference between the lower bound in \eqref{eq:need36}
and the upper bound obtained above. For each proof in the last
column the corresponding checker has the extension \texttt{.py}.
\[
\begin{array}{c|c|r|r|l}
 S&T&\text{groups}&\text{difference}&\text{proof}\\ \hline
 A_5&A_7&4&10336&\texttt{path36-five-seven.md}\\
 A_6&A_7&15&438401&\texttt{path36-pairs.md}\\
 A_6&L(8)&9&12877&\texttt{path36-pairs.md}\\
 L(7)&A_7&4&57063&\texttt{path36-pairs.md}\\
 L(7)&L(8)&3&3485&\texttt{path36-pairs.md}\\
 A_6&L(7)&15&41603&\texttt{lines36.md}\\
 A_6&L(11)&15&160413&\texttt{lines36.md}\\
 A_6&L(13)&15&140324&\texttt{lines36.md}\\
 A_6&L(17)&15&132335&\texttt{lines36.md}\\
 L(7)&L(11)&4&9398&\texttt{lines36.md}\\
 L(7)&L(13)&4&2710&\texttt{lines36.md}
\end{array}
\]
The second calculation in \texttt{coverage36.py} generates the
outer subgroups by adjoining generators. It uses the same
single-group estimates and checks a weaker upper bound, omitting
the rounding and replacing \(\max(v-1,h-x-1)\) by
\(\max(v,h-x)\). The resulting sum is piecewise affine in \(x\),
so one need only test the integer endpoints on each piece.
All 103 differences remain positive. Hence the only socle
left by this calculation is \(L(7)\times L(17)\).

\begin{proposition}\label{prop:pair36}
Let \(H=L(7)\), \(K=L(17)\). Every finite group \(X\)
with socle \(M=H\times K\) satisfies \(\EGZ(X)\).
\end{proposition}

\begin{proof}
Write \(m=|M|=411264\), \(Q=X/M\), \(q=|Q|\), \(n=mq\).
Here \(Q\le C_2^2\). The case \(q=1\) follows from the perfect
case. Assume \(q=2\) or 4. We give the details of the two estimates
used to apply Section~\ref{sec:socle}. The individual distance
computations, subgroup bounds and tagged selections are cited in
\texttt{high36.md}. The checker is \texttt{high36.py}.

\smallskip
\noindent\emph{Short matches.}
Put \(I=.930\), with \(J=.037\) for \(q=2\) and \(J=.030\)
for \(q=4\). We claim that among \(\lfloor In\rfloor\) terms,
for every \(x\in X\) there is a nonempty selection of length
\(i\le Jn\) with product \(x^i\). Take two terms of equal image
in each successive \(q+1\) positions. Their product lies in \(M\).
It suffices to match \(Y=x^2\) at the chosen length on these
products, with input 244728 and rank at most 14940, since
\[
      (q+1)244728\le In,\qquad 2\cdot14940\le Jn.
\]

Let \(h,f\) be the orders of the components of \(Y\) on \(H,K\).
For the two projections test whether the letters of a block
generate the respective group, at lengths \(s,t\) as below.
Apply the shorter test first and end a failed block at the
first failure. Each retained block generates both groups and
therefore their product, by simplicity and nonisomorphism.
\[
\begin{array}{c|rrr}
 h&s&b&r\\ \hline
 1,2,3&27&219&54\\
 4&36&110&60\\
 7&34&210&63
\end{array}
\qquad
\begin{array}{c|rrr}
 f&t&c&j\\ \hline
 f\le9&24&216&216\\
 17&170&170&170
\end{array}
\]
A failure on \(H\) supplies a return in \(H\) of length divisible
by \(h\). In \(H\) itself, \(b\) terms with arbitrary integer tags
give a selection through length \(r\) whose product equals the
target component raised to the sum of the tags. These bounds are
proved in \texttt{path29-lines.md}. For \(K\) the corresponding
tagged bounds are 2892 and 408, by \texttt{direct28-seventeen.md}.
For \(f\le9\) each \(K\)-failure gives an ordinary return in \(K\).
Compare prefix sums of lengths modulo \(f\) on at most nine
successive failures. At \(f=17\) a single failure gives the
required return. The point stabilizer has the tagged bound
\(7+16+8\cdot16+1=152\) by the affine filtration in
\texttt{psl17-displacement.md}. In each other maximal subgroup
ten terms give an ordinary return. Thus seventeen successive sets of
ten suffice there. In either row a return in \(K\) of length
divisible by \(f\) costs at most \(c\) positions and rank at most
\(j\). Use the lengths of these returns as tags in the opposite
projection. This bounds the combined cost of failures by
\(2892s+cb\) under avoidance through rank \(\max(408s,jr)\).

Keep 6900 single positions at each end. On each retained block
allow all choices of at most two positions. Starting with
\(\{1\}\), process from the right, adjoining images under
\(v\mapsto Y^i v w^{-1}\) for length \(i\) and product \(w\).
This order gives the original product when expanding the choices.
At size \(a\) the gain is at least
\(\lceil a(m-a)/(70m)\rceil\) by the displacement estimate in
\texttt{path29-lines.md}. Indeed the constant needed is at most
\[
        \frac{922}{168}
            +\frac{13+2(27372/2448)}{1-4/9}<70.
\]
The first contribution uses uniform translations at a common
grade in \(H\). For the other, representatives of length at most
six on \(H\) yield a word of length at most thirteen trivial on
\(H\) and nontrivial on \(K\), since otherwise the first projection
would determine the second. Conjugate that word by lifts of
uniform targets in \(K\) and use the character ratio bound \(4/9\).

Each single position increases size by at least one under
avoidance. The nondecreasing update starting at 6901 reaches
404454 in 570 steps. The second end is impossible, since
\(404454+6900>m\). Over the six pairs of rows one has
\[
\begin{split}
 2892s+cb+13800+570\max(s,t)&\le244728,\\
 \max(408s,jr,13800+1140)&\le14940.
\end{split}
\]
This proves the claim.

\smallskip
\noindent\emph{Disjoint intervals.}
Use the construction of Section~\ref{sec:socle} with \(p=2\)
and the index parameter 10 for \(K\) and 7 for \(H\).
The exponents divide the respective half-orders, and elements
of orders 17 and 7 exclude the two small permutation actions.
Place the original word on a circle, using invariance of the
identity under cyclic shifts. For each factor retain exactly the
following numbers of blocks omitting the projected identity. A span extends from the beginning of one retained
block to the end of the \(d\)-th successive retained block,
including the first.
\[
 \begin{array}{c|r|r|l}
 \text{factor}& C& d& l\\ \hline
 K&58&18&1224q+\lfloor2448q/10\rfloor\\
 H&273&12&108q
 \end{array}
\]
In intervening gaps take product one in \(Q\) at a multiple of
\(q\) within \(2q\) of half the gap length. Such a choice exists
by Theorem~\ref{thm:multiple}, also allowing zero. Each span thus
gives all required lifts over the identity in \(Q\).

Call the 273 starts of the \(H\)-blocks marks. There are three
disjoint \(K\)-spans, each with at most 182 marks. This is
immediate if every such span has at most 182 marks. Otherwise
cut between marks 91 and 92 in a span with at least 183.
Discard a block crossing the cut if necessary. Take the first
18 and last 18 remaining \(K\)-blocks and 18 consecutive ones
in between. The two end spans each miss at least 91 marks
because forty blocks lie outside the original span. The middle
span is wholly outside the original one.

Write \(x_i\) for the lengths of the three spans divided by \(n\)
and \(b_i\) for their mark counts. Outside span \(i\) at least
\(272-b_i\) whole \(H\)-blocks remain. By averaging over
successive lists of twelve, some disjoint \(H\)-span has length
divided by \(n\) at most
\[
            w+\frac{11(2-x_i)}{261-b_i},\qquad w=108q/n .
\]
Indeed each distance between consecutive starts occurs at most
eleven times. Put \(z=\min_i(x_i+11(2-x_i)/(261-b_i))\) and
\(s_i=11/(250-b_i)\). Then \(x_i\ge z-(2-z)s_i\).
Since \(\sum x_i<2\), the combined length divided by \(n\) is
at most
\[
              z+w<\frac{2+2\sum s_i}{3+\sum s_i}+w<.779 .
\]
The sum of the \(s_i\) is largest at mark counts \(182,91,0\)
up to permutation, by convexity.

Let \(u,k\) be the combined length and rank. The contribution
of each family to \(2k-u\) differs from \(d(2a-l)\) by at most
\(4q(d-1)\), with \(a=|Y_i|q/2\) in the notation of
Section~\ref{sec:socle}. Thus \(0<2k-u<.045n\). Extend one
span by \(2k-u\) terms in the larger remaining gap, requiring the
empty selection there. The new combined length is \(2k<.825n\).
In the two remaining gaps of total length \(2(n-k)-1\), choose
\(n-k\) terms with product one in \(Q\). The balancing argument
requires at most \(q-1\) exchanges from the odd positions.

The mixed degree is at least 54. At seventeen the nontrivial
complex degrees are at least nine. At seven only the two
nonreal conjugate threes are below six. In a real representation
a constituent involving such a three requires its distinct
conjugate. Apply the interval estimate of
Section~\ref{sec:socle} with
\[
 D=54,\quad B=q,\quad b=2,\quad U=.825,\quad E=.0001,
 \quad \alpha=.340,\quad m_0=m .
\]
In fact \(4(q-1)<.0001 n\), as required for the doubled
discrepancy. The endpoint checks for the two values of \(J\)
are in \texttt{high36.py}. The resulting contradiction proves
the proposition.
\end{proof}

\begin{proof}[Proof of the Main Theorem]
Suppose that \(\EGZ(G)\) fails for some finite group \(G\).
Take a quotient \(X\) of least order among those which fail.
By Theorem~\ref{thm:last34} and Proposition~\ref{prop:12}
its socle is one of the twelve pairs in that proposition.
The progression bounds exclude all 103 extensions for which
the socle differs from \(L(7)\times L(17)\).
Proposition~\ref{prop:pair36} excludes the four extensions
with that socle. This contradiction proves the assertion.
\end{proof}

\section*{Acknowledgments}

The author thanks Professor Zhi-wei Sun for drawing the author's attention to this problem.

The global strategy and conceptual framework of this paper emerged
from discussions between the author and a large language model. The approach also draws on the author's earlier work
on nonabelian groups and other problems in zero-sum theory. The model
provided substantial assistance in deriving the technical details of
the proofs, writing and testing the verification code, and drafting
the manuscript.

Owing to time constraints, the author has not yet completed a manual
verification of all the computational details. The author intends to
check these details, simplify the arguments, reorganize the exposition,
and prepare a fully human-written version for submission.

\end{document}